\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,tabularx,array,graphicx,enumitem,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,matrix}
\definecolor{inkBlue}{HTML}{174B75}
\definecolor{warmRed}{HTML}{AF4D36}
\definecolor{paleBlue}{HTML}{EAF2F7}
\definecolor{mutedGray}{HTML}{66717C}
\usepackage[colorlinks=true,linkcolor=inkBlue,citecolor=inkBlue,urlcolor=inkBlue]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathbb A}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\inw}{\operatorname{in}_w}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\calO}{\mathcal O}
\DeclareMathOperator{\sgn}{sgn}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\title{Normal jet fibres of immanants\\in every characteristic}
\author{Eren Ercan}
\date{4 December 2026}
\hypersetup{pdftitle={Normal jet fibres of immanants in every characteristic},pdfauthor={Eren Ercan},pdfsubject={Immanants, jet schemes, character values, Frobenius splittings and minimal exponents}}
\begin{document}
\maketitle
\begin{abstract}
For every irreducible character of the symmetric group, every field,
every ordinary jet order and every target jet, we prove that the
corresponding immanant jet fibre is a geometrically integral normal
complete intersection. The fibres are rational over their ground
fields, and the jet maps are faithfully flat over $\Z$ with smooth
sections. The proof constructs two disjoint permutation monomials
with character coefficients $\pm1$ and reduces the geometry to a
binomial. Every scalar fibre is terminal in characteristic zero,
and every first-jet fibre is strongly $F$-regular in positive
characteristic. A second construction gives strong $F$-regularity at
every jet order for permanents and for every size-four immanant, in
every positive characteristic. Every hook immanant and every two-row
immanant of even size has jet fibres with rational singularities in characteristic zero;
the same holds for the transposed partitions.
These singularity statements include arbitrary targets and
smaller-degree perturbations. We also prove factoriality for sums of
independent immanants, quantitative Frobenius and Hodge bounds, and
sharp congruence-counting estimates for permanents. The fourth
permanent has minimal exponent $4$; its cofactor splitting coefficient
is the Hasse invariant of the Hessian K3 surface of Cayley's cubic.
\end{abstract}

\clearpage
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

An immanant replaces the signs in a determinant by the values of an
irreducible character. If $\lambda\vdash n$ and $\chi^\lambda$ is the
ordinary irreducible character of $S_n$, its immanant is
\begin{equation}\label{eq:immanant}
 I_\lambda(X)=\sum_{\sigma\in S_n}\chi^\lambda(\sigma)
                  \prod_{i=1}^n x_{i,\sigma(i)}.
\end{equation}
The partitions $(n)$ and $(1^n)$ give the permanent and determinant.
The coefficients in \eqref{eq:immanant} are integers. Over a field of
positive characteristic, we reduce these integer values; the characters
remain ordinary characters throughout the paper.

The ordinary jet map records the coefficients obtained by substituting
a truncated matrix series:
\[
\begin{aligned}
 J_m(I_\lambda):\A^{(m+1)n^2}&\longrightarrow\A^{m+1},\\
 X(t)=\sum_{j=0}^mX^{(j)}t^j
     &\longmapsto I_\lambda(X(t))\pmod {t^{m+1}}.
\end{aligned}
\]
Write $I_{\lambda,j}=[t^j]I_\lambda(X(t))$. For
$a(t)=\sum_{j=0}^ma_jt^j$, the fibre is
\[
 Z_{\lambda,m,a}
 =V(I_{\lambda,0}-a_0,\ldots,I_{\lambda,m}-a_m).
\]
A constant target gives the ordinary jet scheme
$Z_{\lambda,m,c}=J_m(V(I_\lambda-c))$. The theorem also includes every
nonconstant target.

\begin{mainthm}\label{main:jets}
For every field $k$, every $n\ge1$, every partition $\lambda\vdash n$,
every $m\ge0$ and every $a(t)\in k[t]/(t^{m+1})$, the fibre
$Z_{\lambda,m,a}$ is a geometrically integral normal complete
intersection of dimension $(m+1)(n^2-1)$, and it is $k$-rational.
Over $\Z$, the map $J_m(I_\lambda)$ is faithfully flat and a relative
complete intersection, with a section through its smooth locus.
The assertions about the morphism and its geometric fibres persist
under arbitrary base change.
\end{mainthm}

Here $k$-rational means birational to affine space over $k$; an explicit
dense chart appears in \eqref{eq:rational-chart}. The stronger local
singularity properties are summarized in Table~\ref{tab:results}.

\begin{table}[htb]
\centering\small
\renewcommand{\arraystretch}{1.19}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.225\textwidth}
 >{\raggedright\arraybackslash}X
 >{\raggedright\arraybackslash}p{.145\textwidth}@{}}
\toprule
\textcolor{inkBlue}{\textbf{Family}} &
\textcolor{inkBlue}{\textbf{Conclusion and scope}} &
\textcolor{inkBlue}{\textbf{Statement}}\\
\midrule
Every immanant &
Normal, integral, rational complete-intersection fibres over every field,
at every ordinary order and target. & Theorem~\ref{main:jets}\\
Scalar and first-jet fibres &
Terminal scalar fibres in characteristic zero; strongly $F$-regular
first-jet fibres in every positive characteristic. &
Theorem~\ref{main:singularities}\\
Permanents, determinants and all size-four immanants &
Strongly $F$-regular fibres at every order in every positive
characteristic; rational singularities in characteristic zero. &
Theorem~\ref{main:all-orders}\\
Hooks, all even-size two-row shapes and their transposes &
Rational singularities at every order in characteristic zero,
with explicit sufficient prime conditions. &
Corollaries~\ref{cyc:hooks}, \ref{upchar:even-two-rows}\\
Independent immanant sums &
Factorial jet fibres over every field for at least two equal-size
summands; all-order strong $F$-regularity for $q$ summands of size
$n$ when $2q\ge n$. &
Theorem~\ref{main:factorial};
Corollary~\ref{conv:immanant-sums}\\
Quantitative scalar bounds &
Local $F$-signature at least $(n!)^2/(2n-1)!$ in positive
characteristic; minimal exponent at least $2$ over $\C$. &
Theorem~\ref{main:singularities}\\
Fourth permanent &
Minimal exponent $4$; repeated largest reduced Bernstein--Sato
root; a cofactor $F$-purity criterion governed by a K3 surface. &
Theorem~\ref{main:permanent-four}\\
Permanent congruences &
Optimal normalized error $O_n(q^{-(2n-2)})$, uniform in level,
target and smaller-degree perturbation, in sufficiently large
residue characteristic. & Theorem~\ref{main:permanent-arithmetic}\\
\bottomrule
\end{tabularx}
\caption{The target is arbitrary in every jet-fibre statement. The
singularity and factoriality results allow the smaller-degree
perturbations specified in their statements. Rational singularities
are the characteristic-zero conclusions corresponding to the
strong-$F$-regularity rows.}
\label{tab:results}
\end{table}

\subsection{An integral binomial degeneration}

The main construction isolates two terms of the immanant whose
coefficients survive in every characteristic. Throughout the paper,
$\inw f$ denotes the sum of terms of \emph{greatest} weight.

\begin{mainthm}\label{main:character}\label{char:degeneration}
For every $n\ge2$ and $\lambda\vdash n$, there are permutations
$\sigma,\tau\in S_n$, with $\sigma(i)\ne\tau(i)$ for every $i$, and
weights $w_{ij}\in\{1,2\}$ such that, over $\Z$,
\[
 \inw I_\lambda
 =\epsilon_0\prod_i x_{i,\sigma(i)}
  +\epsilon_1\prod_i x_{i,\tau(i)},
 \qquad \epsilon_0,\epsilon_1\in\{1,-1\}.
\]
\end{mainthm}

The supports of the two products are disjoint. Their binomial has an
order stratification in which both dimension and Jacobian rank can be
computed. It follows that every jet fibre of the binomial is integral
and normal. Giving each coefficient variable the weight of its matrix
entry transfers the conclusion to $I_\lambda$ and to every target jet.
The same argument allows any perturbation of smaller weight.

The character construction explains why two terms suffice for all
partitions. Principal hook lengths give unit character values, and a
factorization theorem of Boccara places them on two matchings whose
union is one alternating cycle. For an even self-conjugate partition,
the construction uses two alternating cycles. Their union has four
matchings, and character parity makes the two mixed coefficients zero.
Section~\ref{char:section} proves the character statement;
Sections~\ref{sec:binomial}--\ref{sec:geometry} prove the geometric
conclusions of Theorem~\ref{main:jets}.

\subsection{Singularities of jet fibres}

\begin{mainthm}\label{main:singularities}
Assume $n\ge2$. Every scalar fibre $V(I_\lambda-c)$ is terminal in
characteristic zero. Every geometric first-jet fibre is strongly
$F$-regular in positive characteristic and has rational, hence
Gorenstein canonical, singularities in characteristic zero. For every
$\ell\ge0$, the schemes $J_\ell(Z_{\lambda,1,a})$ are geometrically
integral complete intersections over every field.

At every geometric closed point $P$ of a scalar fibre in positive
characteristic,
\begin{equation}\label{eq:main-signature}
 s(\calO_{V(I_\lambda-c),P})\ge\frac{(n!)^2}{(2n-1)!}.
\end{equation}
Every complex scalar fibre has minimal exponent at least $2$, trivial
first Hodge ideal, and $1$-Du~Bois singularities.
\end{mainthm}

Geometric strong $F$-regularity means strong $F$-regularity after
algebraic closure. It also holds over an $F$-finite ground field by
descent. Section~\ref{sec:frobenius} recalls the Frobenius criterion
used here, and Section~\ref{sec:quantitative} defines the quantitative
invariants. For $n=1$, the immanant is a coordinate and all its fibres
are smooth.

The stronger all-order results use a weight on the coefficient
variables themselves. This weight selects a different squarefree
monomial from each jet equation, with no variable used twice.
A cofactor contributes further unused variables and gives the
Frobenius splitting.

\begin{mainthm}\label{main:all-orders}
Every ordinary jet fibre of $\operatorname{per}_n+h$ or
$\det_n+h$, with $\deg h<n$, is geometrically strongly $F$-regular
in every positive characteristic and has rational, Gorenstein
canonical singularities in characteristic zero. The conclusion
includes every order and every target jet.

For every hook partition $\lambda=(n-r,1^r)$, the same conclusion
holds in characteristic zero and in every positive characteristic
$p\ge n$. Corollary~\ref{cyc:hooks} gives further sufficient prime
conditions. In even size, the standard and sign-standard immanants
$I_{(n-1,1)}$ and $I_{(2,1^{n-2})}$ satisfy the conclusion in every
positive characteristic.

Every two-row partition of even size and its transpose has the
all-order conclusion in characteristic zero.
Corollary~\ref{upchar:even-two-rows} gives sufficient prime conditions:
reflection character values cover the nonrectangular shapes and the
rectangles with odd row length, while a double-cover construction
covers the rectangles with even row length.

The all-prime assertion also holds for every partition of four and
for $(n-3,2,1)$ and its transpose in every odd size $n\ge5$.
In characteristic zero, every partition of size at most five has the
all-order conclusion. Theorems~\ref{upchar:affine-core}
and~\ref{upchar:even-reflection} give further infinite families in
terms of cores and quotients, with explicit sufficient prime
conditions. Every assertion permits arbitrary perturbations of total
degree less than $n$.
\end{mainthm}

Theorem~\ref{cyc:criterion} applies whenever one cyclic coset of
permutation monomials has nonzero coefficients. A quadratic weight
then selects the required disjoint monomials. For the even rectangles,
the character calculation reduces to the central coefficients of
$(1+z^2)^a(1+z)^{2e}$; Figure~\ref{upchar:lift-figure} explains the
cycle types behind this reduction. For $(2,2)$, four
matchings in a Klein four coset have unit coefficients, and the finite
assignment criterion of Section~\ref{sec:assignment} gives a weight
that works at every order. The cyclic criterion permits all other
matching coefficients to vary. In the size-four family, the other
even-permutation coefficients may vary, while the odd-permutation
coefficients remain zero.

The all-order rational-singularity results also control finite local sources.
In characteristic zero, Corollary~\ref{cyc:two-sources} gives
geometrically integral complete intersections for every finite local
source of embedding dimension at most two, with arbitrary source
targets and source-valued smaller-degree perturbations.
Corollary~\ref{vfour:all-size-four} includes every size-four immanant.
For every immanant of size at least two,
Proposition~\ref{im:three-source-obstruction} constructs a finite
local source with three generators for which the coefficient scheme
is not pure-dimensional, over every field.

\subsection{Divisor classes, Hodge invariants and arithmetic}

\begin{mainthm}\label{main:factorial}
Let $q\ge2$, let $\lambda_1,\ldots,\lambda_q\vdash n$ with $n\ge2$,
and let the matrices $X^{[j]}$ have independent entries. For nonzero
scalars $b_j$ and any polynomial $h$ of total degree less than $n$,
every ordinary jet fibre of
\[
                 \sum_{j=1}^q b_jI_{\lambda_j}(X^{[j]})+h
\]
is geometrically factorial over every field, with trivial class and
Picard groups. The same statement holds for $\operatorname{per}_n+h$
in every characteristic other than two when $n\ge3$.
\end{mainthm}

The proof combines a critical-locus bound with projective
complete-intersection Picard theory and pullback of divisor classes
along jets. It imposes no condition $2q\ge n$.
For a single immanant, the class group can be nonzero: in characteristic
two, $I_{(2,1)}$ has class group $\Z^4$ on every jet fibre whose target
has constant coefficient zero.

The product binomial itself has the singularity classification in
Theorem~\ref{bin:classification}. Its cubic second jet is log canonical
and not canonical in characteristic zero, and is Frobenius split
precisely away from characteristic three. This determines the
higher-order Frobenius behaviour of $I_{(2,1)}$ in characteristic two.

For cubic immanants, the class-function coefficient family has a toric
quotient through the Perazzo cubic fourfold. Its determinant locus
gives the Segre cubic; its permanent gives a nine-nodal cubic threefold.
The coefficient equation $ac^2+b^3=0$ determines the minimal-exponent
jump from $3$ to $2$ among irreducible members. In particular,
$\widetilde\alpha(\operatorname{per}_3)=3$; see
Section~\ref{sec:cubic-quotient}.

\begin{mainthm}\label{main:permanent-four}
Over $\C$, the fourth permanent has global and origin minimal exponent
$4$. Every scalar fibre after any perturbation of degree less than
four has minimal exponent at least $4$, trivial Hodge ideals through
$I_3$, and $3$-Du~Bois singularities. Moreover,
\[
                    (s+4)^2\mid\widetilde b_{\operatorname{per}_4}(s).
\]
If $I$ is the ideal of maximal permanents of a generic $3\times4$
matrix over a field $k$ of odd characteristic $p$, then
\[
                    k[X]/I\text{ is }F\text{-pure}
                    \quad\Longleftrightarrow\quad p\equiv1\pmod3.
\]
\end{mainthm}

Expansion in two rows writes the permanent as $c^{\mathsf T}B(a,b)d$.
After normalizing one row, $\det B$ becomes a monomial times
$Q=e_1e_3-4e_4$ in four variables. The Fedder coefficient is the
Hasse invariant of $Q=0$, the Hessian surface of Cayley's cubic.
Its K3 resolution and a Domb-number identity give two evaluations of
this coefficient. Reduction modulo primes then gives the
characteristic-zero minimal exponent. Section~\ref{sec:permanent-four}
also proves the corresponding determinant reduction in every size.

\begin{mainthm}\label{main:permanent-arithmetic}
For $n\ge2$, the characteristic-zero hypersurface
$P_n=V(\operatorname{per}_n)$ satisfies
\[
                \operatorname{mld}_{\operatorname{Sing}P_n}(P_n)=2n-2.
\]
The universal map $(c,X)\mapsto(c,\operatorname{per}_n(X)+h_c(X))$,
where $h_c$ ranges over all polynomials of degree less than $n$,
is $(2n-2)$-smooth. If $d=n^2-1$, its congruence counts satisfy
\[
 \left|q^{-kd}N_{h,k}(a)-q^{-d}N_{\bar h,1}(\bar a)\right|
                  \le C_nq^{-(2n-2)}.
\]
The constant and the residue-characteristic threshold depend only
on $n$. The estimate permits every level, target, integral
perturbation and ramification degree, in mixed or equal characteristic.
The exponent $2n-2$ is optimal.
\end{mainthm}

Here $N_{h,k}(a)$ counts matrices modulo the $k$th power of a
uniformizer with permanent plus $h$ equal to $a$, and $q$ is the
residue-field order. The proof computes the multiplicity loci and the
singular codimensions of the jet fibres before applying
Cluckers--Glazer--Hendel's counting theorem. The two-zero-row locus
attains the discrepancy and the counting exponent; see
Theorem~\ref{up:permanent-esmooth} and
Corollary~\ref{up:permanent-counts}.

\subsection{Related work}

Musta\c{t}\u{a} characterized rational singularities of local complete
intersections by irreducibility of all ordinary jet schemes
\cite[Theorem~0.1]{M01}. Ein--Musta\c{t}\u{a} characterized terminal
singularities by normality of those schemes \cite[Theorem~1.3]{EM}.
Theorem~\ref{main:jets} establishes these jet properties for every
immanant and every scalar fibre over every field, and includes
nonconstant target jets.

Ishii--Sannai--Watanabe proved all-order rational singularities for
homogeneous degree-$d$ hypersurfaces with algebraically independent
coefficients in at least $d^2$ variables
\cite[Theorems~1.2 and 3.2]{ISW}. Immanants have $n^2$ variables and
degree $n$; Theorem~\ref{main:character} treats their specified
character coefficients.

Petrov gave a short proof of characteristic-zero irreducibility of
immanants \cite{Petrov}. Bath--Musta\c{t}\u{a}--Walther proved
rational singularities for irreducible multiaffine polynomials
\cite{BMW}, and Conca--De~Stefani--N\'u\~nez-Betancourt--Smirnov
proved geometric $F$-rationality in positive characteristic
\cite[Corollary~2.15]{CDNS}. The binomial degeneration here gives
normality of every jet fibre, terminality of scalar fibres and the
minimal-exponent bound. The first-jet and finite-window Frobenius
results use complete-intersection trace splittings.

Ko\v{s}ir--Sethuraman constructed disjoint squarefree leading monomials
for determinant jet equations \cite[Theorem~3.3 and formula~(8)]{KS}.
Theorem~\ref{cyc:criterion} extends that construction to arbitrary
matching coefficients with a nonzero cyclic coset and combines it
with a cofactor splitting. Chau proved $F$-regularity of scalar
generic, symmetric and Hankel permanent hypersurfaces \cite{Chau}.
Theorem~\ref{main:all-orders} treats every ordinary jet order of the
generic permanent, with arbitrary targets and smaller-degree
perturbations.

Huang--Meng--Pande--Tarasova computed the equal-product binomial
$F$-signature and used a toric degeneration to bound the signature of
determinantal rings \cite{HMPT}. Proposition~\ref{quant:splitting}
gives a finite splitting formula for unequal product lengths, and
Theorem~\ref{quant:transfer} transfers every finite splitting bound to
all scalar immanant fibres. The Hodge bounds use Thom--Sebastiani and
semicontinuity \cite{MP}, together with the higher Du~Bois criterion
of \cite{MOPW}.

The permanent multiplicity formula uses Xie's dimension theorem
\cite{Xie}; the same theorem gives factoriality in every characteristic
other than two. Cluckers--Glazer--Hendel's characterization of
$2$-smooth morphisms \cite{CGH} gives the uniform $q^{-2}$ estimate
for all immanants, which is optimal for determinants. The permanent
multiplicity loci give discrepancy $2n-2$ along the singular locus.
Applying their counting theorem to the universal smaller-degree
coefficient family gives Theorem~\ref{main:permanent-arithmetic}.

Proposition~\ref{per4:arithmetic} proves the criterion in Chau's
Conjecture~4.5 \cite{Chau}: in odd characteristic, the generic
$3\times4$ maximal-permanental ring is $F$-pure if and only if
$p\equiv1\pmod6$. The proof uses the Cayley-Hessian lattice computed
by Dardanelli--van Geemen \cite[Proposition~3.2]{DvG}, Ito's theorem
on CM reductions \cite[Theorem~1.1]{ItoCM}, and an independent
evaluation through Sun's Domb congruence \cite[Theorem~5.1]{SunDomb}.
Musta\c{t}\u{a}'s ideal-to-function identity
\cite[Theorem~1.1]{MustataIdeals} and the threshold comparison of
Musta\c{t}\u{a}--Takagi--Watanabe \cite[Theorem~3.3]{MTW} give the
minimal exponent in characteristic zero.

Xie's dimension paper \cite[Introduction and references~4--5]{Xie}
cites his preprints \emph{Frobenius splitting and singular loci of
prime-size permanents}
\href{https://doi.org/10.5281/zenodo.22878451}{(2026)} and
\emph{$F$-purity of the maximal permanental ideal of a generic
three-by-four matrix}
\href{https://doi.org/10.5281/zenodo.22879129}{(2026)}.
Their full texts were unavailable during preparation of this version,
so the overlap with the cofactor arithmetic remains to be determined.
Section~\ref{sec:permanent-four} contains the K3 and Domb proofs used
here.

\clearpage
\part{Character degenerations and jet fibres}

\section{Two unit monomials in every immanant}\label{char:section}

Write $P_\sigma=\prod_i x_{i,\sigma(i)}$, and regard its variables
as a perfect matching between the rows and columns. If $E$ is the
union of two such matchings, give its entries weight two and all
other entries weight one. The terms of weight $2n$ are exactly
\[
             \inw I_\lambda
                =\sum_{\pi:\,\operatorname{supp}P_\pi\subset E}
                           \chi^\lambda(\pi)P_\pi,
\]
provided that at least one displayed coefficient is nonzero.
We will choose the two endpoint matchings so that their coefficients
are units and every other matching in $E$ has coefficient zero.
The connected components of $E$ determine how many other matchings
there are; the character identities determine which survive.

\subsection{Unit values and rim hooks}

Write the Frobenius coordinates of $\lambda$ as
\[
 \lambda=(a_1>\cdots>a_d\ge0\mid b_1>\cdots>b_d\ge0).
\]
Here $d$ is the number of diagonal cells, and $a_i,b_i$ count the
cells to the right of and below the $i$th diagonal cell. Its
principal hook lengths are
\[
                         h_i=a_i+b_i+1,\qquad \sum_i h_i=n.
\]
The Murnaghan--Nakayama rule \cite[Theorem~4.10.2]{Sagan} gives
\begin{equation}\label{char:principal}
 \chi^\lambda(h_1,\ldots,h_d)=(-1)^{b_1+\cdots+b_d}.
\end{equation}
The point is uniqueness: the largest hook length occurs only at
$(1,1)$, so there is only one rim hook of length $h_1$ to remove.
Its removal deletes $a_1,b_1$ from the Frobenius coordinates.
Successive removals therefore give one summand, of sign
$(-1)^{\sum b_i}$.

We will also use the hook-to-rim-hook correspondence away from
$(1,1)$. In a beta set, a hook of length $L$ records a move from an
occupied position to an unoccupied position $L$ steps below it.
Thus a unique hook length gives a unique rim-hook removal. At a
cell $(i,j)$ with $i,j\le d$, this move deletes the arm $a_i$ and
leg $b_j$ from the Frobenius coordinates.

\begin{lemma}[Unit values on both parity classes]\label{char:parities}
If $\lambda\ne\lambda'$ has Durfee rank $d$, there is a cycle type
$\mu\vdash n$ with $d+1$ parts and
$\chi^\lambda(\mu)\in\{1,-1\}$. Consequently $\chi^\lambda$
takes a unit value on each parity class of $S_n$.
\end{lemma}

\begin{proof}
When $d=1$, write $\lambda=(a+1,1^b)$ with $a\ne b$. The hook
character identity is
\begin{equation}\label{char:hook-series}
 \sum_{j=0}^{n-1}\chi^{(n-j,1^j)}(\rho)t^j
       =\frac{\prod_{\ell\in\rho}(1-(-t)^\ell)}{1+t}.
\end{equation}
If $a>b$, take $\mu=(a,b+1)$. Both parts exceed $b$, so the
coefficient of $t^b$ is $(-1)^b$. If $a<b$, transpose the hook
and use $\chi^{\lambda'}=\operatorname{sgn}\chi^\lambda$.

For $d\ge2$, first suppose that the inner Frobenius coordinates
are unequal. The unique principal-hook removal gives
\[
 (a_1,\ldots,a_d\mid b_1,\ldots,b_d)
       \longmapsto(a_2,\ldots,a_d\mid b_2,\ldots,b_d).
\]
The remaining partition is not self-conjugate and has rank $d-1$.
Induction gives a unit value on a type with $d$ parts; adjoining
$h_1$ gives the required $d+1$ parts.

It remains to consider
\[
              a_i=b_i\ (i\ge2),\qquad a_1\ne b_1.
\]
After transposition we may assume $a_1>b_1$. The hook at $(1,2)$
has length
\[
                  L=a_1+b_2+1>a_2+b_1+1,
\]
where the right-hand side is the hook length at $(2,1)$.
Every cell other than $(1,1)$ lies weakly southeast of one of
these two cells, and hook lengths decrease strictly along rows
and columns. Hence $L$ is the unique second-largest hook length.
Its rim-hook removal gives
\[
 (a_1,a_2,a_3,\ldots\mid b_1,b_2,b_3,\ldots)
        \longmapsto(a_2,a_3,\ldots\mid b_1,b_3,\ldots).
\]
The new partition is not self-conjugate, since $b_1>b_2=a_2$.
Induction again applies, and uniqueness of the removal keeps the
Murnaghan--Nakayama sum equal to a unit.

A permutation with $q$ cycles has sign $(-1)^{n-q}$. The
principal-hook type has $d$ cycles, whereas the type just
constructed has $d+1$, so their parities are opposite.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=.57cm,y=.57cm,font=\small]
\node[text=inkBlue] at (11,2.1)
  {Hook lengths of $\lambda=(4,2)=(3,0\mid1,0)$};
\foreach \x/\y/\h in {9/1/5,10/1/4,11/1/2,12/1/1,9/0/2,10/0/1}{
 \fill[black!3] (\x,\y) rectangle +(1,-1);
 \draw[mutedGray] (\x,\y) rectangle +(1,-1);
 \node at (\x+.5,\y-.5) {$\h$};
}
\draw[inkBlue,very thick] (9,1) rectangle +(1,-1);
\draw[warmRed,very thick] (10,1) rectangle +(1,-1);
\node[anchor=east,text=inkBlue] at (8.7,.5) {unique largest};
\node[anchor=west,text=warmRed] at (13.4,.5) {unique second-largest};
\draw[-Stealth,thick,inkBlue] (9.5,-2.2)--(4.5,-4.0)
 node[midway,above,sloped] {rim hook of length $5$};
\draw[-Stealth,thick,warmRed] (11,-2.2)--(18,-4.0)
 node[midway,above,sloped] {rim hook of length $4$};
\foreach \shift in {0,14}{
 \foreach \x/\y in {0/0,1/0,2/0,3/0,0/-1,1/-1}{
  \fill[warmRed!17] (\shift+\x,-4.8+\y) rectangle +(1,-1);
  \draw[mutedGray] (\shift+\x,-4.8+\y) rectangle +(1,-1);
 }
}
\filldraw[fill=paleBlue,draw=mutedGray] (0,-4.8) rectangle +(1,-1);
\foreach \y in {0,-1}
 \filldraw[fill=paleBlue,draw=mutedGray] (14,-4.8+\y) rectangle +(1,-1);
\draw[-Stealth,thick,inkBlue] (4.6,-5.6)--(6.4,-5.6);
\draw[-Stealth,thick,warmRed] (18.6,-5.6)--(20.4,-5.6);
\filldraw[fill=paleBlue,draw=mutedGray] (7,-4.8) rectangle +(1,-1);
\foreach \y in {0,-1}
 \filldraw[fill=paleBlue,draw=mutedGray] (21,-4.8+\y) rectangle +(1,-1);
\node[align=center] at (4,-8.8)
 {$ (3,0\mid1,0)\longmapsto(0\mid0)$\\[3pt]
  $\chi^{(4,2)}(5,1)=-\chi^{(1)}(1)=-1$\\[3pt]
  two cycles, even permutation};
\node[align=center] at (18,-8.8)
 {$ (3,0\mid1,0)\longmapsto(0\mid1)$\\[3pt]
  $\chi^{(4,2)}(4,1,1)=-\chi^{(1,1)}(1,1)=-1$\\[3pt]
  three cycles, odd permutation};
\end{tikzpicture}
\caption{The two removals used by Lemma~\ref{char:parities}, worked out
for $(4,2)$. The grid records every hook length, so the uniqueness of
the lengths $5$ and $4$ is visible. Red cells are removed and blue cells
remain. Both rim hooks meet two rows and hence contribute sign $-1$.
The principal removal leaves a self-conjugate partition; the second
removal leaves $(1,1)$ and gives the opposite permutation parity.}
\label{char:hook-figure}
\end{figure}

\subsection{Permutations with prescribed relative cycles}

We next place these character values on matchings whose union has
few components. The relative permutation $\sigma^{-1}\tau$
records those components: each of its cycles becomes an alternating
cycle in the bipartite union of the two matchings.

We use the following sufficient case of Boccara's factorization
 theorem \cite{Boc}. If cycle types $\alpha,\beta\vdash n$ have
$a,b$ parts and
\begin{equation}\label{char:boccara}
                  a+b\le n-1,\qquad a+b\equiv n+1\pmod2,
\end{equation}
there are permutations $\sigma,\tau$ of those types such that
$\sigma^{-1}\tau$ is an $n$-cycle. We apply it as follows:
\[
\begin{array}{c|c|c}
 &\text{endpoint cycle types}&a+b\\ \hline
 n\text{ odd}&(h_1,\ldots,h_d),\ (h_1,\ldots,h_d)&2d\\
 n\text{ even},\ \lambda\ne\lambda'
   &(h_1,\ldots,h_d),\ \mu\text{ from Lemma~\ref{char:parities}}
   &2d+1.
\end{array}
\]
The parity condition in \eqref{char:boccara} is immediate.
For the size condition, a rank-$d$ diagram contains a $d\times d$
square, so $n\ge d^2$. This proves the inequality for $d\ge3$.
For $d=1,2$ it follows directly, except for $n=2$ and for the
self-conjugate partition $(2,2)$ in size four. We treat these in
the final step below.

If $n$ is even and $\lambda=\lambda'$, its character vanishes on
odd permutations. The relative permutation of two supported
matchings must therefore be even. Two even-length cycles meet
this parity requirement and will still leave only four matchings
to consider.

\begin{lemma}\label{char:two-cycles}
Let $h_1>\cdots>h_d$ be distinct positive odd integers, with $d$
positive and even. There are permutations $\sigma,\tau$ of type
$(h_1,\ldots,h_d)$ such that $\sigma^{-1}\tau$ consists of exactly
two cycles, both of even length.
\end{lemma}

\begin{proof}
Begin with two lengths $h>k$. On four labels take
\[
 \sigma=(1\ 2\ 3),\qquad \tau=(1\ 4\ 2),\qquad
                    \sigma^{-1}\tau=(1\ 4)(2\ 3).
\]
We can increase an endpoint cycle by two without changing the
number or parity of the relative cycles. At a label $e$, insert
two new labels $a,b$ in opposite orders:
\[
 \begin{array}{ll}
 \sigma:& e\longmapsto a\longmapsto b\longmapsto\sigma(e),\\
 \tau:& e\longmapsto b\longmapsto a\longmapsto\tau(e).
 \end{array}
\]
Indeed, if $\pi=\sigma^{-1}\tau$ and $p=\pi^{-1}(e)$, the
corresponding relative segment changes by
\[
 p\longmapsto e\longmapsto\pi(e)
   \quad\rightsquigarrow\quad
 p\longmapsto b\longmapsto e\longmapsto a\longmapsto\pi(e).
\]
Only one relative cycle grows, and it grows by two.

Initially, label $3$ lies in the large $\sigma$-cycle and the small
$\tau$-cycle, while label $4$ has the reverse property. Make
$(k-1)/2$ insertions at each label. Both endpoint types become
$(k+2,k)$. Label $1$ belongs to the large cycle of both endpoints;
$(h-k-2)/2$ insertions there give type $(h,k)$.

For example, the insertions at $3$ and $4$ give type $(5,3)$:
\[
 \begin{aligned}
 \sigma&=(1\ 2\ 3\ 5\ 6)(4\ 7\ 8),\\
 \tau&=(1\ 4\ 8\ 7\ 2)(3\ 6\ 5),\\
 \sigma^{-1}\tau&=(1\ 8\ 4\ 7)(2\ 6\ 3\ 5).
 \end{aligned}
\]

To combine two pairs of odd lengths, we need a label $x$ such that
$x$ and $\sigma^{-1}(x)$ lie in different relative cycles. Such a
label exists: otherwise both even relative-cycle supports would
be $\sigma$-invariant, so each would be one of its two odd-length
endpoint cycles, which is impossible.

Take the disjoint union of two constructed pairs, and choose
such labels $x,y$ in the respective pairs. Put $t=(x\ y)$, keep
$\sigma$ fixed and replace $\tau$ by its conjugate $t\tau t$.
Its cycle type is unchanged, while
\[
                \sigma^{-1}t\tau t
                      =(\sigma^{-1}t\sigma)\,\pi\,t.
\]
Write $A,B$ for the relative-cycle supports containing $x$ and
$\sigma^{-1}(x)$, and $C,D$ for those containing $y$ and
$\sigma^{-1}(y)$. The rightmost transposition joins $A$ to $C$;
the leftmost joins $B$ to $D$. Thus
\[
                   (A,B)\sqcup(C,D)
                        \longmapsto(A\cup C,B\cup D).
\]
The two new cycles are even, and the crossing at $x$ persists.
Repeat this operation for $(h_1,h_2),(h_3,h_4),\ldots$.
\end{proof}

\subsection{The supporting matchings}

Let the disjoint cycles of $\pi=\sigma^{-1}\tau$ be
$C_1,\ldots,C_q$, with no fixed points. A matching in the union
of $P_\sigma$ and $P_\tau$ must make the same choice all around
each alternating component. Hence its permutation and sign are
\begin{equation}\label{char:matching-choices}
 \sigma_T=\sigma\prod_{j\in T}C_j,\qquad
 \sgn(\sigma_T)=\sgn(\sigma)
                  (-1)^{\sum_{j\in T}(|C_j|-1)},
 \quad T\subseteq\{1,\ldots,q\}.
\end{equation}
There are $2^q$ matchings. We use $q=1$ when Boccara's theorem
applies, and $q=2$ when character parity must eliminate
the two mixed choices.

\begin{proof}[Proof of Theorem~\ref{char:degeneration}]
Give the two chosen matchings weight two and the other entries
weight one. In the Boccara constructions, $\sigma^{-1}\tau$ is
an $n$-cycle. Equation~\eqref{char:matching-choices} then leaves
exactly the two chosen matchings, so
\[
                   \inw I_\lambda
                       =\chi^\lambda(\sigma)P_\sigma
                        +\chi^\lambda(\tau)P_\tau,
\]
with both coefficients units. For $n=2$, the determinant and
permanent already have this form.

Now let $n$ be even and $\lambda=\lambda'$. Its principal hook
lengths are distinct and odd; their number is even because their
sum is even. Lemma~\ref{char:two-cycles} gives two endpoint
permutations of that type. There are now two relative cycles, both of even length. The four
choices in \eqref{char:matching-choices} have signs
\[
 \begin{array}{c|cccc}
 T&\varnothing&\{1\}&\{2\}&\{1,2\}\\ \hline
 \sgn(\sigma_T)&+1&-1&-1&+1.
 \end{array}
\]
The chosen permutations are even because all their cycles have
odd length. Since
\[
                  \chi^\lambda=\operatorname{sgn}\chi^\lambda,
\]
both mixed coefficients vanish in $\Z$. The endpoint coefficients
are the units in \eqref{char:principal}, so precisely their two
monomials survive. In both constructions the relative permutation
has no fixed point, which is equivalent to
$\sigma(i)\ne\tau(i)$ for every $i$. Their variable supports are
therefore disjoint.
\end{proof}

For $\lambda=(2,2)$, the endpoints in the proof have coefficient
$-1$. Put
\[
 A_0=x_{12}x_{44},\quad A_1=x_{14}x_{42},\qquad
 B_0=x_{23}x_{31},\quad B_1=x_{21}x_{33}.
\]
Each factor records the choice on one alternating cycle. The four
products $A_iB_j$ and their character values appear in
Figure~\ref{char:face-figure}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,
 vertex/.style={circle,draw=mutedGray,fill=white,inner sep=2pt}]
\node[text=inkBlue] at (3.0,.85) {Relative cycle $(14)$};
\node[text=inkBlue] at (10.4,.85) {Relative cycle $(23)$};
\node[vertex] (r1) at (1.6,0) {$r_1$};
\node[vertex] (r4) at (1.6,-1.25) {$r_4$};
\node[vertex] (c2) at (4.4,0) {$c_2$};
\node[vertex] (c4) at (4.4,-1.25) {$c_4$};
\draw[inkBlue,thick] (r1)--node[above] {$x_{12}$}(c2);
\draw[inkBlue,thick] (r4)--node[below] {$x_{44}$}(c4);
\draw[warmRed,thick] (r1)--node[pos=.23,above,sloped] {$x_{14}$}(c4);
\draw[warmRed,thick] (r4)--node[pos=.23,below,sloped] {$x_{42}$}(c2);
\node[vertex] (r2) at (9,0) {$r_2$};
\node[vertex] (r3) at (9,-1.25) {$r_3$};
\node[vertex] (c3) at (11.8,0) {$c_3$};
\node[vertex] (c1) at (11.8,-1.25) {$c_1$};
\draw[inkBlue,thick] (r2)--node[above] {$x_{23}$}(c3);
\draw[inkBlue,thick] (r3)--node[below] {$x_{31}$}(c1);
\draw[warmRed,thick] (r2)--node[pos=.23,above,sloped] {$x_{21}$}(c1);
\draw[warmRed,thick] (r3)--node[pos=.23,below,sloped] {$x_{33}$}(c3);
\node[align=center] at (3,-2.12)
 {$\textcolor{inkBlue}{A_0=x_{12}x_{44}}$\quad
  $\textcolor{warmRed}{A_1=x_{14}x_{42}}$};
\node[align=center] at (10.4,-2.12)
 {$\textcolor{inkBlue}{B_0=x_{23}x_{31}}$\quad
  $\textcolor{warmRed}{B_1=x_{21}x_{33}}$};
\node at (6.7,-2.85) {A perfect matching chooses one colour on each component.};

\node at (1.28,-3.35) {$A_0B_0$};
\node[font=\scriptsize,text=mutedGray] at (-0.10,-4.24) {$1$};
\node[font=\scriptsize,text=mutedGray] at (0.39,-3.76) {$1$};
\filldraw[fill=white,draw=mutedGray!45] (0.10,-4.52) rectangle +(.57,.57);
\filldraw[fill=inkBlue!25,draw=mutedGray!45] (0.67,-4.52) rectangle +(.57,.57);
\fill[inkBlue] (0.95,-4.24) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (1.24,-4.52) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (1.81,-4.52) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (-0.10,-4.80) {$2$};
\node[font=\scriptsize,text=mutedGray] at (0.95,-3.76) {$2$};
\filldraw[fill=black!9,draw=mutedGray!45] (0.10,-5.09) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (0.67,-5.09) rectangle +(.57,.57);
\filldraw[fill=inkBlue!25,draw=mutedGray!45] (1.24,-5.09) rectangle +(.57,.57);
\fill[inkBlue] (1.52,-4.80) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (1.81,-5.09) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (-0.10,-5.38) {$3$};
\node[font=\scriptsize,text=mutedGray] at (1.52,-3.76) {$3$};
\filldraw[fill=inkBlue!25,draw=mutedGray!45] (0.10,-5.66) rectangle +(.57,.57);
\fill[inkBlue] (0.39,-5.38) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (0.67,-5.66) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (1.24,-5.66) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (1.81,-5.66) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (-0.10,-5.95) {$4$};
\node[font=\scriptsize,text=mutedGray] at (2.09,-3.76) {$4$};
\filldraw[fill=white,draw=mutedGray!45] (0.10,-6.23) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (0.67,-6.23) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (1.24,-6.23) rectangle +(.57,.57);
\filldraw[fill=inkBlue!25,draw=mutedGray!45] (1.81,-6.23) rectangle +(.57,.57);
\fill[inkBlue] (2.10,-5.95) circle (2.6pt);
\node[align=center] at (1.28,-6.82) {$(123)$\\$\chi=-1$, even};
\node at (4.88,-3.35) {$A_1B_0$};
\node[font=\scriptsize,text=mutedGray] at (3.50,-4.24) {$1$};
\node[font=\scriptsize,text=mutedGray] at (3.99,-3.76) {$1$};
\filldraw[fill=white,draw=mutedGray!45] (3.70,-4.52) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (4.27,-4.52) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (4.84,-4.52) rectangle +(.57,.57);
\filldraw[fill=warmRed!25,draw=mutedGray!45] (5.41,-4.52) rectangle +(.57,.57);
\fill[warmRed] (5.70,-4.24) circle (2.6pt);
\node[font=\scriptsize,text=mutedGray] at (3.50,-4.80) {$2$};
\node[font=\scriptsize,text=mutedGray] at (4.55,-3.76) {$2$};
\filldraw[fill=black!9,draw=mutedGray!45] (3.70,-5.09) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (4.27,-5.09) rectangle +(.57,.57);
\filldraw[fill=inkBlue!25,draw=mutedGray!45] (4.84,-5.09) rectangle +(.57,.57);
\fill[inkBlue] (5.12,-4.80) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (5.41,-5.09) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (3.50,-5.38) {$3$};
\node[font=\scriptsize,text=mutedGray] at (5.12,-3.76) {$3$};
\filldraw[fill=inkBlue!25,draw=mutedGray!45] (3.70,-5.66) rectangle +(.57,.57);
\fill[inkBlue] (3.99,-5.38) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (4.27,-5.66) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (4.84,-5.66) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (5.41,-5.66) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (3.50,-5.95) {$4$};
\node[font=\scriptsize,text=mutedGray] at (5.70,-3.76) {$4$};
\filldraw[fill=white,draw=mutedGray!45] (3.70,-6.23) rectangle +(.57,.57);
\filldraw[fill=warmRed!25,draw=mutedGray!45] (4.27,-6.23) rectangle +(.57,.57);
\fill[warmRed] (4.56,-5.95) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (4.84,-6.23) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (5.41,-6.23) rectangle +(.57,.57);
\node[align=center] at (4.88,-6.82) {$(1423)$\\$\chi=0$, odd};
\node at (8.48,-3.35) {$A_0B_1$};
\node[font=\scriptsize,text=mutedGray] at (7.10,-4.24) {$1$};
\node[font=\scriptsize,text=mutedGray] at (7.58,-3.76) {$1$};
\filldraw[fill=white,draw=mutedGray!45] (7.30,-4.52) rectangle +(.57,.57);
\filldraw[fill=inkBlue!25,draw=mutedGray!45] (7.87,-4.52) rectangle +(.57,.57);
\fill[inkBlue] (8.15,-4.24) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (8.44,-4.52) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (9.01,-4.52) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (7.10,-4.80) {$2$};
\node[font=\scriptsize,text=mutedGray] at (8.15,-3.76) {$2$};
\filldraw[fill=warmRed!25,draw=mutedGray!45] (7.30,-5.09) rectangle +(.57,.57);
\fill[warmRed] (7.58,-4.80) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (7.87,-5.09) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (8.44,-5.09) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (9.01,-5.09) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (7.10,-5.38) {$3$};
\node[font=\scriptsize,text=mutedGray] at (8.72,-3.76) {$3$};
\filldraw[fill=black!9,draw=mutedGray!45] (7.30,-5.66) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (7.87,-5.66) rectangle +(.57,.57);
\filldraw[fill=warmRed!25,draw=mutedGray!45] (8.44,-5.66) rectangle +(.57,.57);
\fill[warmRed] (8.72,-5.38) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (9.01,-5.66) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (7.10,-5.95) {$4$};
\node[font=\scriptsize,text=mutedGray] at (9.29,-3.76) {$4$};
\filldraw[fill=white,draw=mutedGray!45] (7.30,-6.23) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (7.87,-6.23) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (8.44,-6.23) rectangle +(.57,.57);
\filldraw[fill=inkBlue!25,draw=mutedGray!45] (9.01,-6.23) rectangle +(.57,.57);
\fill[inkBlue] (9.29,-5.95) circle (2.6pt);
\node[align=center] at (8.48,-6.82) {$(12)$\\$\chi=0$, odd};
\node at (12.08,-3.35) {$A_1B_1$};
\node[font=\scriptsize,text=mutedGray] at (10.70,-4.24) {$1$};
\node[font=\scriptsize,text=mutedGray] at (11.19,-3.76) {$1$};
\filldraw[fill=white,draw=mutedGray!45] (10.90,-4.52) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (11.47,-4.52) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (12.04,-4.52) rectangle +(.57,.57);
\filldraw[fill=warmRed!25,draw=mutedGray!45] (12.61,-4.52) rectangle +(.57,.57);
\fill[warmRed] (12.89,-4.24) circle (2.6pt);
\node[font=\scriptsize,text=mutedGray] at (10.70,-4.80) {$2$};
\node[font=\scriptsize,text=mutedGray] at (11.76,-3.76) {$2$};
\filldraw[fill=warmRed!25,draw=mutedGray!45] (10.90,-5.09) rectangle +(.57,.57);
\fill[warmRed] (11.19,-4.80) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (11.47,-5.09) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (12.04,-5.09) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (12.61,-5.09) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (10.70,-5.38) {$3$};
\node[font=\scriptsize,text=mutedGray] at (12.32,-3.76) {$3$};
\filldraw[fill=black!9,draw=mutedGray!45] (10.90,-5.66) rectangle +(.57,.57);
\filldraw[fill=white,draw=mutedGray!45] (11.47,-5.66) rectangle +(.57,.57);
\filldraw[fill=warmRed!25,draw=mutedGray!45] (12.04,-5.66) rectangle +(.57,.57);
\fill[warmRed] (12.33,-5.38) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (12.61,-5.66) rectangle +(.57,.57);
\node[font=\scriptsize,text=mutedGray] at (10.70,-5.95) {$4$};
\node[font=\scriptsize,text=mutedGray] at (12.89,-3.76) {$4$};
\filldraw[fill=white,draw=mutedGray!45] (10.90,-6.23) rectangle +(.57,.57);
\filldraw[fill=warmRed!25,draw=mutedGray!45] (11.47,-6.23) rectangle +(.57,.57);
\fill[warmRed] (11.76,-5.95) circle (2.6pt);
\filldraw[fill=white,draw=mutedGray!45] (12.04,-6.23) rectangle +(.57,.57);
\filldraw[fill=black!9,draw=mutedGray!45] (12.61,-6.23) rectangle +(.57,.57);
\node[align=center] at (12.08,-6.82) {$(142)$\\$\chi=-1$, even};
\node[draw=inkBlue,fill=paleBlue,inner sep=7pt] at (6.65,-7.8)
 {$\inw I_{(2,2)}=-A_0B_0+0\,A_1B_0+0\,A_0B_1-A_1B_1$};
\end{tikzpicture}
\caption{The full four-matching calculation for $(2,2)$. The two
bipartite components have rows $r_i$ and columns $c_j$. Blue edges
belong to $\sigma=(123)$ and red edges to $\tau=(142)$.
The lower panels show all four permutation matrices; the shaded
positions are precisely the entries of weight two. Each monomial has
weight eight. Changing the choice on one component is an odd
transposition of the matching, so its character coefficient is zero.
The two surviving permutations have disjoint supports and coefficient
$-1$. Every coefficient in the calculation is integral.}
\label{char:face-figure}
\end{figure}

\begin{remark}\label{char:coefficient-scope}
The proof also identifies which coefficients matter. For a single
alternating cycle, only the two endpoint coefficients are prescribed;
all other matching coefficients are arbitrary. For two alternating
cycles, prescribe zero on the two mixed matchings and nonzero scalars
on the endpoints; coefficients outside this four-matching face remain
arbitrary. In both cases every strictly lower-weight term may vary,
whether or not it is a permutation monomial. In particular every
polynomial of total degree less than $n$ has weight at most
$2n-2<2n$. Over a coefficient ring, invert the endpoint coefficients
to obtain the corresponding universal family.
\end{remark}

\section{Binomial degenerations and all target jets}\label{sec:binomial}

The geometric input is a binomial whose two squarefree monomials use
disjoint variables. Let $f\in k[x_1,\ldots,x_N]$ and suppose that a
positive integral weight has initial form
\begin{equation}\label{eq:binomial-hypothesis}
 \inw f=g=a\prod_{i=1}^r u_i-b\prod_{j=1}^s v_j,
 \qquad a,b\in k^*,\quad r,s\ge1,
\end{equation}
where all displayed variables are distinct; unused variables are
allowed. For $x(t)=\sum_{j=0}^m x^{(j)}t^j$, write
$f_j=[t^j]f(x(t))$.

\begin{theorem}\label{bin:criterion}
Under \eqref{eq:binomial-hypothesis}, every fibre
\[
 Z_{m,a}=V(f_0-a_0,\ldots,f_m-a_m)
     \subset\A^{N(m+1)}_k
\]
is a geometrically integral normal complete intersection of dimension
$(m+1)(N-1)$. The map $J_m(f)$ is faithfully flat for every $m$.
In characteristic zero every scalar fibre $V(f-c)$ is terminal.
\end{theorem}

\subsection{The order strata of the binomial model}

Rescaling one variable reduces the initial hypersurface to
\[
 B_{r,s}=V(U-V),\qquad
 U=\prod_{i=1}^r u_i,\quad V=\prod_{j=1}^s v_j.
\]
The orders of the factors determine both the number of coefficients
forced to vanish and the number of product equations that remain.

\begin{lemma}\label{bin:normal}
For every field and every $m\ge0$, the scheme $J_m(B_{r,s})$ is a
geometrically integral normal complete intersection of dimension
$D=(m+1)(r+s-1)$.
\end{lemma}

\begin{proof}
Give the zero truncated series order $m+1$. Fix the individual orders
\[
 a_i=\ord_tu_i(t),\quad b_j=\ord_tv_j(t),
 \qquad A=\sum_i a_i,\quad B=\sum_j b_j.
\]
Fixing these orders imposes $A+B$ zero coefficients and open
nonvanishing conditions on the first remaining coefficients.
There are two possible regimes.

If $\min(A,B)\le m$, equality of the products forces
$A=B=q\le m$. Write $u_i=t^{a_i}\widehat u_i$ and
$v_j=t^{b_j}\widehat v_j$, with unit series $\widehat u_i,
\widehat v_j$. The surviving equation is
\[
 \prod_i\widehat u_i=\prod_j\widehat v_j
                 \pmod {t^{m+1-q}}.
\]
It determines the first $m+1-q$ coefficients of one unit factor;
its remaining coefficients are free. Thus the stratum is smooth
and irreducible, and
\begin{equation}\label{eq:stratum-finite}
 \dim=(r+s)(m+1)
       -\underbrace{2q}_{\text{fixed zero coefficients}}
       -\underbrace{(m+1-q)}_{\text{surviving equations}}
       =D-q.
\end{equation}
If $A,B\ge m+1$, both products are zero in $k[t]/t^{m+1}$.
There are no further equations, so the stratum is smooth and
irreducible of dimension
\begin{equation}\label{eq:stratum-zero}
 (r+s)(m+1)-A-B
      =D-\bigl(A+B-(m+1)\bigr)\le D-(m+1).
\end{equation}
Figure~\ref{fig:orders} works out the count for $a=b=(1,1,0)$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.68cm,y=.61cm]
 \fill[paleBlue] (4,4) rectangle (6.2,6.2);
 \draw[->,mutedGray] (0,0)--(6.5,0) node[right] {$A$};
 \draw[->,mutedGray] (0,0)--(0,6.5) node[above] {$B$};
 \draw[inkBlue,thick] (0,0)--(3,3);
 \foreach \q in {0,1,2,3}{\fill[inkBlue] (\q,\q) circle[radius=2.3pt];}
 \draw[mutedGray,dashed] (4,0)--(4,6.2);
 \draw[mutedGray,dashed] (0,4)--(6.2,4);
 \node[below] at (4,0) {$m+1=4$};
 \node[left] at (0,4) {$4$};
 \node[align=center,text=inkBlue] at (5.1,5.1)
    {$A,B\ge4$\\products\\vanish};
 \node[anchor=west,text=inkBlue] at (.3,3.5) {$A=B=q\le3$};
\end{scope}
\node[text=inkBlue] at (10,4.12) {A stratum with $r=s=3$, $m=3$, $q=2$};
\foreach \name/\shift in {u/6.1,v/10.3}{
 \foreach \j in {0,1,2,3}{
  \node[text=mutedGray] at ({\shift+.65*\j},3.5) {$t^{\j}$};
 }
 \foreach \i/\ord in {1/1,2/1,3/0}{
  \node[anchor=east] at ({\shift-.42},{3.2-.62*\i}) {$\name_\i$};
  \foreach \j in {0,1,2,3}{
   \ifnum\j<\ord
    \def\entry{0}\def\entrycol{mutedGray}\def\entryfill{black!5}
   \else\ifnum\j=\ord
    \def\entry{\ast}\def\entrycol{inkBlue}\def\entryfill{paleBlue}
   \else
    \def\entry{\bullet}\def\entrycol{black}\def\entryfill{white}
   \fi\fi
   \filldraw[fill=\entryfill,draw=mutedGray!35]
    ({\shift+.65*\j-.31},{2.89-.62*\i}) rectangle +(.62,.62);
   \node[text=\entrycol] at ({\shift+.65*\j},{3.2-.62*\i}) {$\entry$};
  }
 }
}
\node[align=center] at (9.3,.33)
 {$U-V=t^2(\widehat U-\widehat V)$\\[3pt]
  $[t^2](U-V)=[t^3](U-V)=0$};
\node[align=center,text=inkBlue] at (9.3,-.70)
 {$\dim S=24-\underbrace{4}_{2q}-\underbrace{2}_{m+1-q}=18=D-q$};
\end{tikzpicture}
\caption{The two regimes of the order stratification, shown for $m=3$.
The left panel records the possible total orders. The right panel fixes
$a=b=(1,1,0)$: four coefficients vanish, the blue stars are nonzero
leading coefficients, and dots are free coefficients. Factoring $t^2$
leaves two product equations. Thus a loss of four coordinates removes
two equations and lowers the dimension by two. In the upper quadrant
of the left panel there are no product equations, and the dimension
loss is $A+B-(m+1)$.}
\label{fig:orders}
\end{figure}

The all-unit stratum, where $q=0$, is the unique stratum of dimension
$D$. Every irreducible component has dimension at least $D$, because
there are $m+1$ equations in $(r+s)(m+1)$ variables. Hence every
component meets the all-unit stratum, and its irreducibility forces
one component. The equations have the expected height and form a
regular sequence. The resulting Cohen--Macaulay scheme has no
embedded associated primes, and it is smooth on the dense all-unit
stratum; it is therefore reduced and integral.

If $r=1$ or $s=1$, the hypersurface and all its jets are smooth.
Otherwise
\[
 \Sing B_{r,s}
 =\{\text{at least two }u_i\text{ and at least two }v_j
                                      \text{ vanish}\}.
\]
A jet centred there has $A,B\ge2$. In the first regime its
codimension is $q\ge2$ by \eqref{eq:stratum-finite}; in the second
it is at least $m+1\ge2$ when $m\ge1$. For $m=0$, the displayed
singular locus has codimension three in $B_{r,s}$. Jets over the
smooth locus are smooth, so $J_m(B_{r,s})$ is regular in codimension
one. Its complete-intersection property gives $S_2$, and Serre's
criterion proves normality. The argument works over every field
extension.
\end{proof}

\subsection{Why the initial equations generate the initial ideal}

Passing from initial equations to the initial ideal requires control
of cancellation. A regular sequence of initial forms provides it.

\begin{lemma}\label{bin:filtered}
Let $S=k[z_1,\ldots,z_v]$ have a positive integral weight filtration.
If the initial forms $q_i=\inw h_i$ of $h_1,\ldots,h_c$ form a regular
sequence, then
\[
 \inw(h_1,\ldots,h_c)=(q_1,\ldots,q_c),\qquad
 \gr\bigl(S/(h_1,\ldots,h_c)\bigr)\simeq S/(q_1,\ldots,q_c).
\]
The $h_i$ also form a regular sequence.
\end{lemma}

\begin{proof}
Set $R_i=S/(h_1,\ldots,h_i)$ and proceed by induction. If
$\gr R_{i-1}=S/(q_1,\ldots,q_{i-1})$, then $q_i$ is a
nonzerodivisor there. For every nonzero $a\in R_{i-1}$,
\[
 \inw(h_i a)=q_i\inw(a)\ne0,
 \qquad \deg_w(h_i a)=\deg_w(h_i)+\deg_w(a).
\]
Thus multiplication by $h_i$ is injective and preserves the exact
filtration degree. Its cokernel has associated graded sequence
\[
 0\longrightarrow \gr R_{i-1}(-\deg_w h_i)
    \xrightarrow{\ q_i\ }\gr R_{i-1}
    \longrightarrow\gr R_i\longrightarrow0.
\]
This proves both assertions at each step.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bin:criterion}]
Give every coefficient $x_i^{(j)}$ the original weight $w_i$.
A monomial in a jet coefficient then retains the weight of the
monomial from which it came. With $g_j=[t^j]g(x(t))$, positivity
of the weights gives
\begin{equation}\label{eq:all-target-initial}
                   \inw(f_j-a_j)=g_j\qquad(0\le j\le m).
\end{equation}
Each $g_j$ is nonzero: the monomial
$u_1^{(j)}\prod_{i>1}u_i^{(0)}$ has coefficient $a\ne0$.
By Lemma~\ref{bin:normal}, these initial equations form a regular
sequence. Lemma~\ref{bin:filtered} therefore gives
\[
 \gr k[Z_{m,a}]
   \simeq k[x^{(0)},\ldots,x^{(m)}]/(g_0,\ldots,g_m)
   \simeq k[J_m(B_{r,s})][\text{unused coefficient variables}].
\]
The right-hand side is a geometrically normal domain. Normality
and integrality pass from a positive-weight initial quotient to the
original quotient \cite[Proposition~3.12(b)]{BC}. The same graded
identification gives nonemptiness and the complete-intersection
dimension $(m+1)(N-1)$.

All geometric fibres have this dimension. Miracle flatness for the
map between regular affine spaces gives flatness, and nonemptiness
gives faithful flatness. In characteristic zero, apply
\cite[Theorem~1.3]{EM} to the normal jet schemes of each scalar fibre
$V(f-c)$ to obtain terminality.
\end{proof}

The corresponding flat degeneration can be written for the entire
fibre ideal. If $d=\deg_w f$, put
\[
 \widetilde f(\tau,x)
   =\tau^d f(\tau^{-w_1}x_1,\ldots,\tau^{-w_N}x_N),
 \qquad
 \widetilde F_j=[t^j]\widetilde f(\tau,x(t))-\tau^d a_j.
\]
The equations $\widetilde F_j=0$ specialize at $\tau=0$ to
$g_j=0$ and at $\tau=1$ to $f_j=a_j$. Their flatness follows from
Lemma~\ref{bin:filtered}. This formula shows directly why nonconstant
target jets require no additional hypothesis.

\section{Rational fibres, integral families and target strata}\label{sec:geometry}

The binomial criterion proves normality and integrality. Multilinearity
now gives a dense affine chart, a smooth section over the integers, and
an isomorphism between fibres whose targets have the same order.
These descriptions also make the divisor class groups accessible: over
the smooth scalar locus, the jet projection is a tower of affine-space
torsors.

\subsection{A dense rational chart and a smooth section}

\begin{proposition}\label{geom:rational}
Every fibre of every immanant jet map is rational over its ground field.
Each map has a section defined over $\Z$ through its smooth locus.
\end{proposition}

\begin{proof}
Choose an entry $z$ occurring in one of the unit monomials of
Theorem~\ref{char:degeneration}, and let $y$ denote the other entries.
Multilinearity gives
\[
                       I_\lambda=A(y)z+B(y).
\]
The unit monomial shows that $A$ is nonzero over every field. On the
open subset $A(y^{(0)})\ne0$, the truncated series $A(y(t))$ is a unit,
so the jet equations have the unique solution
\begin{equation}\label{eq:rational-chart}
        z(t)=\frac{a(t)-B(y(t))}{A(y(t))}\pmod {t^{m+1}}.
\end{equation}
Thus this open subset of the fibre is isomorphic to
$D(A(y^{(0)}))\subset\A^{(m+1)(n^2-1)}$. It is nonempty and is dense
by integrality, proving rationality.

For the section, choose $\sigma$ with
$\chi^\lambda(\sigma)=\epsilon\in\{1,-1\}$ and define
\[
 x_{i,j}(t)=
 \begin{cases}
  \epsilon a(t),&(i,j)=(1,\sigma(1)),\\
  1,&j=\sigma(i),\ i>1,\\
  0,&j\ne\sigma(i).
 \end{cases}
\]
Then
\[
 I_\lambda(X(t))=\epsilon^2a(t)=a(t),\qquad
 \frac{\partial(I_{\lambda,0},\ldots,I_{\lambda,m})}
      {\partial(x_{1,\sigma(1)}^{(0)},\ldots,x_{1,\sigma(1)}^{(m)})}
      =\epsilon\,\mathrm{Id}_{m+1}.
\]
Thus the section is defined over $\Z$ and lies in the relative smooth
locus. The formula also covers $n=1$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
 \node[anchor=north west,text=inkBlue] at (0,0)
      {\textbf{Solving one coefficient at a time}};
 \node[anchor=north west,inner sep=0pt] at (0,-.65) {$
 \begin{pmatrix}
 g_0&0&0&0\\g_1&g_0&0&0\\g_2&g_1&g_0&0\\g_3&g_2&g_1&g_0
 \end{pmatrix}
 \begin{pmatrix}z_0\\z_1\\z_2\\z_3\end{pmatrix}
 =\begin{pmatrix}a_0-b_0\\a_1-b_1\\a_2-b_2\\a_3-b_3\end{pmatrix}$};
 \node[anchor=north west,align=left] at (0,-3.02)
      {$g_j=[t^j]A(y(t)),\quad b_j=[t^j]B(y(t))$\\[3pt]
       $g_0\ne0\ \Longrightarrow\ \det=g_0^4\ne0$};
 \draw[mutedGray!40] (8.15,.04)--(8.15,-3.95);
 \node[anchor=north west,text=inkBlue] at (8.6,0)
      {\textbf{A section over $\Z$}};
 \node[anchor=north west,inner sep=0pt] at (8.6,-.65) {$
 \bigl(x_{i,\sigma(j)}(t)\bigr)=
 \begin{pmatrix}
 \textcolor{warmRed}{\epsilon a(t)}&0&\cdots&0\\
 0&\textcolor{inkBlue}{1}&&\vdots\\
 \vdots&&\ddots&0\\
 0&\cdots&0&\textcolor{inkBlue}{1}
 \end{pmatrix}$};
 \node[anchor=north west,align=left] at (8.6,-3.02)
      {$I_\lambda(X(t))=a(t)$\\[3pt]
       $\text{Jacobian block}=\epsilon\,\mathrm{Id}$};
\end{tikzpicture}
\caption{Multilinearity writes $I_\lambda=A(y)z+B(y)$. On $A(y^{(0)})\ne0$,
the coefficient equations form a triangular system, shown for order
three on the left; every choice of the other coefficient variables
determines $z(t)$. On the right, columns are ordered by a permutation
with character value $\epsilon=\pm1$. Its section has an invertible
Jacobian minor over every field and over $\Z$.}
\label{fig:rational-section}
\end{figure}

\subsection{The morphisms over the integers}

\begin{proposition}\label{geom:integral}
Over $\Z$, every $J_m(I_\lambda)$ is faithfully flat and a relative
complete intersection with geometrically normal integral fibres.
After base change to a normal Noetherian base, each family obtained
by prescribing a target jet has normal total space. Over an integral
base its total space is integral.
\end{proposition}

\begin{proof}
Put $B=\Z[a_0,\ldots,a_m]$. The fibre family is
\[
 \Spec B[x_{ij}^{(h)}]/(I_{\lambda,0}-a_0,\ldots,I_{\lambda,m}-a_m).
\]
Over every residue field of $B$, Theorem~\ref{bin:criterion} gives a
nonempty complete intersection of the expected dimension. The
fibrewise regular-sequence criterion lifts this regular sequence and
the flatness of each successive quotient over $B$
\cite[Tags~00MG and 00SV]{Stacks}. The section proves surjectivity.
These properties persist under arbitrary base change. Flatness with
geometrically normal fibres over a normal Noetherian base gives a
normal total space \cite[Tag~0C22]{Stacks}. Over an integral base,
flatness embeds the coordinate ring into its integral generic fibre,
so the total space is integral.
\end{proof}

The same argument applies to the coefficient families described after
Theorem~\ref{char:degeneration}: invert the two endpoint coefficients
and, in the two-cycle construction, impose the two mixed coefficient
vanishings. Every coefficient outside the selected face is arbitrary.
More generally, any finite set of lower-weight polynomial coefficients
may vary over the universal base. There is one coefficient condition
for the entire ordinary jet tower.

\subsection{The order of the target jet}

\begin{proposition}\label{geom:targets}
Fix $k,\lambda,m$. All nonzero targets of the same $t$-adic order have
isomorphic fibres over $k$. More precisely, the jet map is a product
family over each locally closed stratum
\[
 S_e=\{a_0=\cdots=a_{e-1}=0,\ a_e\ne0\}\subset\A^{m+1},
 \qquad0\le e\le m,
\]
with fibre $Z_{\lambda,m,t^e}$. Thus the targets $0,1,t,\ldots,t^m$
represent all fibre isomorphism types. Fibres with $a_0\ne0$, or
with $m\ge1$ and $a_1\ne0$, are smooth.
\end{proposition}

\begin{proof}
Multiplying the first row of $X(t)$ by any unit $u(t)$ of
$k[t]/(t^{m+1})$ multiplies $I_\lambda(X(t))$ by $u(t)$.
Over $S_e$, put
\[
 u_a(t)=a_e+a_{e+1}t+\cdots+a_mt^{m-e},\qquad a(t)=t^eu_a(t).
\]
This unit and its inverse depend regularly on $a$. Multiplication of
the first row by $u_a(t)$ gives the isomorphism
\[
 S_e\times Z_{\lambda,m,t^e}\ \xrightarrow{\ \sim\ }\
 J_m(I_\lambda)^{-1}(S_e),
\]
whose inverse divides that row by $u_a(t)$.

For each row $i$, multihomogeneity gives the identity
\begin{equation}\label{eq:row-euler}
 I_\lambda=\sum_jx_{ij}\frac{\partial I_\lambda}{\partial x_{ij}},
\end{equation}
in every characteristic. Hence every critical point lies over zero.
At a critical base matrix, the linear coefficient
$I_{\lambda,1}=dI_\lambda(X^{(0)})(X^{(1)})$ also vanishes. If the
target has $a_0\ne0$ or $a_1\ne0$, its base matrix is therefore
noncritical. The jet Jacobian has the base gradient on its block
diagonal, giving full rank $m+1$ and smoothness.
\end{proof}

In particular the nonzero scalar fibres have geometric local
$F$-signature $1$ in positive characteristic and minimal exponent
$\infty$ over $\C$.
The uniform lower bounds below carry information at the zero fibre
and on the more general lower-weight coefficient families.

\subsection{Divisor class groups along the jet fibres}

The projection to the constant coefficient is smooth over the smooth
scalar locus. Normality makes the omitted loci have codimension at
least two, so this smooth part determines every Weil divisor class.
Figure~\ref{fig:divisor-transport} combines this comparison with the
binomial class-group calculation below.

\begin{corollary}\label{geom:divisor-groups}
Let $k$ be any field, let $f$ satisfy \eqref{eq:binomial-hypothesis}, and fix a target jet $\mathbf a=(a_0,\ldots,a_m)$. Put
$X=V(f-a_0)$ and $Y=Z_{m,\mathbf a}$. Restriction to the smooth locus
of $X$ and pullback along the jet projection give a canonical isomorphism
\[
 \operatorname{Cl}(X)\simeq\operatorname{Cl}(Y).
\]
In particular, the coordinate rings of $X$ and $Y$ are unique
factorization domains simultaneously. For the constant target
$(a_0,0,\ldots,0)$, the projection also induces
\[
 \operatorname{Pic}(X)\simeq\operatorname{Pic}(J_m(X)),
\]
compatibly with the divisor class groups. Consequently local factoriality
and $\mathbb Q$-factoriality are preserved in both directions along
ordinary jet schemes of $X$.
\end{corollary}

\begin{proof}
The assertions for $m=0$ are immediate, so assume $m\ge1$. Write
$U=X_{\mathrm{sm}}$ for the smooth locus over $k$, and let
$\pi:Y\to X$ be the projection to the constant coefficient.
Both $X$ and $Y$ are geometrically normal complete intersections by
the binomial criterion. Their coefficient Jacobian shows that
\[
                 Y_{\mathrm{sm}}=\pi^{-1}(U).
\]
Above a nonsmooth point of $X$, the entire first
Jacobian row is zero; above a smooth point, a nonzero partial derivative
gives a triangular $(m+1)\times(m+1)$ minor with nonzero diagonal.
After extension to an algebraic closure, normality makes both nonsmooth
loci have codimension at least two. These loci are defined by the
Jacobian minors, and algebraic field extension preserves their
codimensions. Hence $X\setminus U$ and
$Y\setminus\pi^{-1}(U)$ already have codimension at least two over $k$.

Over $U$, forgetting the highest coefficient is a Zariski locally
trivial torsor under the pullback of $\ker(df)$: the omitted equation
is affine linear in that coefficient, with linear part $df$.
For an affine-space bundle $p:E\to U$ over a regular scheme,
\[
 p_*\mathbb G_m=\mathbb G_m,\qquad R^1p_*\mathbb G_m=0.
\]
The first identity follows from the units in a polynomial ring over a
reduced ring. For the second, each
$\mathcal O_{U,u}[t_1,\ldots,t_d]$ is factorial, so every line bundle
becomes trivial after shrinking around $u$. Leray and iteration give
\[
 \operatorname{Cl}(Y)
 =\operatorname{Pic}(\pi^{-1}(U))
 \simeq\operatorname{Pic}(U)
 =\operatorname{Cl}(X).
\]
The displayed isomorphism defines the indicated pullback of Weil
classes, even when $\pi$ is not flat along the singular locus.

For a constant target, the zero jet gives a section $s:X\to J_m(X)$.
If a class in $\operatorname{Cl}(X)$ becomes Cartier on $J_m(X)$,
pulling its line bundle back by $s$ shows that it was Cartier on $X$.
Conversely Cartier classes pull back to Cartier classes. Thus the
isomorphism of Weil class groups identifies their Cartier subgroups,
which proves the Picard assertion and both factoriality assertions.
The assertion about unique factorization follows from vanishing of the
class group for a normal affine domain.
\end{proof}

\begin{proposition}[Divisor groups of binomial fibres]
\label{geom:binomial-classes}
Let $r,s\ge1$, put $B=\prod_{i=1}^r u_i-\prod_{j=1}^s v_j$, and
let $Y_{m,a}=J_m(B)^{-1}(a(t))$. Over every field, for every order
and every target,
\[
 \Cl(Y_{m,a})\simeq
 \begin{cases}
  \Z^{(r-1)(s-1)},&a_0=0,\\
  0,&a_0\ne0.
 \end{cases}
\]
For constant targets, $\Pic(Y_{m,a})=0$. In particular, the ordinary
jets of $V(B)$ are $\Q$-factorial exactly when $r=1$ or $s=1$.
\end{proposition}

\begin{proof}
The binomial criterion and Corollary~\ref{geom:divisor-groups}
reduce the class-group calculation to $X_c=V(B-c)$, where $c=a_0$.
When $c=0$, the prime divisors over the coordinate product are
$D_{ij}=V(u_i,v_j)$. Each has multiplicity one in the relevant
coordinate divisor. Inverting every $u_i$ gives a Laurent polynomial
ring, so divisor localization presents $\Cl(X_0)$ by the generators
$D_{ij}$ and the relations
\[
             \sum_jD_{ij}=0,\qquad \sum_iD_{ij}=0.
\]
These are all the relations: the units of the localization are precisely
scalar Laurent monomials in the coordinates, modulo the binomial
relation. Eliminating the last entry of each row and column leaves
$(r-1)(s-1)$ free generators. The split affine toric variety $X_0$
has trivial Picard group, since an invariant Cartier divisor on a
single cone has one integral linear support function and is principal.

When $c\ne0$, inverting all $u_i$ and eliminating $u_r$ gives
\[
 k[u_1^{\pm1},\ldots,u_{r-1}^{\pm1},
   v_1,\ldots,v_s,(\textstyle\prod_jv_j+c)^{-1}],
\]
which is factorial. Each ideal $(u_i)$ in $\calO(X_c)$ is prime:
its quotient imposes $\prod_jv_j=-c$ and is a polynomial ring
over a Laurent polynomial ring. Hence all divisor generators killed
by this localization are already principal, proving $\Cl(X_c)=0$.
The constant-target Picard assertion now follows from
Corollary~\ref{geom:divisor-groups}. When $c=0$, a nonzero free
class group together with $\Pic=0$ excludes $\Q$-factoriality;
the linear-block cases are affine spaces.
\end{proof}

\begin{remark}\label{geom:graph-lattice}
Let $K_{r,s}$ be the complete bipartite graph on the $u$- and
$v$-indices, with every edge oriented from a $u$-vertex to a
$v$-vertex. The divisor relations in the preceding proof are
precisely the images of the vertex coboundaries. Hence
\[
 \Cl(V(B))\simeq H^1(K_{r,s},\Z),\qquad
 \operatorname{rank}\Cl(V(B))=rs-r-s+1.
\]
The edges in the last row or column form a spanning tree;
the remaining $(r-1)(s-1)$ edges give the displayed basis.
For $r=s=3$, the same lattice is the character lattice of the
kernel torus in the cubic quotient of Section~\ref{sec:cubic-quotient}.
\end{remark}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
 \node[anchor=north west,text=inkBlue] at (0,0)
   {\textbf{The row and column relations}};
 \node[anchor=north west] at (0,-.55)
   {$X=V(u_1u_2u_3-v_1v_2v_3),\quad D_{ij}=V(u_i,v_j)$};
 \foreach \i in {1,2,3} {
  \foreach \j in {1,2,3} {
   \pgfmathsetmacro{\xx}{1.85*(\j-1)}
   \pgfmathsetmacro{\yy}{-1.75-1.05*(\i-1)}
   \ifnum\i<3\ifnum\j<3
    \fill[paleBlue] (\xx-.69,\yy-.38) rectangle (\xx+.69,\yy+.38);
   \fi\fi
   \draw[mutedGray!55] (\xx-.69,\yy-.38) rectangle (\xx+.69,\yy+.38);
   \node at (\xx,\yy) {$D_{\i\j}$};
  }
 }
 \foreach \i in {1,2,3} {
  \pgfmathsetmacro{\yy}{-1.75-1.05*(\i-1)}
  \draw[-{Latex},warmRed] (4.5,\yy)--(5.05,\yy);
  \node[anchor=west] at (5.1,\yy) {$\sum_jD_{\i j}=0$};
 }
 \node[anchor=north west,align=left] at (-.65,-4.55)
   {$D_{i3}=-D_{i1}-D_{i2},\quad D_{3j}=-D_{1j}-D_{2j}$\\[4pt]
    $D_{33}=D_{11}+D_{12}+D_{21}+D_{22}$};
 \draw[mutedGray!40] (7.45,.05)--(7.45,-6.05);
 \node[anchor=north west,text=inkBlue] at (7.9,0)
   {\textbf{Classes on every jet fibre}};
 \node[anchor=north west,align=left] at (7.9,-.55)
   {$Y=J_m(B)^{-1}(a(t)),\quad a_0=0$\\[4pt]
    $U=X_{\rm sm},\quad E=\pi^{-1}(U)$};
 \node[draw=inkBlue,fill=paleBlue,rounded corners=2pt,
       anchor=north west,inner sep=7pt,align=center] at (7.9,-1.75)
   {$\Cl(X)\;=\;\Pic(U)$\\[8pt]
    $\Big\downarrow\scriptstyle\sim\qquad\Big\downarrow\scriptstyle\pi^*\sim$\\[8pt]
    $\Cl(Y)\;=\;\Pic(E)$};
 \node[anchor=north west,align=left] at (7.9,-4.28)
   {Codimension $\ge2$ complements\\
    preserve Weil divisor classes.\\[4pt]
    The affine-space torsors $E\to U$\\
    preserve line bundles.};
 \node[anchor=north west,text=inkBlue] at (-.65,-6.2)
   {$\Cl(Y)=\bigoplus_{i,j=1}^{2}\Z[D_{ij}]\simeq\Z^4$};
\end{tikzpicture}
\caption{Four independent divisor classes survive on every jet fibre
of the cubic binomial with $a_0=0$. The shaded entries give a basis;
the row and column relations determine the other five entries.
The right-hand square explains why the same group occurs for every
order and target. The Picard group depends on the target: it is zero
for $a(t)=0$, whereas $a_1\ne0$ makes the fibre smooth and gives
$\Pic(Y)=\Cl(Y)=\Z^4$.}
\label{fig:divisor-transport}
\end{figure}

\begin{corollary}\label{ex:characteristic-two-classes}
In characteristic two, every ordinary target-jet fibre of
$I_{(2,1)}$ has class group $\Z^4$ when $a_0=0$, and class group
zero when $a_0\ne0$. Every constant-target fibre has trivial
Picard group.
\end{corollary}

\begin{proof}
The polynomial is the sum of two disjoint cubic products, with three
unused variables. Apply Proposition~\ref{geom:binomial-classes}
with $r=s=3$; the unused jet coordinates form an affine-space factor.
\end{proof}

For $m\ge1$, a characteristic-two target with $a_0=0$ and $a_1\ne0$
has a smooth fibre by Proposition~\ref{geom:targets}, and hence
$\Pic=\Cl=\Z^4$. The constant-zero target has $\Pic=0$.
Thus the Picard group can change with the target while the class
group remains fixed.

\begin{proof}[Proof of Theorem~\ref{main:jets}]
Theorem~\ref{char:degeneration} and Theorem~\ref{bin:criterion} prove
the geometric fibre assertion. Propositions~\ref{geom:rational}
and~\ref{geom:integral} give rationality, the section and the integral
relative statement.
\end{proof}

\clearpage
\part{Frobenius splittings and all-order families}

\section{Frobenius splittings and first-jet fibres}\label{sec:frobenius}

\subsection{Frobenius trace and degeneration}

For an $F$-finite domain $R$ of characteristic $p>0$, strong
$F$-regularity means that every $0\ne d\in R$ admits an $R$-linear
map
\[
              F_*^eR\longrightarrow R,
                  \qquad F_*^ed\longmapsto1
\]
for some $e\ge1$. For a reduced ring, the same definition tests
elements outside all minimal primes. On a polynomial ring over a
perfect field, put
$q=p^e$. The Frobenius trace is
\[
 \Tr_q(F_*^e z^\alpha)=
 \begin{cases}
 z^\beta,&\alpha_i=q-1+q\beta_i\text{ for every }i,\\
 0,&\text{otherwise},
 \end{cases}
\]
with inverse Frobenius on coefficients. A monomial with all exponents
less than $q$ can therefore be multiplied to $\prod_i z_i^{q-1}$.
Positive weights make this selection a global splitting. Indeed, put
$W_q=(q-1)\sum_iw_i$. Then
\begin{equation}\label{eq:trace-weight}
 \deg_w H\le W_q
 \quad\Longrightarrow\quad
 \Tr_q(F_*^eH)=
 \left([z_1^{q-1}\cdots z_v^{q-1}]H\right)^{1/q}\in k.
\end{equation}
To produce $z^\beta$ with $\beta\ne0$, trace would require a monomial
of weight $W_q+q\sum_iw_i\beta_i>W_q$. Figure~\ref{fig:trace-support}
shows this exclusion and the squarefree completion used below.

For a regular sequence $h_1,\ldots,h_c$, write
$\Delta=\prod_i h_i$. The complete-intersection colon identity
\begin{equation}\label{eq:fedder-colon}
 ((h_1^q,\ldots,h_c^q):(h_1,\ldots,h_c))
   =(\Delta^{q-1})+(h_1^q,\ldots,h_c^q)
\end{equation}
shows that maps of the form
$\Tr_q(F_*^e(u\Delta^{q-1}\,\cdot))$ descend to
$S/(h_1,\ldots,h_c)$; this is Fedder's criterion
\cite{Fedder}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.69cm,y=.59cm]
 \node[text=inkBlue] at (3.1,7.25) {Trace support for $q=3$};
 \fill[paleBlue] (0,0)--(3,0)--(0,6)--cycle;
 \draw[inkBlue] (3,0)--(0,6);
 \draw[step=1,mutedGray!16,thin] (0,0) grid (6,6);
 \draw[->,mutedGray] (0,0)--(6.5,0) node[right] {$\alpha_x$};
 \draw[->,mutedGray] (0,0)--(0,6.5) node[above] {$\alpha_y$};
 \foreach \j in {0,2,5}{
  \node[below] at (\j,0) {$\j$};
  \ifnum\j>0\node[left] at (0,\j) {$\j$};\fi
 }
 \fill[inkBlue] (2,2) circle[radius=3pt];
 \node[anchor=west,text=inkBlue] at (2.2,1.7) {$x^2y^2\mapsto1$};
 \fill[warmRed] (2,5) circle[radius=3pt];
 \node[anchor=west,text=warmRed] at (2.2,5.3) {$x^2y^5\mapsto y$};
 \fill[warmRed] (5,2) circle[radius=3pt];
 \node[anchor=north,text=warmRed] at (5,1.65) {$x^5y^2\mapsto x$};
 \node[align=center,text=inkBlue] at (3,-1.7)
  {$2\alpha_x+\alpha_y\le6$\\only the constant trace survives};
\end{scope}
\draw[mutedGray!35] (6.1,-.55)--(6.1,4.35);
\node[text=inkBlue] at (10.15,4.28) {Completing a squarefree monomial};
\node at (10.15,3.65) {$F=xy-uv,\qquad g=u,\qquad U=v$};
\node at (10.15,2.15) {$
\renewcommand{\arraystretch}{1.25}
\begin{array}{c|rrrr}
 &x&y&u&v\\\hline
 \inw(gF)=uxy&1&1&1&0\\
 (uxy)^2&2&2&2&0\\
 U^2=v^2&0&0&0&2\\\hline
 U^2(uxy)^2&2&2&2&2
\end{array}$};
\node[align=center] at (10.15,.35)
 {$\Tr_3\bigl(F_*(v^2(uF)^2)\bigr)=1$\\[5pt]
  $R_u\text{ is smooth},\quad R=k[x,y,u,v]/(F)$};
\end{tikzpicture}
\caption{The two ingredients of the trace argument. On the left,
trace can be nonzero only at exponent vectors congruent to $(2,2)$
modulo three. The weight bound $2\alpha_x+\alpha_y\le6$ leaves only
$(2,2)$ among these vectors. On the right, give $x,y$ weight two
and $u,v$ weight one. The squarefree leading monomial $uxy$ is
completed by the unused variable $v$; after squaring, all four
exponents equal $p-1=2$. The trace therefore splits $g^2$, while
localizing at $g=u$ eliminates $v$.}
\label{fig:trace-support}
\end{figure}

\begin{lemma}\label{frob:transfer}
Let $S=k[z_1,\ldots,z_v]$ have characteristic $p>0$, and let
$h_1,\ldots,h_c\in S$ have positive-weight initial forms
$q_1,\ldots,q_c$ that form a regular sequence. If
$S/(q_1,\ldots,q_c)$ is a geometrically strongly $F$-regular domain,
then $S/(h_1,\ldots,h_c)$ is geometrically strongly $F$-regular.
\end{lemma}

\begin{proof}
Work over an algebraic closure, which is perfect and $F$-finite.
Set $R=S/(h_i)$ and $R_0=S/(q_i)$. By
Lemma~\ref{bin:filtered}, $\gr R=R_0$, so $R$ is a domain.
For $0\ne d\in R$, choose a representative $\widetilde d$ of
least filtration degree; then $d_0=\inw\widetilde d$ is nonzero
in $R_0$.

Put $\Delta_0=\prod_iq_i$. Strong $F$-regularity at the homogeneous
maximal ideal of $R_0$, together with \eqref{eq:fedder-colon}, gives
$q=p^e$ and a monomial $z^\alpha$ occurring in
$d_0\Delta_0^{q-1}$ with nonzero coefficient and $\alpha_i<q$.
For $u=\prod_i z_i^{q-1-\alpha_i}$, set
$W=(q-1)\sum_iw_i$. Then
\[
 \deg_w\bigl(u\widetilde d\Delta^{q-1}\bigr)=W,
 \qquad
 \left[\prod_i z_i^{q-1}\right]
             u\widetilde d\Delta^{q-1}\ne0.
\]
By \eqref{eq:trace-weight},
$\Tr_q(F_*^e(u\widetilde d\Delta^{q-1}))=\lambda\in k^*$.
The descended map $\lambda^{-1}\Tr_q(F_*^e(u\Delta^{q-1}\,\cdot))$
sends $d$ to one. This works for every $d$, proving geometric
strong $F$-regularity. Descent also gives strong $F$-regularity
over any $F$-finite ground field.
\end{proof}

\begin{lemma}\label{frob:squarefree-trace}
Let $S=k[z_1,\ldots,z_v]$ have characteristic $p>0$, let
$F_1,\ldots,F_c$ be a regular sequence, and put
$R=S/(F_1,\ldots,F_c)$ and $\Delta=\prod_iF_i$.
Assume that $R$ is geometrically reduced, that the class of $g\in S$
is a nonzerodivisor on $R$, and that $R_g$ is smooth over $k$.
If a positive integral weight satisfies
\[
                  \inw(g\Delta)=\lambda L,
        \qquad \lambda\in k^*,\quad L\text{ a squarefree monomial},
\]
then $R$ is geometrically strongly $F$-regular. It is also strongly
$F$-regular over every $F$-finite ground field.
\end{lemma}

\begin{proof}
First pass to an algebraic closure. Let $U$ be the product of the
variables not dividing $L$. The unique greatest-weight monomial of
$U^{p-1}(g\Delta)^{p-1}$ is a nonzero multiple of
$\prod_i z_i^{p-1}$. Equation~\eqref{eq:trace-weight} gives
\[
             \Tr_p\bigl(F_*(U^{p-1}(g\Delta)^{p-1})\bigr)\in k^*.
\]
Rescaling the trace and using \eqref{eq:fedder-colon} produces
an $R$-linear map $\phi:F_*R\to R$ with
$\phi(F_*g^{p-1})=1$. Its iterates satisfy
\[
                  \phi_e(F_*^e g^{p^e-1})=1.
\]
By multiplying the input, these give a splitting of every power
$g^N$.

For $d$ outside the minimal primes of $R$, regularity of $R_g$
gives a splitting after localization. Since $F_*^aR$ is finite,
$\operatorname{Hom}_R(F_*^aR,R)$ localizes; clearing denominators
through the nonzerodivisor $g$ gives maps
\[
 F_*^aR\xrightarrow{\ \psi\ }R,
       \quad \psi(F_*^ad)=g^N,
 \qquad
 F_*^bR\xrightarrow{\ \theta\ }R,
       \quad\theta(F_*^bg^N)=1.
\]
Their composition $\theta\circ F_*^b\psi$ splits $d$.
This is the localization criterion for strong $F$-regularity
\cite{HH}. Over an arbitrary $F$-finite field, choose a
coefficient-field Frobenius functional taking the nonzero leading
coefficient to one; the same construction applies.
\end{proof}

\begin{corollary}\label{frob:disjoint-initials}
Let $S=k[z_1,\ldots,z_v]$ have characteristic $p>0$. Suppose that
a positive integral weight gives
\[
 \inw F_i=\lambda_i M_i,\qquad
 \inw g=\mu C,\qquad \lambda_i,\mu\in k^*,
\]
where the $M_i$ are nonconstant squarefree monomials with pairwise
disjoint supports, and $C$ is a squarefree monomial using none of their
variables. If $R_g$ is smooth over $k$, where $R=S/(F_1,\ldots,F_c)$,
then $R$ is a geometrically integral normal complete intersection
of dimension $v-c$, and is geometrically strongly $F$-regular.
Over an $F$-finite ground field it is strongly $F$-regular as well.
\end{corollary}

\begin{proof}
Lemma~\ref{bin:filtered} identifies
\[
                 \gr R=S/(M_1,\ldots,M_c).
\]
This is a reduced complete intersection over every field extension,
and multiplication by $C$ is injective on it. Therefore $R$ is
geometrically reduced and $g$ is a nonzerodivisor. Apply
Lemma~\ref{frob:squarefree-trace} to obtain strong $F$-regularity
and hence normality after algebraic closure.

The positive filtration also gives $(\gr R)_0=k$. If an idempotent
$e\in R$ had positive degree, its highest form would satisfy
$(\inw e)^2=0$, contradicting reducedness of $\gr R$.
Thus the only idempotents are zero and one. A connected Noetherian
normal ring is a domain, since its irreducible components are
disjoint. The same argument after algebraic closure proves
geometric integrality.
\end{proof}

\subsection{A finite jet window independent of product degrees}

The number of disjoint products controls an initial range of jet
orders. In the proof, each coefficient equation uses a different
product block; the last block also leaves room for a power of a
regularizing cofactor.

\begin{theorem}[Degree-independent finite jet window]\label{frob:window}
Let a polynomial $f$ over a field have a positive-weight initial form
\[
 g=\sum_{b=1}^{R}c_b\prod_{i=1}^{n_b}x_{b,i},
       \qquad R\ge2,\quad c_b\ne0,
\]
where the displayed variable sets are mutually disjoint and
$n_b\ge1$. For every $0\le m\le R-1$, every geometric fibre of
$J_m(f)$ is a strongly $F$-regular complete intersection in positive
characteristic, and has rational, equivalently canonical, singularities
in characteristic zero. The bound is independent of the degrees $n_b$.
Arbitrary lower-weight terms and arbitrary target jets are allowed.
\end{theorem}

\begin{proof}
If a block is linear, $g$ is a coordinate and the zero fibre of
every $J_m(g)$ is an affine space; apply Lemma~\ref{frob:transfer}
and the characteristic-zero argument below. Suppose henceforth that
$n_b\ge2$, and absorb $c_b$ into one variable of its block. Write
\[
 X_{b,i}(t)=\sum_{j=0}^mX_{b,i,j}t^j,
 \qquad G_j=[t^j]g(X(t)),\qquad
 B=k[X_{b,i,j}]/(G_0,\ldots,G_m).
\]
Unused variables may be adjoined throughout. If
$L=\operatorname{lcm}(n_1,\ldots,n_R)$, giving variables in two
chosen blocks weight $2L/n_b$ and those in every other block weight
$L/n_b$ degenerates $g$ to a disjoint binomial. Thus
Theorem~\ref{bin:criterion} makes $B$ a geometrically integral
normal complete intersection. We prove strong $F$-regularity over
a perfect field of characteristic $p$.

Assume first that $1\le m\le R-1$ and choose distinct blocks
$b_0,\ldots,b_m$. Put $n=n_{b_m}$ and
\[
                         c=\prod_{i=1}^{n-1}X_{b_m,i,0}.
\]
Inverting $c$ makes the corresponding $n-1$ truncated series units.
The equation $g(X(t))=0$ then determines all coefficients of the
remaining factor in block $b_m$. Therefore $B_c$ is a polynomial
localization and is regular. To split $c^K$, we need a monomial of
$\Delta^{q-1}$ whose exponent in every variable dividing $c$ is
at most $q-1-K$, while every other exponent is at most $q-1$.

Fix $K\ge1$. For any required number $h\ge1$ of multiplicities,
choose $q=p^e$ large enough and partition the digit positions of
$q-1$ into sets $I_1,\ldots,I_h$ so that
\[
 a_i=\sum_{\nu\in I_i}(p-1)p^\nu\ge K,
 \qquad \sum_i a_i=q-1.
\]
The addition has no carries, and Lucas's theorem gives
$\binom{q-1}{a_1,\ldots,a_h}\ne0$ modulo $p$.

Set $\Delta=\prod_{j=0}^mG_j$. For each $j<m$, choose in
$G_j^{q-1}$ the monomial
\begin{equation}\label{eq:window-low}
 \left(X_{b_j,1,j}\prod_{i=2}^{n_{b_j}}X_{b_j,i,0}\right)^{q-1}.
\end{equation}
For the last block abbreviate $X_{i,j}=X_{b_m,i,j}$ and choose
\begin{equation}\label{eq:window-top}
 M_{\mathrm{top}}=
 \begin{cases}
 \displaystyle\prod_{i=1}^{n-1}
       \left(X_{i,1}\prod_{h\ne i}X_{h,0}\right)^{a_i},
       &m=1,\\[7pt]
 (X_{1,m}X_{2,0})^{q-1},&m\ge2,\ n=2,\\[5pt]
 \displaystyle\prod_{i=2}^{n-1}
       \left(X_{1,m-1}X_{i,1}\prod_{h\ne1,i}X_{h,0}\right)^{a_i},
       &m\ge2,\ n\ge3.
 \end{cases}
\end{equation}
Use the no-carry multiplicities in the first and third cases, and
$q>K$ in the second. Let $M$ be the product of
\eqref{eq:window-low} over $j<m$ and $M_{\mathrm{top}}$.
The exponents of the constant coordinates appearing in $c$ are
\[
\begin{array}{c|c}
 \text{case}&\text{exponents in }M_{\mathrm{top}}\\\hline
 m=1&q-1-a_i\quad(1\le i<n)\\
 m\ge2,\ n=2&0\quad(i=1)\\
 m\ge2,\ n\ge3&0\quad(i=1),\quad q-1-a_i\quad(2\le i<n).
\end{array}
\]
All other exponents are at most $q-1$. Consequently every exponent
of $c^KM$ is less than $q$.

We must check that the coefficient of $M$ is not cancelled by
another allocation of equations to blocks. Let $N_{j,\ell}$ count
the factors taken from $G_j$ in block $b_\ell$. The degree and
jet-index degree of $M$ in that block force
\[
 \sum_jN_{j,\ell}=q-1,
 \qquad \sum_jjN_{j,\ell}=\ell(q-1).
\]
For $\ell=m$, the second sum is maximal, so
$N_{m,m}=q-1$ and every other entry in its column is zero.
All factors of $G_m^{q-1}$ have now been used. Descending on
$\ell$ therefore gives
\[
                         N_{j,\ell}=(q-1)\delta_{j\ell}.
\]
Unused blocks have degree zero and receive no factor.
Within the top block, the derivative-coordinate exponents determine
the multiplicities when $m=1$. In the third case, the exponent
$q-1$ of $X_{1,m-1}$ forces that variable into every factor; the
one remaining unit of jet order gives exactly the displayed terms.
The second case is unique. Thus $M$ has coefficient either one or
the specified nonzero multinomial coefficient.

Complement $c^KM$ to $\prod X_{b,i,j}^{q-1}$ by a monomial $u$.
Give $X_{b,i,j}$ weight $L/n_b$. Each $G_j$ is homogeneous of
weight $L$, so every term of $u c^K\Delta^{q-1}$ has weight
$(q-1)\sum_{b,i,j}L/n_b$. The trace calculation in the proof of
Lemma~\ref{frob:transfer} gives
\[
                  \Tr_q(F_*^e(u c^K\Delta^{q-1}))\in k^*.
\]
Fedder's construction therefore splits $c^K$ on $B$. These
splittings for all $K$, together with regularity of $B_c$, prove
strong $F$-regularity by the localization criterion \cite{HH}.

For $m=0$, choose two blocks $U_1,U_2$ and let $c$ be the product
of all but one variable in the first. For $q>K$, the monomial
$U_1^{q-1-K}U_2^K$ occurs in $G_0^{q-1}$ with coefficient
$\binom{q-1}{K}\ne0$ modulo $p$. Its product with $c^K$ has
all exponents less than $q$, so the same trace and localization
argument applies.

For arbitrary targets and the original $f$, the initial coefficient
equations are $G_0,\ldots,G_m$. They form a regular sequence, so
Lemma~\ref{bin:filtered} identifies the initial quotient with $B$,
and Lemma~\ref{frob:transfer} proves geometric strong $F$-regularity
of the fibre. In characteristic zero, spread out the coefficients
and apply the same construction in positive characteristic.
The $F$-rational-type criterion \cite[Theorem~4.3]{Smith} gives
rational singularities; the complete-intersection Gorenstein property
makes these equivalent to canonical singularities.
\end{proof}

\subsection{Further jets of a first-jet fibre}

With two blocks, Theorem~\ref{frob:window} applies to every first-jet
fibre under \eqref{eq:binomial-hypothesis}. The order strata also
give a direct proof that every further jet of such a fibre is integral.
The dimension comparison is between the codimension of an order
stratum and the rank defect of the product differential.

\begin{proposition}\label{frob:iterated}
For every field and every $\ell\ge0$, the scheme
$J_\ell(J_1(B_{r,s}))$ is a geometrically integral complete
intersection of dimension $2(\ell+1)(r+s-1)$.
\end{proposition}

\begin{proof}
The truncated polynomial algebras representing the two jet operations
have the same tensor product, so
\[
                    J_\ell(J_1(B_{r,s}))=J_1(J_\ell(B_{r,s})).
\]
The right side is the tangent scheme of $J_\ell(B_{r,s})$.
Put $D=(\ell+1)(r+s-1)$ and $T=k[t]/t^{\ell+1}$.
At a point of an order stratum, the product differential is
\[
 T^{r+s}\longrightarrow T,
 \qquad (\dot u,\dot v)\longmapsto
        \sum_i\frac U{u_i}\dot u_i-\sum_j\frac V{v_j}\dot v_j.
\]
Here $U/u_i$ means the product of the other factors, even if
$u_i=0$. Its image is the ideal $(t^\delta)\subset T$, where
\begin{equation}\label{eq:tangent-defect}
 \delta=\min\left\{A-\max_i a_i,\ B-\max_j b_j,\ \ell+1\right\}.
\end{equation}
Thus its rank is $\ell+1-\delta$ and the tangent space has
dimension $D+\delta$. The rank is constant on each order stratum
$S$, so its inverse image in the tangent scheme is a vector bundle.
Writing $\gamma=D-\dim S$, we obtain
\[
 \dim\bigl(J_1(J_\ell(B_{r,s}))|_S\bigr)
                 =(D-\gamma)+(D+\delta)=2D-(\gamma-\delta).
\]

It therefore suffices to prove $\delta<\gamma$ away from the
all-unit stratum. Figure~\ref{fig:tangent-strata} works out a
stratum for which both quantities are positive.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\node[text=inkBlue] at (3.05,4.5) {The image of the differential};
\node[align=center] at (3.05,3.74)
 {$T=k[t]/(t^4),\quad u=v=(t,t,1)$\\[4pt]
  $d(U-V)=(t,t,t^2,-t,-t,-t^2)$};
\node[align=center] at (3.05,2.72)
 {$T^6\longrightarrow T,\qquad \operatorname{im}d(U-V)=(t)$};
\foreach \j/\name in {0/1,1/t,2/t^2,3/t^3}{
 \ifnum\j=0\def\cc{black!7}\else\def\cc{paleBlue}\fi
 \filldraw[fill=\cc,draw=mutedGray!45]
   ({1.25+.9*\j},1.45) rectangle +(.9,.64);
 \node at ({1.7+.9*\j},1.77) {$\name$};
}
\draw[inkBlue,thick] (2.2,1.3)--(4.8,1.3);
\node[align=center,text=inkBlue] at (3.05,.7)
 {$\operatorname{rank}=3,\quad\delta=1$\\[4pt]
  $\dim\ker d(U-V)=24-3=21$};
\draw[mutedGray!35] (6.35,.05)--(6.35,4.6);
\node[text=inkBlue] at (10.6,4.5) {The base loses more than the fibre gains};
\node[anchor=west] at (7.15,3.8) {All-unit stratum};
\filldraw[fill=paleBlue,draw=inkBlue!55] (7.15,2.95) rectangle +(3.2,.58);
\filldraw[fill=warmRed!13,draw=warmRed!60] (10.35,2.95) rectangle +(3.2,.58);
\node at (8.75,3.24) {base: $20$};
\node at (11.95,3.24) {tangent fibre: $20$};
\node[anchor=west] at (7.15,2.35) {Orders $a=b=(1,1,0)$};
\filldraw[fill=paleBlue,draw=inkBlue!55] (7.15,1.5) rectangle +(2.88,.58);
\filldraw[fill=warmRed!13,draw=warmRed!60] (10.03,1.5) rectangle +(3.36,.58);
\node at (8.59,1.79) {base: $18$};
\node at (11.71,1.79) {tangent fibre: $21$};
\draw[mutedGray,dashed] (13.55,1.25)--(13.55,3.65);
\node[align=center] at (10.4,.5)
 {$\gamma=2>1=\delta$\\[4pt]
  $18+21=39<40=2D$};
\end{tikzpicture}
\caption{Why a singular order stratum cannot contribute a component
of the tangent scheme. Here $r=s=3$, $\ell=3$ and $D=20$.
The left panel computes the image of the differential at one point
of the stratum $a=b=(1,1,0)$. Its rank is constant throughout the
stratum, so the tangent fibres have dimension $D+\delta=21$.
The right panel compares the sums of base and fibre dimensions:
the base loses $\gamma=2$ dimensions and the tangent fibre gains
only $\delta=1$. In general their sum is $2D-(\gamma-\delta)$.}
\label{fig:tangent-strata}
\end{figure}

For $A=B=q\le\ell$, equation~\eqref{eq:stratum-finite} gives
$\gamma=q$. If $q>0$, some factor has positive order, so
$\delta\le q-1<\gamma$. At $q=0$, both $\gamma$ and $\delta$
are zero; the all-unit tangent stratum is smooth and irreducible
of dimension $2D$.

For $A,B\ge\ell+1$, equation~\eqref{eq:stratum-zero} gives
\[
                 \gamma=A+B-(\ell+1)\ge\ell+1\ge\delta.
\]
Equality would force $A=B=\ell+1$ and $\delta=\ell+1$.
But $A>0$ implies $\max_i a_i\ge1$, giving $\delta\le\ell$.
Hence $\gamma>\delta$ in this regime as well. Every stratum
apart from the all-unit tangent stratum consequently has dimension
at most $2D-1$.

There are $2(\ell+1)$ equations in $2(r+s)(\ell+1)$ variables,
so every component has dimension at least $2D$. The all-unit tangent
stratum is therefore dense in the unique component. The equations
have their expected height and form a regular sequence; smoothness
on this dense stratum and the absence of embedded primes imply
reducedness. The argument works over every field extension.
\end{proof}

For a general first-jet fibre $Z_{1,\mathbf a}$, give each iterated
jet coordinate the weight of its original variable. The initial
forms of its $2(\ell+1)$ equations are those of
$J_\ell(J_1(B_{r,s}))$, together with unused coordinates.
Proposition~\ref{frob:iterated} and Lemma~\ref{bin:filtered}
therefore make every $J_\ell(Z_{1,\mathbf a})$ a geometrically
integral complete intersection. In characteristic zero,
Musta\c{t}\u{a}'s criterion \cite[Theorem~0.1]{M01} gives rational
singularities of $Z_{1,\mathbf a}$, and its Gorenstein property
makes them canonical.

Thus $J_1(f)$ is an FRS morphism in characteristic zero: it is flat
with geometrically reduced fibres having rational singularities.
The all-order sum theorem below gives the same conclusion for every
$J_m$ of the stated sums.

\subsection{Sharpness of the uniform finite window}\label{frob:sharpness}

Fix $R\ge2$, take
$g=\sum_{b=1}^{R}\prod_{i=1}^{n}x_{b,i}$, and set $m=R$.
Let $I=(G_0,\ldots,G_R)$ and let $C$ be the linear subspace where
all constant coordinates $X_{b,i,0}$ vanish. If $n>R$, then
$C\subset J_R(V(g))$. Each term of $G_j$ contains at least
$n-j$ constant coordinates, and equality is attained by assigning
jet order one to $j$ distinct factors.

In characteristic zero, choose $n>R(R+1)$. The exceptional divisor
$E$ of the ambient blowup along $C$ satisfies
\[
 \operatorname{ord}_E(I)=n-R,
 \qquad A_E(\A^{Rn(R+1)})=Rn.
\]
Consequently
\[
 A_E\bigl(\A^{Rn(R+1)},I^{R+1}\bigr)
       =Rn-(R+1)(n-R)=-n+R(R+1)<0.
\]
Inversion of adjunction for the local complete intersection
$J_R(V(g))$ proves that it is not log canonical \cite{EM}.
This discrepancy tends to negative infinity with $n$.

In positive characteristic, the weaker inequality
$n>R(R+1)/2$ suffices. The product $\Delta=G_0\cdots G_R$
has constant-coordinate degree at least
\[
                  (R+1)n-\frac{R(R+1)}2>Rn.
\]
There are $Rn$ constant coordinates. Thus every monomial of
$\Delta^{p-1}$ has one of them to exponent at least $p$,
and Fedder's complete-intersection criterion gives failure of
$F$-purity at the origin in every prime characteristic.
The range $0\le m\le R-1$ is therefore optimal uniformly in the
product degrees, both for characteristic-zero log canonicity and
for positive-characteristic $F$-purity.

\section{All jet orders from nonzero cyclic coefficients}
\label{cyc:section}

Number rows and columns from $0$ to $n-1$, and write
$c_b(i)=i+b\pmod n$, with representatives in $\{0,\ldots,n-1\}$.
The cyclic initial monomials for determinants have a precise antecedent
in Ko\v{s}ir--Sethuraman \cite[Theorem~3.3 and formula~(8)]{KS}.
Here the coefficient weights and a disjoint cofactor monomial give a
strong-$F$-regularity criterion for arbitrary matching coefficients.
In positive characteristic, geometric strong $F$-regularity means
strong $F$-regularity after algebraic closure. The construction below
also gives strong $F$-regularity over every $F$-finite ground field and
after every $F$-finite extension.

\begin{theorem}\label{cyc:criterion}
Let $k$ be a field, $n\ge2$, and
\[
 f_0(X)=\sum_{\sigma\in S_n}a_\sigma
                  \prod_{i=0}^{n-1}x_{i,\sigma(i)}.
\]
Suppose $a_{c_b}\ne0$ for every $0\le b<n$. All other coefficients
are arbitrary, including zero. For every $h\in k[X]$ of total degree
less than $n$, every $m\ge0$, and every target
$\eta(t)\in k[t]/(t^{m+1})$, the fibre
\[
 Z_{m,\eta}=J_m(f_0+h)^{-1}(\eta(t))
\]
is a geometrically integral normal complete intersection of dimension
$(m+1)(n^2-1)$. In positive characteristic it is geometrically strongly
$F$-regular, and in characteristic zero it has geometric rational,
Gorenstein canonical singularities. Every $J_m(f_0+h)$ is faithfully flat.

The same statements hold when the cyclic-coefficient hypothesis is
satisfied after independent permutations of the rows and columns.
In particular, they hold for every determinant and every permanent,
over every field, with arbitrary perturbations of smaller total degree
and every target jet.
For $n=1$ the corresponding assertion is immediate: a nonzero linear
polynomial plus a constant gives an isomorphism of every jet space.
\end{theorem}

\begin{proof}
Fix $m$ and write
\[
 x_{ij}(t)=\sum_{a=0}^m x_{ij}^{(a)}t^a,
 \qquad F_k=[t^k](f_0+h)(X(t))-\eta_k.
\]
The weights encode a balancing condition: among $n$ integers with
fixed sum, the sum of their squares is minimized when they are equal.
Choose $C>(nm+n-1)^2+n$ and give the coefficient variables the
positive weights
\begin{equation}\label{cyc:weights}
                 w(x_{ij}^{(a)})=C-(na+j-i)^2.
\end{equation}
For a permutation monomial contributing to $[t^k]f_0(X(t))$, let
$a_i$ be its coefficient indices and put
$y_i=na_i+\sigma(i)-i$. Since $\sum a_i=k$,
\[
             \sum_{i=0}^{n-1}y_i=nk,
 \qquad \sum_{i=0}^{n-1}y_i^2\ge nk^2.
\]
Equality holds precisely when all $y_i=k$. Write $k=nb+a$ with
$0\le a<n$, and put
$\delta_i(a)=1$ if $i+a\ge n$, and $0$ otherwise.
The equality conditions force
\[
 \sigma=c_a,\qquad a_i=b+\delta_i(a).
\]
The indicated indices lie between zero and $m$. Thus the unique
greatest-weight monomial is
\begin{equation}\label{cyc:monomial}
 M_k=\prod_{i=0}^{n-1}
       x_{i,c_a(i)}^{(b+\delta_i(a))},
 \qquad \inw F_k=a_{c_a}M_k,
 \qquad w(M_k)=nC-nk^2.
\end{equation}
Indeed every term contributed by $h$ has weight at most $(n-1)C$,
strictly below $nC-nk^2$, and the target has weight zero.

Each $M_k$ is squarefree, and their supports are disjoint: the
variable $x_{ij}^{(a)}$ can occur only in $M_{na+j-i}$. To apply
Corollary~\ref{frob:disjoint-initials}, we need one further
squarefree leading monomial, on a smooth open, using none of these
variables. The adjusted index $-1$ gives precisely such a cofactor.

Set
\begin{equation}\label{cyc:cofactor}
 g=\frac{\partial(f_0+h)}{\partial x_{0,n-1}}(X^{(0)}),
 \qquad c=\prod_{i=1}^{n-1}x_{i,i-1}^{(0)}.
\end{equation}
For a term of the cofactor of $f_0$, its remaining rows are
$1,\ldots,n-1$ and columns are $0,\ldots,n-2$. Hence
\[
       \sum_{i=1}^{n-1}(\sigma(i)-i)=-(n-1),
 \qquad \sum_{i=1}^{n-1}(\sigma(i)-i)^2\ge n-1.
\]
Equality holds only for $\sigma(i)=i-1$. The corner completes this
matching to $c_{n-1}$, so
\[
                  \inw g=a_{c_{n-1}}c.
\]
The derivative of $h$ has degree at most $n-2$, and our choice of $C$
makes its weight strictly smaller than $(n-1)(C-1)$.
Every variable in $c$ has adjusted index $-1$, so $c$ uses none
of the variables in $M_0,\ldots,M_m$.

Let $S$ be the coefficient polynomial ring and
$R=S/(F_0,\ldots,F_m)$. Differentiation with respect to a coefficient
variable lowers the coefficient index:
\[
 \frac{\partial F_k}{\partial x_{0,n-1}^{(a)}}
   =[t^{k-a}]\frac{\partial(f_0+h)}{\partial x_{0,n-1}}(X(t)).
\]
The right-hand side is zero for $k<a$ and equals $g$ for $k=a$.
Thus the indicated Jacobian submatrix is triangular, with
\[
 \det\frac{\partial(F_0,\ldots,F_m)}
              {\partial(x_{0,n-1}^{(0)},\ldots,x_{0,n-1}^{(m)})}
       =g^{m+1}.
\]
It follows that $R_g$ is smooth. Corollary~\ref{frob:disjoint-initials}
now gives geometric integrality, normality and strong $F$-regularity
in positive characteristic, as well as the complete-intersection
assertion. Figure~\ref{fig:cyclic-weights} displays the disjoint
products and the unused cofactor for $n=3$.

For characteristic zero, Theorem~\ref{bin:criterion} first gives
geometric integrality and normality. Indeed, the identity and $c_1$
have nonzero coefficients and their union is one alternating cycle.
Weight two on this union and one elsewhere expose precisely their
two disjoint products; every term of $h$ has weight at most $2n-2$.
The monomial initial equations \eqref{cyc:monomial} also give the
complete-intersection property and expected dimension.

Spread the finitely many characteristic-zero coefficients, their
required inverses, and the target over a finitely generated
$\Z$-algebra. The preceding argument gives strong $F$-regularity at
every positive-characteristic geometric specialization. The
characteristic-zero implication from $F$-rational type
\cite[Theorem~4.3]{Smith} gives rational singularities. The
complete-intersection property makes them Gorenstein canonical.
Expected fibre dimension and nonemptiness give faithful flatness.
Independent row and column permutations are coordinate changes, so
the relabelled assertion follows.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]

\node[text=inkBlue] at (1.65,.75) {Coefficient level $a=0$};
\node[text=mutedGray,font=\scriptsize] at (0.55,.13) {$j=0$};
\node[text=mutedGray,font=\scriptsize] at (1.65,.13) {$j=1$};
\node[text=mutedGray,font=\scriptsize] at (2.75,.13) {$j=2$};
\node[text=mutedGray,font=\scriptsize] at (-0.38,-0.55) {$i=0$};
\filldraw[fill=inkBlue!20,draw=white,line width=1pt] (0.00,-1.10) rectangle +(1.1,1.1);
\node at (0.55,-0.40) {$x_{00}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (0.55,-0.84) {$0$};
\filldraw[fill=warmRed!19,draw=white,line width=1pt] (1.10,-1.10) rectangle +(1.1,1.1);
\node at (1.65,-0.40) {$x_{01}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (1.65,-0.84) {$1$};
\filldraw[fill=teal!18,draw=white,line width=1pt] (2.20,-1.10) rectangle +(1.1,1.1);
\node at (2.75,-0.40) {$x_{02}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (2.75,-0.84) {$2$};
\node[text=mutedGray,font=\scriptsize] at (-0.38,-1.65) {$i=1$};
\filldraw[fill=black!3,draw=white,line width=1pt] (0.00,-2.20) rectangle +(1.1,1.1);
\draw[mutedGray,thick,dashed] (0.06,-2.14) rectangle +(.98,.98);
\node at (0.55,-1.50) {$x_{10}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (0.55,-1.94) {$-1$};
\filldraw[fill=inkBlue!20,draw=white,line width=1pt] (1.10,-2.20) rectangle +(1.1,1.1);
\node at (1.65,-1.50) {$x_{11}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (1.65,-1.94) {$0$};
\filldraw[fill=warmRed!19,draw=white,line width=1pt] (2.20,-2.20) rectangle +(1.1,1.1);
\node at (2.75,-1.50) {$x_{12}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (2.75,-1.94) {$1$};
\node[text=mutedGray,font=\scriptsize] at (-0.38,-2.75) {$i=2$};
\filldraw[fill=black!3,draw=white,line width=1pt] (0.00,-3.30) rectangle +(1.1,1.1);
\node at (0.55,-2.60) {$x_{20}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (0.55,-3.04) {$-2$};
\filldraw[fill=black!3,draw=white,line width=1pt] (1.10,-3.30) rectangle +(1.1,1.1);
\draw[mutedGray,thick,dashed] (1.16,-3.24) rectangle +(.98,.98);
\node at (1.65,-2.60) {$x_{21}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (1.65,-3.04) {$-1$};
\filldraw[fill=inkBlue!20,draw=white,line width=1pt] (2.20,-3.30) rectangle +(1.1,1.1);
\node at (2.75,-2.60) {$x_{22}^{(0)}$};
\node[font=\scriptsize,text=mutedGray] at (2.75,-3.04) {$0$};
\node[text=inkBlue] at (6.75,.75) {Coefficient level $a=1$};
\node[text=mutedGray,font=\scriptsize] at (5.65,.13) {$j=0$};
\node[text=mutedGray,font=\scriptsize] at (6.75,.13) {$j=1$};
\node[text=mutedGray,font=\scriptsize] at (7.85,.13) {$j=2$};
\node[text=mutedGray,font=\scriptsize] at (4.72,-0.55) {$i=0$};
\filldraw[fill=violet!16,draw=white,line width=1pt] (5.10,-1.10) rectangle +(1.1,1.1);
\node at (5.65,-0.40) {$x_{00}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (5.65,-0.84) {$3$};
\filldraw[fill=orange!25,draw=white,line width=1pt] (6.20,-1.10) rectangle +(1.1,1.1);
\node at (6.75,-0.40) {$x_{01}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (6.75,-0.84) {$4$};
\filldraw[fill=black!3,draw=white,line width=1pt] (7.30,-1.10) rectangle +(1.1,1.1);
\node at (7.85,-0.40) {$x_{02}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (7.85,-0.84) {$5$};
\node[text=mutedGray,font=\scriptsize] at (4.72,-1.65) {$i=1$};
\filldraw[fill=teal!18,draw=white,line width=1pt] (5.10,-2.20) rectangle +(1.1,1.1);
\node at (5.65,-1.50) {$x_{10}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (5.65,-1.94) {$2$};
\filldraw[fill=violet!16,draw=white,line width=1pt] (6.20,-2.20) rectangle +(1.1,1.1);
\node at (6.75,-1.50) {$x_{11}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (6.75,-1.94) {$3$};
\filldraw[fill=orange!25,draw=white,line width=1pt] (7.30,-2.20) rectangle +(1.1,1.1);
\node at (7.85,-1.50) {$x_{12}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (7.85,-1.94) {$4$};
\node[text=mutedGray,font=\scriptsize] at (4.72,-2.75) {$i=2$};
\filldraw[fill=warmRed!19,draw=white,line width=1pt] (5.10,-3.30) rectangle +(1.1,1.1);
\node at (5.65,-2.60) {$x_{20}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (5.65,-3.04) {$1$};
\filldraw[fill=teal!18,draw=white,line width=1pt] (6.20,-3.30) rectangle +(1.1,1.1);
\node at (6.75,-2.60) {$x_{21}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (6.75,-3.04) {$2$};
\filldraw[fill=violet!16,draw=white,line width=1pt] (7.30,-3.30) rectangle +(1.1,1.1);
\node at (7.85,-2.60) {$x_{22}^{(1)}$};
\node[font=\scriptsize,text=mutedGray] at (7.85,-3.04) {$3$};
\node[text=inkBlue] at (11.85,.75) {Coefficient level $a=2$};
\node[text=mutedGray,font=\scriptsize] at (10.75,.13) {$j=0$};
\node[text=mutedGray,font=\scriptsize] at (11.85,.13) {$j=1$};
\node[text=mutedGray,font=\scriptsize] at (12.95,.13) {$j=2$};
\node[text=mutedGray,font=\scriptsize] at (9.82,-0.55) {$i=0$};
\filldraw[fill=black!3,draw=white,line width=1pt] (10.20,-1.10) rectangle +(1.1,1.1);
\node at (10.75,-0.40) {$x_{00}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (10.75,-0.84) {$6$};
\filldraw[fill=black!3,draw=white,line width=1pt] (11.30,-1.10) rectangle +(1.1,1.1);
\node at (11.85,-0.40) {$x_{01}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (11.85,-0.84) {$7$};
\filldraw[fill=black!3,draw=white,line width=1pt] (12.40,-1.10) rectangle +(1.1,1.1);
\node at (12.95,-0.40) {$x_{02}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (12.95,-0.84) {$8$};
\node[text=mutedGray,font=\scriptsize] at (9.82,-1.65) {$i=1$};
\filldraw[fill=black!3,draw=white,line width=1pt] (10.20,-2.20) rectangle +(1.1,1.1);
\node at (10.75,-1.50) {$x_{10}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (10.75,-1.94) {$5$};
\filldraw[fill=black!3,draw=white,line width=1pt] (11.30,-2.20) rectangle +(1.1,1.1);
\node at (11.85,-1.50) {$x_{11}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (11.85,-1.94) {$6$};
\filldraw[fill=black!3,draw=white,line width=1pt] (12.40,-2.20) rectangle +(1.1,1.1);
\node at (12.95,-1.50) {$x_{12}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (12.95,-1.94) {$7$};
\node[text=mutedGray,font=\scriptsize] at (9.82,-2.75) {$i=2$};
\filldraw[fill=orange!25,draw=white,line width=1pt] (10.20,-3.30) rectangle +(1.1,1.1);
\node at (10.75,-2.60) {$x_{20}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (10.75,-3.04) {$4$};
\filldraw[fill=black!3,draw=white,line width=1pt] (11.30,-3.30) rectangle +(1.1,1.1);
\node at (11.85,-2.60) {$x_{21}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (11.85,-3.04) {$5$};
\filldraw[fill=black!3,draw=white,line width=1pt] (12.40,-3.30) rectangle +(1.1,1.1);
\node at (12.95,-2.60) {$x_{22}^{(2)}$};
\node[font=\scriptsize,text=mutedGray] at (12.95,-3.04) {$6$};
\end{tikzpicture}
\small
\[
\begin{array}{c|l@{\qquad}c|l}
\textcolor{inkBlue}{M_0}&x_{00}^{(0)}x_{11}^{(0)}x_{22}^{(0)}&
\textcolor{violet}{M_3}&x_{00}^{(1)}x_{11}^{(1)}x_{22}^{(1)}\\[3pt]
\textcolor{warmRed}{M_1}&x_{01}^{(0)}x_{12}^{(0)}x_{20}^{(1)}&
\textcolor{orange!80!black}{M_4}&x_{01}^{(1)}x_{12}^{(1)}x_{20}^{(2)}\\[3pt]
\textcolor{teal}{M_2}&x_{02}^{(0)}x_{10}^{(1)}x_{21}^{(1)}&
c&x_{10}^{(0)}x_{21}^{(0)}
\end{array}
\]
\[
\begin{array}{c|c|c}
\text{term in }F_2&\text{adjusted indices}&\text{weight}\\ \hline
M_2&(2,2,2)&3C-12\\
x_{00}^{(0)}x_{11}^{(0)}x_{22}^{(2)}&(0,0,6)&3C-36
\end{array}
\qquad 3C-12>3C-36.
\]
\caption{The weight construction for $n=3$ and $m=4$. Each cell
contains a coefficient variable and its adjusted index $3a+j-i$.
A colour collects the three variables of one $M_k$; the displayed
products use disjoint variable sets. Moving from $M_k$ to $M_{k+3}$
raises every coefficient level by one. The comparison in $F_2$ shows
why equal adjusted indices maximize the weight. The dashed cells
have index $-1$ and form the cofactor $c$, so they are unused by every
$M_k$. Levels three and four occur in the equations but contribute
none of the displayed leading variables.}
\label{fig:cyclic-weights}
\end{figure}

\begin{corollary}[Coefficient families]\label{cyc:families}
The theorem holds fibrewise in the universal family in which all
matching coefficients and all smaller-degree coefficients vary,
after inverting the product $\prod_{b=0}^{n-1}a_{c_b}$.
For every $m$, the universal coefficient-to-target morphism is
faithfully flat and a relative complete intersection; its geometric
fibres have the singularities stated in Theorem~\ref{cyc:criterion}.
These assertions persist under arbitrary base change.
\end{corollary}

\begin{proof}
The leading coefficients in \eqref{cyc:monomial} are units in the
universal coefficient ring. The same monic Groebner basis therefore
works over that ring and over every target ring. Its standard
monomials give a free module, containing the class of $1$, over the
coefficient-and-target base. Thus the morphism is faithfully flat.
The pairwise relatively prime monomial initial sequence proves that
the equations form a relative regular sequence. The geometric-fibre
assertions follow from the theorem.
\end{proof}

The same calculation permits coefficients of $h$ in
$k[t]/(t^{m+1})$. Write $h(t,X)=\sum_{v=0}^m t^v h_v(X)$ with
$\deg_X h_v<n$. Every term in every coefficient of $h(t,X(t))$
still has weight at most $(n-1)C$. In the Jacobian calculation,
$g$ uses $h_0$, and the diagonal entries remain $g$. Thus the
ordinary-source assertions below also allow these coefficients.

\begin{corollary}[Character criterion]\label{cyc:characters}
Let $\lambda\vdash n$. If there are a permutation $\sigma$ and an
$n$-cycle $\tau$ such that every $\chi^\lambda(\sigma\tau^b)$,
$0\le b<n$, is nonzero in $k$, then every ordinary target-jet fibre
of $I_\lambda+h$, with $\deg h<n$, has the conclusions of
Theorem~\ref{cyc:criterion}.
\end{corollary}

\begin{proof}
Label the rows cyclically along $\tau$ and relabel the columns by
$\sigma$. The indicated coset becomes the cyclic-shift matchings of
the theorem. The corresponding coefficients remain the specified
ordinary character values.
\end{proof}
\subsection{Hook characters}

The powers of an $n$-cycle have equal cycle lengths. A reflection
coset in even size has only two cycle types. The exterior-power
character series computes both cases, so the coefficient criterion
reduces to explicit binomial coefficients.

\begin{lemma}[Hook values on cyclic and reflection cosets]
\label{cyc:hook-values}
Let $0\le r\le n-1$ and $\lambda=(n-r,1^r)$.
If a permutation has $d$ cycles, all of length $\ell$, where
$n=d\ell$, then
\begin{equation}\label{cyc:hook-cyclic-value}
 \chi^\lambda(\ell^d)
   =(-1)^{r+\lfloor r/\ell\rfloor}
      \binom{d-1}{\lfloor r/\ell\rfloor}.
\end{equation}
In particular this integer is nonzero.
For $n=2m$, put $\tau(i)=i+1$ and $\rho(i)=-i$ on $\Z/n\Z$.
Then, for every $b$,
\begin{equation}\label{cyc:hook-reflection-value}
       |\chi^\lambda(\rho\tau^b)|
                  =\binom{m-1}{\lfloor r/2\rfloor}.
\end{equation}
\end{lemma}

\begin{proof}
The hook representation is the $r$th exterior power of the standard
representation. The permutation representation has one additional
trivial summand, so its exterior-power character identity gives
\[
 \sum_{r=0}^{n-1}\chi^{(n-r,1^r)}(\mu)t^r
       =\frac{\prod_{j\in\mu}(1-(-t)^j)}{1+t};
\]
see, for example, \cite{Sagan}.
For $\mu=(\ell^d)$, the coefficient of $t^r$ is
\[
 (-1)^r\sum_{j=0}^{q}(-1)^j\binom dj
       =(-1)^{r+q}\binom{d-1}{q},
 \qquad q=\lfloor r/\ell\rfloor\le d-1.
\]
The last equality is the partial alternating binomial-sum identity,
which follows at once from Pascal's formula.

When $n=2m$, the equation for a fixed point of $\rho\tau^b$ is
$2i=-b$ modulo $2m$. Thus its cycle type is $2^m$ if $b$ is odd
and $2^{m-1}1^2$ if $b$ is even.
The first type has value
$(-1)^{r+\lfloor r/2\rfloor}\binom{m-1}{\lfloor r/2\rfloor}$
by \eqref{cyc:hook-cyclic-value}. The character series for the
second type is
\[
                         (1+t)(1-t^2)^{m-1}.
\]
Its coefficients at degrees $2a$ and $2a+1$ are both
$(-1)^a\binom{m-1}{a}$. This proves
\eqref{cyc:hook-reflection-value}, including $r=0,n-1$.
\end{proof}

\begin{corollary}[All ordinary jet fibres of hook immanants]
\label{cyc:hooks}
In characteristic zero, every ordinary target-jet fibre of every
hook immanant has rational, Gorenstein canonical singularities.
The statement includes arbitrary perturbations of total degree less
than the matrix size.

For $\lambda=(n-r,1^r)$, the same fibres are geometrically strongly
$F$-regular in every characteristic $p$ not dividing
\[
 D_{n,r}=\prod_{\ell\mid n}
             \binom{n/\ell-1}{\lfloor r/\ell\rfloor}.
\]
This includes every prime $p\ge n$.
When $n=2m$, the independent sufficient condition
$p\nmid\binom{m-1}{\lfloor r/2\rfloor}$ also applies.
In particular, for every even matrix size, the standard immanant
$I_{(n-1,1)}$ and its sign twist $I_{(2,1^{n-2})}$ have
geometrically strongly $F$-regular ordinary jet fibres at every
order and every target in every positive characteristic.
\end{corollary}

\begin{proof}
The powers of an $n$-cycle have precisely the types $\ell^{n/\ell}$
with $\ell\mid n$. Lemma~\ref{cyc:hook-values} and
Corollary~\ref{cyc:characters} give the cyclic assertion and the
condition involving $D_{n,r}$. Apply the same corollary to the
reflection coset for the second sufficient condition. For $r=1$
or $r=n-2=2m-2$, the binomial coefficient in
\eqref{cyc:hook-reflection-value} is one.
Every upper binomial index in $D_{n,r}$ is less than $n$, so no
prime $p\ge n$ divides any factor.
\end{proof}

\begin{remark}\label{cyc:parity-obstruction}
If $n$ is even and $\lambda$ is self-conjugate, then
$\chi^\lambda$ vanishes on odd permutations. An $n$-cycle is odd,
so every cyclic coset contains odd permutations and fails the
nonvanishing condition of Corollary~\ref{cyc:characters}.
This is an obstruction to that criterion. The all-order normality
and first-jet strong $F$-regularity theorems still apply to these
immanants. The later Corollary~\ref{vfour:immanant} proves the
all-order assertion for $I_{(2,2)}$; its earlier finite window is stated in
Corollary~\ref{ex:small}.
\end{remark}

\subsection{Core and quotient criteria for affine cyclic cosets}

For several affine permutations, a cyclic coset lies in one or
two conjugacy classes. Corollary~\ref{cyc:characters} then requires
only the character values on those classes. Affine permutations give the following cases:
\[
\begin{array}{c|c|c}
\text{size}&\text{coset representative}&\text{cycle types in the coset}\\ \hline
n=dm+1\text{ odd}&i\mapsto ui&d^m1\\
n=2m&i\mapsto-i&2^m,\quad2^{m-1}1^2.
\end{array}
\]
The hypotheses on $u$ will ensure the first row. Core and quotient
coordinates calculate the required character values and, in the
second row, identify the possible cancellation.

For a partition $\nu$, let $H(\nu)$ be its hook-length product,
with $H(\varnothing)=1$. We recall the abacus description of the
$d$-core and $d$-quotient. Choose $L\ge\ell(\lambda)$ divisible by
$d$ and use the beta set
\[
                         B=\{\lambda_i+L-i:1\le i\le L\}.
\]
On runner $r\in\{0,\ldots,d-1\}$, write its occupied positions as
$r+dq_{r,1}>\cdots>r+dq_{r,\ell_r}$. The corresponding quotient
partition is
\[
                   (\nu_r)_j=q_{r,j}-\ell_r+j,
\]
with zero parts omitted. Sliding all beads down their runners gives
the $d$-core. A rim $d$-hook removal moves one bead to a vacant position one place below it,
which removes one box from its quotient partition. In particular,
\[
 |\lambda|=|\operatorname{core}_d(\lambda)|
                       +d\sum_{r=0}^{d-1}|\nu_r|.
\]

\begin{lemma}\label{upchar:ribbon-values}
Let $d\ge2$ and $n=dm+1$. Then
\[
 \chi^\lambda(d^m1)=0
       \quad\Longleftrightarrow\quad
             \operatorname{core}_d(\lambda)\ne(1).
\]
If the core is $(1)$ and the quotient is
$(\nu_0,\ldots,\nu_{d-1})$, then
\begin{equation}\label{upchar:ribbon-count}
 \bigl|\chi^\lambda(d^m1)\bigr|
       =T_d(\lambda):=\frac{m!}{\prod_rH(\nu_r)}.
\end{equation}
For $n=2m$, the value $\chi^\lambda(2^m)$ is nonzero exactly when
the $2$-core is empty. In that case, let $a,b$ be the two quotient
sizes, so $a+b=m$, and put
\[
                         T=\frac{m!}{H(\nu_0)H(\nu_1)}.
\]
Then
\begin{equation}\label{upchar:reflection-values}
 \bigl|\chi^\lambda(2^m)\bigr|=T,\qquad
 \bigl|\chi^\lambda(2^{m-1}1^2)\bigr|
                                  =\frac{|a-b|}{m}T.
\end{equation}
\end{lemma}

\begin{proof}
Label the beads before moving them. The sign of a rim-hook removal
is $(-1)^h$, where $h$ counts the beads crossed in that move.
Beads on a single runner keep their order. Thus the product of
these signs along a chain ending at the core is the sign of the
same initial-to-final bead permutation, independent of the chain.
There is no cancellation among full removal chains.

A chain is determined by a standard tableau on each quotient
partition and an interleaving of their labels. With
$m_r=|\nu_r|$ and $\sum m_r=m$, its number is
\[
 \binom{m}{m_0,\ldots,m_{d-1}}
       \prod_r\frac{m_r!}{H(\nu_r)}
       =\frac{m!}{\prod_rH(\nu_r)}.
\]
For type $d^m1$, every chain must end at $(1)$, whose remaining
character value is one. This proves \eqref{upchar:ribbon-count}
and its vanishing criterion. For type $2^m$, the same argument
ends at the empty partition and gives the value of absolute size $T$.

For type $2^{m-1}1^2$, the residual partition is $(2)$ or $(1,1)$.
Both have character one at $1^2$, but their final dominoes have
opposite signs. Order the quotient components so that their first
boxes correspond to $(2)$ and $(1,1)$, and call their sizes $a,b$.
Record the domino-removal labels in reverse order, so the smallest
label records the final domino. The first component receives an
arbitrary $a$-subset of $\{1,\ldots,m\}$. The proportion containing
the smallest label is
\[
       \frac{\binom{m-1}{a-1}}{\binom ma}=\frac am;
\]
the complementary proportion is $b/m$. If $\epsilon$ is the common sign of a full
chain, the remaining Murnaghan--Nakayama sum is therefore
\[
            \epsilon\frac{aT}{m}-\epsilon\frac{bT}{m}
                    =\epsilon\frac{a-b}{m}T.
\]
This proves the second formula in \eqref{upchar:reflection-values}.
\end{proof}

For example, $(4,2)$ has empty $2$-core and quotient components
$(2)$ and $(1)$. Hence
\[
        T=\frac{3!}{2\cdot1}=3,\qquad U=\frac{|2-1|}{3}T=1.
\]
The three standard bitableaux in Figure~\ref{upchar:quotient-figure}
give the count $T=3$ and the signed difference $U=2-1=1$.
Thus every character value on the reflection coset is nonzero in
characteristic zero and in every characteristic other than three.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[text=inkBlue,align=center] at (1.05,1.35)
 {$\lambda=(4,2)$\\beta set $\{5,2\}$};
\foreach \x/\r in {0/0,2.1/1}{
 \draw[mutedGray] (\x,-2.7)--(\x,.2);
 \node at (\x,.45) {runner $\r$};
}
\foreach \x/\y/\j in {0/-2.4/0,2.1/-2.4/1,0/-1.35/2,2.1/-1.35/3,0/-.3/4,2.1/-.3/5}{
 \node[circle,draw=mutedGray,fill=white,inner sep=1.7pt] (b\j) at (\x,\y) {$\j$};
}
\foreach \j in {2,5}
 \node[circle,draw=inkBlue,fill=paleBlue,inner sep=1.7pt] at (b\j) {$\j$};
\draw[-Stealth,thick,warmRed] (-.33,-1.52)--(-.33,-2.2);
\draw[-Stealth,thick,inkBlue] (2.43,-.48)--(2.43,-2.2);
\node[align=center] at (1.05,-3.15)
 {beads slide to $\{1,0\}$\\empty $2$-core};
\draw[-Stealth,thick,mutedGray] (2.9,-1.3)--(3.65,-1.3);
\node[align=center,text=inkBlue] at (5.15,1.0)
 {Quotient partitions\\$\nu_1=(2),\quad\nu_0=(1)$};
\foreach \x in {4.2,4.8}
 \filldraw[fill=paleBlue,draw=inkBlue] (\x,-.6) rectangle +(.6,.6);
\node at (5.9,-.3) {$a=2$};
\filldraw[fill=warmRed!17,draw=warmRed] (4.2,-1.55) rectangle +(.6,.6);
\node at (5.6,-1.25) {$b=1$};
\node[align=center,text width=3.2cm] at (5.15,-2.8)
 {$T=\binom32\cdot1\cdot1=3$\\[4pt]
  full removal chains\\have sign $+1$};
\node[text=inkBlue] at (10.65,1.0) {The three standard bitableaux};
\foreach \x/\a/\b/\c/\sign in {8.0/1/2/3/{+1},10.1/1/3/2/{+1},12.2/2/3/1/{-1}}{
 \filldraw[fill=paleBlue,draw=inkBlue] (\x,-.6) rectangle +(.55,.55);
 \filldraw[fill=paleBlue,draw=inkBlue] (\x+.55,-.6) rectangle +(.55,.55);
 \node at (\x+.275,-.325) {$\a$};
 \node at (\x+.825,-.325) {$\b$};
 \filldraw[fill=warmRed!17,draw=warmRed] (\x,-1.55) rectangle +(.55,.55);
 \node at (\x+.275,-1.275) {$\c$};
 \node at (\x+.55,-2.05) {$\sign$};
}
\node[align=center] at (10.65,-2.85)
 {label $1$ chooses the last domino\\
  horizontal: $+1$; vertical: $-1$};
\node[draw=inkBlue,fill=paleBlue,inner sep=6pt] at (6.7,-4.5)
 {$\chi^{(4,2)}(2^3)=3,\qquad
   \chi^{(4,2)}(2^2 1^2)=2-1=\dfrac{2-1}{3}\,3=1$};
\end{tikzpicture}
\caption{The core and quotient calculation for $(4,2)$. Moving a bead
down one place on its runner removes a domino. The quotient records
the moves on each runner, and a standard bitableau specifies their
interleaving. With labels recorded in reverse removal order, label $1$
determines the residual two-box partition. Removing every domino gives
three equal signs; leaving the last domino unremoved gives two positive
contributions and one negative contribution.}
\label{upchar:quotient-figure}
\end{figure}

\begin{theorem}\label{upchar:affine-core}
Let $n\ge3$ be odd. Suppose that $d\ge2$ divides $\ell-1$ for
every prime divisor $\ell$ of $n$. Let $\lambda\vdash n$ have
$d$-core $(1)$, and put $m=(n-1)/d$.
Every ordinary target-jet fibre of $I_\lambda+h$, with
$\deg h<n$, has rational, Gorenstein canonical singularities in
characteristic zero. In positive characteristic it is geometrically
strongly $F$-regular whenever
\[
                             p\nmid T_d(\lambda).
\]
In particular every prime $p>m$ is allowed. If the quotient has
one nonempty component and that component is a row or a column,
the conclusion holds in every positive characteristic.
\end{theorem}

\begin{proof}
For each prime power $\ell^e\mid n$, choose a unit of order $d$
modulo $\ell$ and lift it to a $d$th root of unity modulo $\ell^e$.
The lift exists because $\ell\nmid d$. The Chinese remainder
 theorem then gives a unit $u$ modulo $n$ such that
\[
 u^d=1,\qquad \gcd(u^j-1,n)=1\quad(1\le j<d).
\]
On $\Z/n\Z$, put $\tau(i)=i+1$, $\sigma(i)=ui$, and let $T_c$
denote translation by $c$. Since $1-u$ is invertible,
\[
 T_c\sigma T_{-c}(i)=ui+(1-u)c,\qquad
                 c=(1-u)^{-1}ub
\]
conjugates $\sigma$ to $\sigma\tau^b$. The permutation $\sigma$
has one fixed point. Every nonzero point has orbit length $d$,
since $(u^j-1)i=0$ for $j<d$ would force $i=0$.
Thus every member of the coset has type $d^m1$.

Its character coefficients all have absolute value $T_d(\lambda)$
by Lemma~\ref{upchar:ribbon-values}. Corollary~\ref{cyc:characters}
therefore applies in characteristic zero and at every prime not
dividing that integer. The integer $T_d(\lambda)$ divides $m!$,
so it has no prime factor larger than $m$. If the only nonempty
quotient component is a row or column, its hook product is $m!$
and $T_d(\lambda)=1$.
\end{proof}

\begin{theorem}\label{upchar:even-reflection}
Let $n=2m$ and let $\lambda\vdash n$ have empty $2$-core.
Suppose the two quotient sizes $a,b$ are unequal, and define
\[
          T=\frac{m!}{H(\nu_0)H(\nu_1)},\qquad
          U=\frac{|a-b|T}{m}.
\]
Every ordinary target-jet fibre of $I_\lambda+h$, with
$\deg h<n$, has rational, Gorenstein canonical singularities in
characteristic zero and is geometrically strongly $F$-regular in
every characteristic $p\nmid TU$. This includes every prime
$p>m$. If $n\equiv2\pmod4$, the quotient sizes are automatically
unequal, so every partition with empty $2$-core is covered.
\end{theorem}

\begin{proof}
For $\rho(i)=-i$ and $\tau(i)=i+1$ on $\Z/(2m)\Z$, the fixed-point
condition for $\rho\tau^b$ is $2i=-b$. It has no solution for odd
$b$ and two solutions for even $b$. The two cycle types are
therefore $2^m$ and $2^{m-1}1^2$, with character values of absolute
sizes $T,U$. Apply Corollary~\ref{cyc:characters}.

The integer $T$ divides $m!$. Also
\[
                 U=\frac{|a-b|(m-1)!}{H(\nu_0)H(\nu_1)}
\]
is an integer whose numerator has no prime factor greater than
$m$, since $|a-b|\le m$. Finally, if $n\equiv2\pmod4$, then
$a+b=m$ is odd and hence $a\ne b$.
\end{proof}

\subsection{Two-row characters and the double cover}

For $(m,m)$ with $m$ even, the character vanishes on the reflection
class $2^{m-1}1^2$. A lift through a double cover changes the cycle types
while keeping their character values accessible by counting subsets.
For a cycle type $\mu=(\mu_1,\ldots,\mu_e)$ of $N$ and
$0\le r\le N/2$, that count gives
\begin{equation}\label{upchar:two-row-coefficient}
 \chi^{(N-r,r)}(\mu)
       =[z^r](1-z)\prod_{j=1}^e(1+z^{\mu_j}).
\end{equation}
Indeed, the coefficient of $z^r$ counts invariant $r$-subsets.
The permutation character on these subsets is the sum of
$\chi^{(N-j,j)}$ for $0\le j\le r$, so subtracting the analogous
$(r-1)$-subset character proves the identity.

\begin{lemma}\label{upchar:rectangle-coefficients}
Let $a,e\ge0$, and put
\[
 Q(z)=(1+z^2)^a(1+z)^{2e},\qquad L=a+e.
\]
If $e\ge2$, the central coefficient of $Q$ is strictly larger than
either adjacent coefficient. If $e=0$, the difference
$[z^L]Q-[z^{L+1}]Q$ is nonzero.
\end{lemma}

\begin{proof}
For $e=0$, the difference is
\[
 \begin{cases}
  \binom a{a/2},&a\text{ even},\\
  -\binom a{(a+1)/2},&a\text{ odd}.
 \end{cases}
\]
For $e=1$, the coefficients at $2j$ and $2j+1$ are
\[
 \binom aj+\binom a{j-1},\qquad 2\binom aj.
\]
They form a symmetric unimodal sequence. Its central coefficient is
strictly larger than the coefficient two places away; its central
plateau has length one or three. Multiplication by $(1+z)^2$ preserves
symmetry and unimodality. If $b_j=b_{2L-j}$ are the old coefficients,
the new difference at the centre is
\[
 (b_{L+1}+2b_L+b_{L-1})
 -(b_{L+2}+2b_{L+1}+b_L)=b_L-b_{L+2}>0.
\]
This proves the assertion for $e=2$, and further multiplication by
$(1+z)^2$ preserves its strict central inequality.
\end{proof}

\begin{proposition}[A cyclic coset for every even rectangle]
\label{upchar:two-sheeted-lift}
For every $s\ge2$, there is an explicit permutation
$\sigma_s\in S_{4s}$ such that
\[
       \chi^{(2s,2s)}(\sigma_s\tau^b)\ne0
           \qquad(0\le b<4s),\qquad \tau(x)=x+1\pmod{4s}.
\]
For even $s$, and for odd $s\ge7$, the construction below gives all
the character values by \eqref{upchar:lift-character-values}.
For $s=3$ their absolute values belong to $\{2,4\}$; for $s=5$
they belong to $\{2,4,6,12\}$.
\end{proposition}

\begin{proof}
First suppose that $s$ is even or $s\ge7$. Work on the double cover
\[
          \Z/(4s)\Z\longrightarrow\Z/(2s)\Z.
\]
Choose a set $S\subset\Z/(2s)\Z$ containing exactly one of $i,i+s$
for every $i$. Define the sheet exchange and the lifted reflection by
\[
 D_S(x)=x+2s\,\mathbf1_S(\bar x),\qquad
 R(x)=-x,\qquad \sigma_s=R D_S.
\]
For $b\in\Z/(4s)\Z$, set
\[
             k_b=|S\cap(b-S)|,\qquad g_b=\sigma_s\tau^b.
\]
The permutation induced by $g_b$ on the base is $i\mapsto-i-b$.
Over a base two-cycle, two applications of $g_b$ either fix each
sheet or exchange the sheets. The lift therefore consists of two
two-cycles in the first case and one four-cycle in the second.
The set on which the exchange occurs is computed by
\[
 g_b^2=D_{(-S)\mathbin{\triangle}(S-b)},\qquad
 |(-S)\mathbin{\triangle}(S-b)|=2(s-k_b).
\]
Each four-cycle lies over two base points, so $g_b$ has exactly
$s-k_b$ four-cycles. Every other cycle has length
one or two. If $b$ is odd, the base has no fixed point. If $b$ is even, its two fixed points differ by $s$.
At a fixed base point $i$, the sheet action has parity
\begin{equation}\label{upchar:fixed-sheet-actions}
 \epsilon_i=\frac{2i+b}{2s}+\mathbf1_S(i+b)\pmod2,
 \qquad \epsilon_{i+s}=\epsilon_i.
\end{equation}
The fraction is integral because $2i=-b$ on the base. Replacing
$i$ by $i+s$ adds one to it and replaces the indicator by its
complement, leaving the parity unchanged. Thus both base points
lift to fixed points, or both lift to two-cycles. Consequently the only possible types are
\[
 \begin{array}{c|c}
 \text{number of fixed points}&\text{cycle type of }g_b\\ \hline
 0&4^{s-k_b}2^{2k_b},\\
 4&4^{s-k_b}2^{2k_b-2}1^4.
 \end{array}
\]
In the second row, $b$ is even and $k_b$ is odd: in the count of
ordered pairs $x,y\in S$ with $x+y=b$, the off-diagonal pairs occur
twice, while precisely one of the two solutions of $2x=b$ lies in $S$.

Formula \eqref{upchar:two-row-coefficient} now gives
\begin{equation}\label{upchar:lift-character-values}
 \begin{split}
 A_s(k)&=[z^s](1+z^2)^{s-k}(1+z)^{2k},\\
 B_s(k)&=2\bigl([z^{s-1}]-[z^s]\bigr)
                      (1+z^2)^{s-k}(1+z)^{2k-2}.
 \end{split}
\end{equation}
These are respectively the values for the two rows of the table.
For the second formula, the even-degree part of
$(1-x)(1+x)^4$ is $1+2x^2-3x^4$. If
$Q(z)=(1+z^2)^{s-k}(1+z)^{2k-2}$, its degree is $2s-2$, so
\[
 [z^s]Q+2[z^{s-1}]Q-3[z^{s-2}]Q
               =2\bigl([z^{s-1}]Q-[z^s]Q\bigr)
\]
by symmetry of its coefficients. This gives the expression for $B_s(k)$; Figure~\ref{upchar:lift-figure}
works out both values for $s=7$ and $k=3$ from the actual lifted cycles.
The coefficient $A_s(k)$ is positive for $k\ge1$: the subset sums
of $s-k$ copies of $2$ and $2k$ copies of $1$ include $s$.
For $k=0$, it is positive exactly when $s$ is even. For the second, $k$ is odd. If $k=1$,
the last part of Lemma~\ref{upchar:rectangle-coefficients} applies.
If $k\ge3$, its first part applies with $a=s-k$ and $e=k-1$.
Thus $B_s(k)$ never vanishes in the required cases.

For even $s$, take $S=\{1,\ldots,s\}$; the preceding calculation
already proves all the required nonvanishing. For odd $s\ge7$, take
\[
                   S=\bigl(\{1,\ldots,s\}\setminus\{3\}\bigr)
                                           \cup\{s+3\}.
\]
This still selects one member of every pair $i,i+s$, and $S+S$ is
the whole group. To see the latter assertion, let
$A=\{1,\ldots,s\}\setminus\{3\}$. The sums $1+1,1+2,2+2$, the
intervals $1+\{4,\ldots,s\}$ and $2+\{4,\ldots,s\}$, and
$\{4,\ldots,s\}+\{4,\ldots,s\}$ cover $[2,2s]$.
The remaining residue is
\[
                         1\equiv(s+3)+(s-2)\pmod{2s},
\]
and $s-2\in A$. Hence $k_b\ge1$ for every $b$, as required.

For the two remaining cases use a different double lift. If
$\pi\in S_{2s}$ is written on $\{0,\ldots,2s-1\}$, put
\[
                    \sigma_s(2i+j)=2\pi(i)+j,
                      \qquad j\in\{0,1\}.
\]
The following table records the permutations and all their character
values. The last column lists the even and odd shifts separately,
with $b$ running from $0$ to $2s-1$ in each row.
Every entry follows directly from
\eqref{upchar:two-row-coefficient}, so these are finite certificates.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{c|l|l}
 $s$&$\pi$ in one-line notation&
 $\chi^{(2s,2s)}(\sigma_s\tau^{2b}),\quad
  \chi^{(2s,2s)}(\sigma_s\tau^{2b+1})$\\ \hline
 $3$&$(0,2,5,1,4,3)$&
 $\begin{array}{l}(4,4,4,2,2,2)\\(2,2,2,2,2,2)\end{array}$\\
 $5$&$(0,1,3,9,7,6,5,4,2,8)$&
 $\begin{array}{l}(4,4,12,2,4,4,4,2,12,4)\\
                         (2,2,2,6,6,6,6,2,2,2)\end{array}$
\end{tabular}
\end{center}
\end{proof}

\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 point/.style={circle,draw=inkBlue,fill=white,inner sep=2pt,font=\scriptsize}]
\node[anchor=west,text=inkBlue] at (0,.7)
 {(a) The sheet-exchange set $S\subset\Z/(14)\Z$};

\draw[mutedGray!45] (0.55,0)--(0.55,-.85);
\node[circle,draw=mutedGray,fill=white,minimum size=.43cm,inner sep=1pt] at (0.55,-0.00) {$0$};
\node[circle,draw=mutedGray,fill=paleBlue,minimum size=.43cm,inner sep=1pt] at (0.55,-0.85) {$7$};
\draw[mutedGray!45] (1.39,0)--(1.39,-.85);
\node[circle,draw=mutedGray,fill=paleBlue,minimum size=.43cm,inner sep=1pt] at (1.39,-0.00) {$1$};
\node[circle,draw=mutedGray,fill=white,minimum size=.43cm,inner sep=1pt] at (1.39,-0.85) {$8$};
\draw[mutedGray!45] (2.23,0)--(2.23,-.85);
\node[circle,draw=mutedGray,fill=paleBlue,minimum size=.43cm,inner sep=1pt] at (2.23,-0.00) {$2$};
\node[circle,draw=mutedGray,fill=white,minimum size=.43cm,inner sep=1pt] at (2.23,-0.85) {$9$};
\draw[mutedGray!45] (3.07,0)--(3.07,-.85);
\node[circle,draw=warmRed,fill=white,minimum size=.43cm,inner sep=1pt] at (3.07,-0.00) {$3$};
\node[circle,draw=warmRed,fill=warmRed!25,minimum size=.43cm,inner sep=1pt] at (3.07,-0.85) {$10$};
\draw[-Stealth,warmRed,thick] (3.36,-.24)--(3.36,-.60);
\draw[mutedGray!45] (3.91,0)--(3.91,-.85);
\node[circle,draw=mutedGray,fill=paleBlue,minimum size=.43cm,inner sep=1pt] at (3.91,-0.00) {$4$};
\node[circle,draw=mutedGray,fill=white,minimum size=.43cm,inner sep=1pt] at (3.91,-0.85) {$11$};
\draw[mutedGray!45] (4.75,0)--(4.75,-.85);
\node[circle,draw=mutedGray,fill=paleBlue,minimum size=.43cm,inner sep=1pt] at (4.75,-0.00) {$5$};
\node[circle,draw=mutedGray,fill=white,minimum size=.43cm,inner sep=1pt] at (4.75,-0.85) {$12$};
\draw[mutedGray!45] (5.59,0)--(5.59,-.85);
\node[circle,draw=mutedGray,fill=paleBlue,minimum size=.43cm,inner sep=1pt] at (5.59,-0.00) {$6$};
\node[circle,draw=mutedGray,fill=white,minimum size=.43cm,inner sep=1pt] at (5.59,-0.85) {$13$};
\node[anchor=west,align=left] at (7.0,-.35)
 {$S=(\{1,\ldots,7\}\setminus\{3\})\cup\{10\}$\\[4pt]
  one chosen point in each pair $i,i+7$\\[4pt]
  the new sum $10+5\equiv1\pmod {14}$};
\node[anchor=west,text=inkBlue] at (0,-1.65)
 {$k_b=|S\cap(b-S)|$: every residue is a sum of two members of $S$};

\node[font=\scriptsize] at (1.05,-2.12) {$0$};
\filldraw[fill=paleBlue,draw=white] (0.63,-2.81) rectangle +(.84,.44);
\node at (1.05,-2.59) {$3$};
\node[font=\scriptsize] at (1.91,-2.12) {$1$};
\filldraw[fill=paleBlue,draw=white] (1.49,-2.81) rectangle +(.84,.44);
\node at (1.91,-2.59) {$2$};
\node[font=\scriptsize] at (2.77,-2.12) {$2$};
\filldraw[fill=paleBlue,draw=white] (2.35,-2.81) rectangle +(.84,.44);
\node at (2.77,-2.59) {$3$};
\node[font=\scriptsize] at (3.63,-2.12) {$3$};
\filldraw[fill=paleBlue,draw=white] (3.21,-2.81) rectangle +(.84,.44);
\node at (3.63,-2.59) {$4$};
\node[font=\scriptsize] at (4.49,-2.12) {$4$};
\filldraw[fill=paleBlue,draw=white] (4.07,-2.81) rectangle +(.84,.44);
\node at (4.49,-2.59) {$1$};
\node[font=\scriptsize] at (5.35,-2.12) {$5$};
\filldraw[fill=paleBlue,draw=white] (4.93,-2.81) rectangle +(.84,.44);
\node at (5.35,-2.59) {$2$};
\node[font=\scriptsize] at (6.21,-2.12) {$6$};
\filldraw[fill=paleBlue,draw=white] (5.79,-2.81) rectangle +(.84,.44);
\node at (6.21,-2.59) {$5$};
\node[font=\scriptsize] at (7.07,-2.12) {$7$};
\filldraw[fill=paleBlue,draw=white] (6.65,-2.81) rectangle +(.84,.44);
\node at (7.07,-2.59) {$4$};
\node[font=\scriptsize] at (7.93,-2.12) {$8$};
\filldraw[fill=paleBlue,draw=white] (7.51,-2.81) rectangle +(.84,.44);
\node at (7.93,-2.59) {$5$};
\node[font=\scriptsize] at (8.79,-2.12) {$9$};
\filldraw[fill=paleBlue,draw=white] (8.37,-2.81) rectangle +(.84,.44);
\node at (8.79,-2.59) {$4$};
\node[font=\scriptsize] at (9.65,-2.12) {$10$};
\filldraw[fill=paleBlue,draw=white] (9.23,-2.81) rectangle +(.84,.44);
\node at (9.65,-2.59) {$3$};
\node[font=\scriptsize] at (10.51,-2.12) {$11$};
\filldraw[fill=paleBlue,draw=white] (10.09,-2.81) rectangle +(.84,.44);
\node at (10.51,-2.59) {$6$};
\node[font=\scriptsize] at (11.37,-2.12) {$12$};
\filldraw[fill=paleBlue,draw=white] (10.95,-2.81) rectangle +(.84,.44);
\node at (11.37,-2.59) {$5$};
\node[font=\scriptsize] at (12.23,-2.12) {$13$};
\filldraw[fill=paleBlue,draw=white] (11.81,-2.81) rectangle +(.84,.44);
\node at (12.23,-2.59) {$2$};
\node at (.22,-2.12) {$b$};
\node at (.22,-2.59) {$k_b$};
\node[anchor=west,text=inkBlue] at (0,-3.4)
 {(b) The full lift $g_0=R D_S$: one panel for each orbit of $i\mapsto-i$};

\draw[draw=mutedGray!45,rounded corners=2pt] (0.00,-3.85) rectangle +(3.18,-2.13);
\node[text=inkBlue] at (1.59,-4.10) {$\{0\}$};
\node[point] (p0_0) at (0.90,-4.90) {$0$};
\path[-Stealth,inkBlue] (p0_0) edge[loop below,looseness=5] (p0_0);
\node[point] (p0_1) at (2.28,-4.90) {$14$};
\path[-Stealth,inkBlue] (p0_1) edge[loop below,looseness=5] (p0_1);
\node at (1.59,-5.70) {$(1+x)^2$};
\draw[draw=mutedGray!45,rounded corners=2pt] (3.48,-3.85) rectangle +(3.18,-2.13);
\node[text=inkBlue] at (5.07,-4.10) {$\{1,13\}$};
\node[point] (p1_0) at (4.05,-4.64) {$1$};
\node[point] (p1_1) at (6.09,-4.64) {$13$};
\node[point] (p1_2) at (6.09,-5.25) {$15$};
\node[point] (p1_3) at (4.05,-5.25) {$27$};
\draw[-Stealth,thick,inkBlue] (p1_0)--(p1_1);
\draw[-Stealth,thick,warmRed] (p1_1)--(p1_2);
\draw[-Stealth,thick,inkBlue] (p1_2)--(p1_3);
\draw[-Stealth,thick,warmRed] (p1_3)--(p1_0);
\node at (5.07,-5.70) {$1+x^4$};
\draw[draw=mutedGray!45,rounded corners=2pt] (6.96,-3.85) rectangle +(3.18,-2.13);
\node[text=inkBlue] at (8.55,-4.10) {$\{2,12\}$};
\node[point] (p2_0) at (7.53,-4.64) {$2$};
\node[point] (p2_1) at (9.57,-4.64) {$12$};
\node[point] (p2_2) at (9.57,-5.25) {$16$};
\node[point] (p2_3) at (7.53,-5.25) {$26$};
\draw[-Stealth,thick,inkBlue] (p2_0)--(p2_1);
\draw[-Stealth,thick,warmRed] (p2_1)--(p2_2);
\draw[-Stealth,thick,inkBlue] (p2_2)--(p2_3);
\draw[-Stealth,thick,warmRed] (p2_3)--(p2_0);
\node at (8.55,-5.70) {$1+x^4$};
\draw[draw=mutedGray!45,rounded corners=2pt] (10.44,-3.85) rectangle +(3.18,-2.13);
\node[text=inkBlue] at (12.03,-4.10) {$\{3,11\}$};
\node[point] (p3_0) at (11.01,-4.64) {$3$};
\node[point] (p3_1) at (13.05,-4.64) {$25$};
\draw[Stealth-Stealth,thick,warmRed] (p3_0)--(p3_1);
\node[point] (p3_2) at (11.01,-5.25) {$11$};
\node[point] (p3_3) at (13.05,-5.25) {$17$};
\draw[Stealth-Stealth,thick,warmRed] (p3_2)--(p3_3);
\node at (12.03,-5.70) {$(1+x^2)^2$};
\draw[draw=mutedGray!45,rounded corners=2pt] (0.00,-6.20) rectangle +(3.18,-2.13);
\node[text=inkBlue] at (1.59,-6.45) {$\{4,10\}$};
\node[point] (p4_0) at (0.57,-6.99) {$4$};
\node[point] (p4_1) at (2.61,-6.99) {$10$};
\draw[Stealth-Stealth,thick,inkBlue] (p4_0)--(p4_1);
\node[point] (p4_2) at (0.57,-7.60) {$18$};
\node[point] (p4_3) at (2.61,-7.60) {$24$};
\draw[Stealth-Stealth,thick,inkBlue] (p4_2)--(p4_3);
\node at (1.59,-8.05) {$(1+x^2)^2$};
\draw[draw=mutedGray!45,rounded corners=2pt] (3.48,-6.20) rectangle +(3.18,-2.13);
\node[text=inkBlue] at (5.07,-6.45) {$\{5,9\}$};
\node[point] (p5_0) at (4.05,-6.99) {$5$};
\node[point] (p5_1) at (6.09,-6.99) {$9$};
\node[point] (p5_2) at (6.09,-7.60) {$19$};
\node[point] (p5_3) at (4.05,-7.60) {$23$};
\draw[-Stealth,thick,inkBlue] (p5_0)--(p5_1);
\draw[-Stealth,thick,warmRed] (p5_1)--(p5_2);
\draw[-Stealth,thick,inkBlue] (p5_2)--(p5_3);
\draw[-Stealth,thick,warmRed] (p5_3)--(p5_0);
\node at (5.07,-8.05) {$1+x^4$};
\draw[draw=mutedGray!45,rounded corners=2pt] (6.96,-6.20) rectangle +(3.18,-2.13);
\node[text=inkBlue] at (8.55,-6.45) {$\{6,8\}$};
\node[point] (p6_0) at (7.53,-6.99) {$6$};
\node[point] (p6_1) at (9.57,-6.99) {$8$};
\node[point] (p6_2) at (9.57,-7.60) {$20$};
\node[point] (p6_3) at (7.53,-7.60) {$22$};
\draw[-Stealth,thick,inkBlue] (p6_0)--(p6_1);
\draw[-Stealth,thick,warmRed] (p6_1)--(p6_2);
\draw[-Stealth,thick,inkBlue] (p6_2)--(p6_3);
\draw[-Stealth,thick,warmRed] (p6_3)--(p6_0);
\node at (8.55,-8.05) {$1+x^4$};
\draw[draw=mutedGray!45,rounded corners=2pt] (10.44,-6.20) rectangle +(3.18,-2.13);
\node[text=inkBlue] at (12.03,-6.45) {$\{7\}$};
\node[point] (p7_0) at (11.34,-7.25) {$7$};
\path[-Stealth,inkBlue] (p7_0) edge[loop below,looseness=5] (p7_0);
\node[point] (p7_1) at (12.72,-7.25) {$21$};
\path[-Stealth,inkBlue] (p7_1) edge[loop below,looseness=5] (p7_1);
\node at (12.03,-8.05) {$(1+x)^2$};
\node[anchor=west,text=inkBlue] at (0,-8.8)
 {(c) Each cycle is either entirely inside an invariant subset or entirely outside it};
\node[align=center] at (6.8,-9.5)
 {$g_0:\ 4^4 2^4 1^4,\qquad
  \chi^{(14,14)}(g_0)=[x^{14}](1-x)(1+x^4)^4(1+x^2)^4(1+x)^4$};
\node[anchor=west,align=left] at (.1,-10.65)
 {$Q(z)=(1+z^2)^4(1+z)^4$\\[5pt]
  $B_7(3)=2\bigl([z^6]Q-[z^7]Q\bigr)$\\[5pt]
  $\phantom{B_7(3)}=2(44-40)=8$};

\filldraw[fill=paleBlue,draw=inkBlue] (7.70,-11.55) rectangle +(.8,1.08);
\node[font=\scriptsize] at (8.10,-10.32) {$40$};
\node[font=\scriptsize] at (8.10,-11.83) {$[z^{5}]Q$};
\filldraw[fill=inkBlue!28,draw=inkBlue] (8.95,-11.55) rectangle +(.8,1.19);
\node[font=\scriptsize] at (9.35,-10.21) {$44$};
\node[font=\scriptsize] at (9.35,-11.83) {$[z^{6}]Q$};
\filldraw[fill=paleBlue,draw=inkBlue] (10.20,-11.55) rectangle +(.8,1.08);
\node[font=\scriptsize] at (10.60,-10.32) {$40$};
\node[font=\scriptsize] at (10.60,-11.83) {$[z^{7}]Q$};
\node[align=center] at (6.8,-12.55)
 {$g_{14}:\ 4^4 2^6,\qquad
  A_7(3)=[z^7](1+z^2)^4(1+z)^6=168$};
\end{tikzpicture}
\caption{The global double-cover construction for $s=7$, hence
$\lambda=(14,14)$. Panel (a) displays the selector and every convolution
count $k_b$. The red change replaces $3$ by its opposite point $10$;
it provides the previously missing residue $1$. Panel (b) gives all
cycles of $g_0$ on the 28 labels. Blue arrows stay on the same sheet;
red arrows exchange sheets. The four fixed points, four two-cycles
and four four-cycles give the factors in panel (c). The character is
the difference between the numbers of invariant 14-subsets and
13-subsets. The three bars show the central coefficients of $Q$.
Adding 14 to the coset parameter exchanges the sheets: the four fixed
points become two two-cycles, giving the value $A_7(3)$ instead.}
\label{upchar:lift-figure}
\end{figure}

\begin{corollary}[All even-size two-row immanants]
\label{upchar:even-two-rows}
Let $n$ be even, let $\lambda\vdash n$ have at most two rows or at
most two columns, and let $\deg h<n$. In characteristic zero, every
ordinary target-jet fibre of $I_\lambda+h$ has geometric rational,
Gorenstein canonical singularities. This holds at every order and
also permits coefficients of $h$ in the truncated target ring.

For $\lambda=(n-r,r)$ other than rectangles with even row length, the sufficient
prime conditions of Theorem~\ref{upchar:even-reflection} apply;
in particular every $p>n/2$ is allowed. For the rectangle
$\lambda=(2s,2s)$, $s\ge2$, the same fibres are geometrically
strongly $F$-regular whenever $p\nmid D_s$, where
\[
 D_s=\prod_{b=0}^{4s-1}
          |\chi^{(2s,2s)}(\sigma_s\tau^b)|.
\]
The construction and \eqref{upchar:lift-character-values} determine
this nonzero integer explicitly. For $s=3$ the condition is $p\ne2$,
and for $s=5$ it is $p\ne2,3$. The same conditions hold for the
transposed partitions. For $(2,2)$ the all-prime conclusion follows
from Corollary~\ref{vfour:immanant}.

Moreover, in characteristic zero, for every finite local $k$-algebra
$A$ with residue field $k$ and embedding dimension at most two,
every $h\in A[X]$ with $\deg_X h<n$, and every $\eta\in A$,
the coefficient scheme
\[
                         I_\lambda(X)+h(X)=\eta
\]
is a geometrically integral complete intersection of dimension
$\ell(A)(n^2-1)$.
\end{corollary}

\begin{proof}
For $n=2m$ and $t=\lfloor r/2\rfloor$, formula
\eqref{upchar:two-row-coefficient} gives
\begin{equation}\label{upchar:two-row-reflection-values}
 \begin{split}
 \chi^{(2m-r,r)}(2^m)&=(-1)^r\binom mt,\\
 \chi^{(2m-r,r)}(2^{m-1}1^2)
                    &=\binom{m-1}t-\binom{m-1}{t-1}.
 \end{split}
\end{equation}
The second value vanishes precisely when $r=m$ and $m$ is even.
Thus the other cases satisfy the reflection criterion, with every
prime $p>m$ allowed by Theorem~\ref{upchar:even-reflection}.
For the even rectangles use Proposition~\ref{upchar:two-sheeted-lift} and
Corollary~\ref{cyc:characters}; transposition changes each coefficient
only by a sign. The weights in Theorem~\ref{cyc:criterion} also make
every term of a truncated-ring-valued perturbation of matrix degree
less than $n$ strictly smaller than the selected leading monomials.
Its proof therefore gives that additional coefficient scope.
Finally apply the associated-graded source comparison in
Corollary~\ref{cyc:two-sources}, and use
Corollary~\ref{vfour:all-size-four} for $(2,2)$.
\end{proof}

\begin{corollary}\label{upchar:explicit-families}
The following families have ordinary target-jet fibres with rational
singularities at every order in characteristic zero, including every perturbation
of degree less than the matrix size:
\begin{enumerate}
\item every partition with $2$-core $(1)$ in odd size;
\item every two-row partition $(2m-r,r)$ in even size;
\item every two-row partition $(2m+1-2s,2s)$ in odd size;
\item the transposes of all these partitions.
\end{enumerate}
In particular $(n-2,2)$ and its transpose are covered for every
$n\ge5$. The positive-characteristic conclusion holds for every
$p>\lfloor n/2\rfloor$ in these families, except that rectangles
$(m,m)$ with $m$ even use the explicit sufficient conditions in
Corollary~\ref{upchar:even-two-rows}. The same conditions apply
to their transposes.

For every odd $n\ge5$, the partitions $(n-3,2,1)$ and
$(3,2,1^{n-5})$ have geometrically strongly $F$-regular ordinary
target-jet fibres in every positive characteristic. If $n$ is an
odd prime, the same all-prime statement holds for every partition
\[
                    (n-r-1,2,1^{r-1}),\qquad1\le r\le n-3.
\]
All these assertions include perturbations of degree less than $n$.
\end{corollary}

\begin{proof}
Corollary~\ref{upchar:even-two-rows} gives the even-size assertion.
For odd size use Theorem~\ref{upchar:affine-core} with $d=2$.
Formula \eqref{upchar:two-row-coefficient}, at the type $2^m1$,
gives zero for an odd second-row length and gives
\[
                \chi^{(2m+1-2s,2s)}(2^m1)
                         =\binom ms-\binom m{s-1}>0
\]
for an even second-row length $2s\le m$. Transposition tensors
the character with the sign character, preserving nonvanishing
and every absolute-value assertion.

For $n=2m+1\ge5$, the four-bead beta set of $(2m-2,2,1)$ is
\[
                              \{2m+1,4,2,0\}.
\]
The three even beads are already in their lowest positions. The
single odd bead moves from $2m+1$ to $1$, so the $2$-core is $(1)$
and the only nonempty quotient component is the row $(m)$.
Thus $T_2=1$ and Theorem~\ref{upchar:affine-core} gives every prime.
Its transposed partition has the same absolute character value.

For prime $n$, take $d=n-1$ in that theorem. Removing $(1,1)$
from $(n-r-1,2,1^{r-1})$ leaves a connected rim hook of length
$n-1$. The $(n-1)$-core is $(1)$ and its quotient has one box,
so the selected coefficient is again a unit.
\end{proof}

\begin{remark}\label{upchar:coefficient-families}
The arguments also apply to class-function matching polynomials.
For the odd affine coset, invert the coefficient of the class
$d^m1$. For the even reflection coset, invert those of $2^m$ and
$2^{m-1}1^2$. For the rectangle lift, invert the class coefficients
of its displayed coset. All other class coefficients and all
smaller-degree coefficients remain arbitrary. The universal
families inherit the relative complete-intersection and geometric
fibre conclusions of Theorem~\ref{cyc:criterion} on these open
subsets of their coefficient spaces.
\end{remark}

\subsection{Finite local sources with two generators}

For a finite local $k$-algebra $A$ with residue field $k$, let
$\ell(A)=\dim_k A$ and
$\operatorname{edim}A=\dim_k\mathfrak m_A/\mathfrak m_A^2$.
For a $k$-scheme $X$, the generalized jet scheme $J_A(X)$ represents
maps $\Spec A\to X$ and has a centre map $\pi_A:J_A(X)\to X$.

\begin{corollary}\label{cyc:two-sources}
Assume characteristic zero and let $f_0$ satisfy the cyclic-coefficient
hypothesis of Theorem~\ref{cyc:criterion}. For every finite local
$k$-algebra $A$ of embedding dimension at most two and residue field
$k$, every $h\in A[X]$ of degree less than $n$, and every $\eta\in A$,
the coefficient equations
\[
                         f_0(X)+h(X)=\eta\quad\text{in }A
\]
define a geometrically integral complete intersection of dimension
$\ell(A)(n^2-1)$. This applies to every permanent, determinant and hook immanant,
and to the two-row families other than $(2,2)$ covered in
Corollary~\ref{upchar:even-two-rows}.
Corollary~\ref{vfour:all-size-four} also includes $(2,2)$.
The algebra $A$ may be non-graded and non-Gorenstein.
\end{corollary}

\begin{proof}
It suffices to work over an algebraic closure. Put $X=V(f_0)$.
Every $J_m(X)$ has rational singularities by
Theorem~\ref{cyc:criterion}. Musta\c{t}\u{a}'s criterion
\cite[Theorem~0.1]{M01} therefore makes every
$J_s(J_m(X))$ integral. His graded-source criterion
\cite[Proposition~5.4]{M14} gives integrality for every graded finite
local source of embedding dimension at most two. We include the
comparison needed for an arbitrary source.

Choose a basis $e_0=1,e_1,\ldots,e_{L-1}$ of $A$, adapted to the
powers of its maximal ideal, and let $\nu_a$ be the order of $e_a$.
Give each coefficient variable $X_{ia}$ in
$X_i=\sum_aX_{ia}e_a$ weight $\nu_a$. A product of basis elements
can contribute to $e_a$ only if the sum of its orders is at most
$\nu_a$. The part of weight $\nu_a$ in the $e_a$ coefficient
equation is therefore the corresponding equation for
$\operatorname{gr}_{\mathfrak m}A$. It follows that
\[
 I_{\operatorname{gr}A}\subseteq\operatorname{in}_{\nu}I_A.
\]
Equations on the centre variables have weight zero and can be added
to both ideals. Since passing to an initial ideal preserves dimension,
for every closed $Z\subseteq X$ we obtain
\[
 \dim\pi_A^{-1}(Z)\le
                  \dim\pi_{\operatorname{gr}A}^{-1}(Z).
\]
The two source algebras have the same length and embedding dimension.

Take $Z=\Sing X$ and write $D=\dim X=n^2-1$.
The right-hand side is strictly less than $L D$, since
$J_{\operatorname{gr}A}(X)$ is integral and has its dense smooth
open over $X_{\rm sm}$. Every component of $J_A(X)$ has dimension
at least $L D$, because its ideal has $L$ generators in $Ln^2$
variables. Consequently every component meets the irreducible smooth
open over $X_{\rm sm}$. Thus $J_A(X)$ is irreducible, has expected
dimension and is a complete intersection. It is generically reduced;
the Cohen--Macaulay property then makes it reduced.

Finally give all $Ln^2$ coefficient variables ordinary weight one.
The coefficient equations for $f_0$ are the highest-degree parts of
the equations for $f_0+h-\eta$, even when $h$ has coefficients in
$A$. Their integral quotient and regular-sequence property were just
proved. Lemma~\ref{bin:filtered} identifies the full initial ideal
and transfers integrality and the complete-intersection assertion.
\end{proof}

For the quadratic determinant and
$A=k[s,t]/(s,t)^2$, this integral complete intersection has dimension
nine, while its locus centred at the vertex has dimension eight and
is singular. Hence normality cannot be added to the corollary.
Proposition~\ref{im:three-source-obstruction} shows that embedding
dimension three already prevents a uniform integrality theorem.

\section{Finite assignments and all size-four immanants}\label{sec:assignment}

\subsection{A finite assignment criterion for every jet order}
\label{exp:section}

An allocation of jet order $k=nq+r$ using only the levels $q$ and
$q+1$ is determined by a matching and a set of $r$ rows. Exponential
weights will force this form, reducing all coefficient orders to
$n$ finite assignment problems.

Let $n\ge2$ and $\mathcal S\subseteq S_n$. Number rows and columns
by $0,\ldots,n-1$. For a positive integer matrix $A=(A_{ij})$, an
integer $B\ge2$, a permutation $\sigma\in\mathcal S$, and a subset
$E\subseteq\{0,\ldots,n-1\}$, put
\[
 L_A(\sigma,E)
   =B\sum_{i\notin E}A_{i,\sigma(i)}
        +\sum_{i\in E}A_{i,\sigma(i)}.
\]
The set $E$ records the rows placed at the upper level: marking a
row divides its contribution to this cost by $B$.

\begin{theorem}\label{exp:criterion}
Assume that
\begin{equation}\label{exp:balance}
                 \max_{i,j}A_{ij}<B\min_{i,j}A_{ij},
\end{equation}
and that, for each $0\le r<n$, the minimum of $L_A(\sigma,E)$
over $\sigma\in\mathcal S$ and $|E|=r$ is attained at a unique
pair $(\sigma_r,E_r)$. Assume also that the $n$ permutation
matchings $\sigma_0,\ldots,\sigma_{n-1}$ have pairwise disjoint
supports.

Let $k$ be a field and
\[
             f_0(X)=\sum_{\sigma\in\mathcal S}a_\sigma
                               \prod_{i=0}^{n-1}x_{i,\sigma(i)},
       \qquad a_{\sigma_r}\ne0\quad(0\le r<n).
\]
Every remaining coefficient may be arbitrary, including zero.
For every $h\in k[X]$ of total degree less than $n$, every $m\ge0$,
and every $\eta(t)\in k[t]/(t^{m+1})$, the fibre
\[
                     J_m(f_0+h)^{-1}(\eta(t))
\]
is a geometrically integral normal complete intersection of dimension
$(m+1)(n^2-1)$. It is geometrically strongly $F$-regular in positive
characteristic and has geometric rational, Gorenstein canonical
singularities in characteristic zero. In positive characteristic it
is also strongly $F$-regular over every $F$-finite ground field.
Every $J_m(f_0+h)$ is faithfully flat.

For fixed $m$, allow independently all coefficients of $f_0$, all
coefficients of $h$, and all $m+1$ target coefficients to vary over
$\Z$, and invert $\prod_{r=0}^{n-1}a_{\sigma_r}$. The resulting
coefficient-and-target family is faithfully flat and a relative
complete intersection, with the stated geometric fibres. These
assertions persist under arbitrary base change. The same conclusions
hold if the lower-degree perturbation has coefficients in
$k[t]/(t^{m+1})$.
\end{theorem}

\begin{proof}
Fix $m$, put $A_{\max}=\max A_{ij}$, and choose an integer
$C>nA_{\max}B^m$. Set
\begin{equation}\label{exp:weights}
                   w(x_{ij}^{(a)})=C-A_{ij}B^{m-a},
                           \qquad 0\le a\le m,
\end{equation}
and write $F_k=[t^k](f_0+h)(X(t))-\eta_k$.
For a fixed matching $\sigma$, a term with coefficient orders
$\mathbf a=(a_0,\ldots,a_{n-1})$, $\sum_i a_i=k$, has weight
$nC-H_\sigma(\mathbf a)$, where
\[
                  H_\sigma(\mathbf a)
                     =\sum_iA_{i,\sigma(i)}B^{m-a_i}.
\]
If $a_i\ge a_j+2$, moving one unit of order from $i$ to $j$
changes this cost by
\[
 (B-1)B^{m-a_i}
       \bigl(A_{i,\sigma(i)}-A_{j,\sigma(j)}B^{a_i-a_j-1}\bigr)<0,
\]
by \eqref{exp:balance}. Every minimizing allocation therefore uses
two adjacent levels. Writing $k=nq+r$, it has the form
$\mathbf a=q\mathbf1+\mathbf1_E$ with $|E|=r$, and
\[
 H_\sigma(q\mathbf1+\mathbf1_E)
                    =B^{m-q-1}L_A(\sigma,E).
\]
The factor on the right is independent of the assignment.
Thus the finitely many strict minima in the hypothesis give
\begin{equation}\label{exp:leading}
 \inw F_k=a_{\sigma_r}M_k,
 \qquad
 M_k=\prod_{i=0}^{n-1}
          x_{i,\sigma_r(i)}^{(q+\mathbf1_{E_r}(i))}.
\end{equation}
The factor $B^{m-q-1}$ changes with $q$, but the minimizing pair
$(\sigma_r,E_r)$ does not. Figure~\ref{fig:exp-balance} shows how
this single choice yields disjoint variables throughout the jet tower.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\node[text=inkBlue] at (2.55,4.2) {Balancing the coefficient orders};
\foreach \shift in {0,3.15}{
 \draw[mutedGray] ({\shift-.27},1.2)--({\shift+2.02},1.2);
 \foreach \i in {0,1,2,3}{
  \node[text=mutedGray] at ({\shift+.58*\i},.92) {$\i$};
 }
}
\foreach \i/\h in {0/1,1/4,2/2,3/3}{
 \foreach \a in {1,...,\h}{
  \filldraw[fill=paleBlue,draw=white]
   ({.58*\i-.23},{1.2+.45*(\a-1)}) rectangle +(.46,.45);
 }
 \node at ({.58*\i},{1.38+.45*\h}) {$\h$};
}
\filldraw[fill=warmRed!15,draw=warmRed] (.35,2.55) rectangle +(.46,.45);
\foreach \i/\h in {0/2,1/3,2/2,3/3}{
 \foreach \a in {1,...,\h}{
  \ifnum\a=3\def\cc{inkBlue!25}\else\def\cc{paleBlue}\fi
  \filldraw[fill=\cc,draw=white]
   ({3.15+.58*\i-.23},{1.2+.45*(\a-1)}) rectangle +(.46,.45);
 }
 \node at ({3.15+.58*\i},{1.38+.45*\h}) {$\h$};
}
\draw[warmRed] (2.92,1.65) rectangle +(.46,.45);
\draw[->,inkBlue,thick] (2.15,2.1)--(2.76,2.1);
\node[align=center] at (2.55,.17)
 {$k=10=4\cdot2+2$\\[4pt]
  $\mathbf a=(2,3,2,3)=2\mathbf1+\mathbf1_{\{1,3\}}$};
\draw[mutedGray!35] (6.0,-.3)--(6.0,4.35);
\node[text=inkBlue] at (10.3,4.2) {One residual assignment at every level};
\node at (10.3,3.68) {$r=2,\quad E_2=\{1,3\},\quad k=4q+2$};
\foreach \a in {0,1,2,3,4}{
 \node[text=mutedGray] at ({8.02+1.05*\a},3.12) {$a=\a$};
}
\foreach \i in {0,1,2,3}{
 \node[anchor=east,text=mutedGray] at (7.45,{2.55-.61*\i}) {$i=\i$};
 \foreach \a in {0,1,2,3,4}{
  \filldraw[fill=black!4,draw=white]
   ({7.5+1.05*\a},{2.25-.61*\i}) rectangle +(1.02,.59);
 }
 \foreach \q in {0,1,2,3}{
  \pgfmathtruncatemacro{\a}{\q+mod(\i,2)}
  \pgfmathtruncatemacro{\kk}{4*\q+2}
  \filldraw[fill=paleBlue,draw=white]
   ({7.5+1.05*\a},{2.25-.61*\i}) rectangle +(1.02,.59);
  \node[text=inkBlue] at ({8.02+1.05*\a},{2.55-.61*\i}) {$M_{\kk}$};
 }
}
\node[align=center] at (10.2,-.18)
 {$\text{cell }(i,a)=x_{i,\sigma_2(i)}^{(a)}$\\[4pt]
  $q\mapsto q+1:\quad\text{every selected cell shifts one column}$};
\end{tikzpicture}
\caption{Balancing and repetition in the finite assignment criterion.
The left panel moves one unit from a coefficient order exceeding
another by at least two. The exponential cost strictly decreases by
\eqref{exp:balance}, until every order is $q$ or $q+1$.
The right panel follows one assignment, with $n=4$, $m\ge14$ and
$E_2=\{1,3\}$, through four values of $q$. Each $M_{4q+2}$ uses one variable in
each row, and no cell is reused. Different residues use different
matrix entries because their permutation supports are disjoint.
Thus the same finite choices give disjoint leading monomials at
every jet order.}
\label{fig:exp-balance}
\end{figure}
All indices in \eqref{exp:leading} lie between zero and $m$.
The choice of $C$ separates degree $n$ from all smaller degrees:
\[
 \underbrace{nC-nA_{\max}B^m}_{\text{lower bound in degree }n}
       >(n-1)C
       \ge\underbrace{w(\text{any term from }h)}_{\deg h<n}.
\]
Target terms have weight zero. Hence the perturbation and target
leave the initials unchanged. The same estimate permits
$h(t,X)=\sum_{j=0}^m t^jh_j(X)$ with $\deg h_j<n$.

If a coefficient variable occurred in both $M_{nq+r}$ and
$M_{nq'+r'}$, its matrix entry would force $r=r'$ by disjointness
of the matchings. Its coefficient index would then force $q=q'$.
Thus the $M_k$ are squarefree and pairwise relatively prime. Lemma~\ref{bin:filtered} gives a complete intersection
$R=S/(F_0,\ldots,F_m)$, where
$S=k[X^{(0)},\ldots,X^{(m)}]$, and
\[
                         \gr R=S/(M_0,\ldots,M_m).
\]

The last assignment chooses the derivative used for localization.
Let $i_*$ be the unique row outside $E_{n-1}$ and put
$j_*=\sigma_{n-1}(i_*)$. Define
\[
 g=\frac{\partial(f_0+h)}{\partial x_{i_*,j_*}}(X^{(0)}),
 \qquad
 c=\prod_{i\ne i_*}x_{i,\sigma_{n-1}(i)}^{(0)}.
\]
Use $h_0$ here when the perturbation depends on $t$.
Among matchings with $\sigma(i_*)=j_*$, the assignment with every
other row marked has cost
\[
                    BA_{i_*,j_*}+\sum_{i\ne i_*}A_{i,\sigma(i)}.
\]
The first summand is fixed. Uniqueness for $r=n-1$ therefore makes
$\sigma_{n-1}$ the unique minimum for the remaining cofactor.
Terms from the derivative of $h$ have degree at most $n-2$, so
\begin{equation}\label{exp:cofactor}
                         \inw g=a_{\sigma_{n-1}}c.
\end{equation}
Every row of $c$ is marked in $E_{n-1}$, so its variables occur at
level at least one in the monomials $M_k$ belonging to this matching.
Other matchings use different entries. Thus $c$ is disjoint from
every $M_k$.

In the corner variables $x_{i_*,j_*}^{(0)},\ldots,x_{i_*,j_*}^{(m)}$,
the coefficient Jacobian has the triangular minor
\[
 \left(\frac{\partial F_k}{\partial x_{i_*,j_*}^{(a)}}\right)_{0\le k,a\le m}
 =\begin{pmatrix}
 g&0&\cdots&0\\
 *&g&\ddots&\vdots\\
 \vdots&\ddots&\ddots&0\\
 *&\cdots&*&g
 \end{pmatrix}.
\]
Its determinant is $g^{m+1}$, so $R_g$ is smooth, including for a
perturbation nonlinear in the corner variable.
Corollary~\ref{frob:disjoint-initials} now gives every asserted
positive-characteristic fibre property. In particular,
Lemma~\ref{frob:squarefree-trace} constructs
\begin{equation}\label{exp:splitting}
                F_*R\longrightarrow R,
                    \qquad F_*g^{p-1}\longmapsto1.
\end{equation}

In characteristic zero, spread the coefficients and the inverses
of $a_{\sigma_r}$ over a finitely generated $\Z$-domain. The
initial quotient makes every fibre a reduced complete intersection.
If the characteristic-zero geometric fibre had a Jacobian singular
locus of codimension at most one, this dimension would persist on
a nonempty open subset of the model, contradicting normality of its
positive-characteristic geometric fibres. Thus the characteristic-zero
fibre is normal by Serre's criterion. The idempotent argument in
Corollary~\ref{frob:disjoint-initials} makes it connected and hence
integral. Strong $F$-regularity of the reductions gives rational
singularities by \cite[Theorem~4.3]{Smith}; the complete-intersection
property makes them Gorenstein canonical.

For the universal family, use the coefficient ring
\[
 T=\Z[a_\sigma,b_\nu,\eta_0,\ldots,\eta_m]
         \left[\left(\prod_{r=0}^{n-1}a_{\sigma_r}\right)^{-1}\right],
 \qquad \sigma\in\mathcal S,\quad |\nu|<n,
\]
where $h=\sum b_\nu X^\nu$. The initial coefficients are units,
so the normalized equations form a monic Groebner basis with
pairwise coprime leading monomials. The standard monomials form
a free $T$-basis of the quotient, including the monomial one.
The same division and regular-sequence arguments hold after every
base change. This proves faithful flatness and the relative
complete-intersection statement. For a perturbation with coefficients
in $T[t]/(t^{m+1})$, replace $b_\nu$ by independent coefficients
$b_{j,\nu}$; all the estimates remain valid.
\end{proof}

\begin{remark}\label{exp:finite-certificate}
The hypotheses are a finite list of strict integer inequalities,
independent of the jet order. The unique assignment for $r=n-1$
also determines the cofactor in \eqref{exp:cofactor}. For $n=1$,
the analogous assertion is immediate from the invertibility of
the single linear coefficient.
\end{remark}

\begin{corollary}\label{exp:multiaffine}
Let $\mathcal H$ be a family of $n$-element subsets of
$\{1,\ldots,N\}$ and let
\[
                 f_0(x)=\sum_{H\in\mathcal H}a_H\prod_{j\in H}x_j.
\]
Choose positive integers $A_1,\ldots,A_N$ and $B\ge2$ with
$\max A_j<B\min A_j$. For each $0\le r<n$, suppose that
\[
                 B\sum_{j\in H\setminus E}A_j+\sum_{j\in E}A_j,
          \qquad H\in\mathcal H,\quad E\subseteq H,\quad |E|=r,
\]
has a unique minimizing pair $(H_r,E_r)$. If the $H_r$ are
pairwise disjoint and all $a_{H_r}$ are nonzero, every conclusion
of Theorem~\ref{exp:criterion} holds, with fibre dimension
$(m+1)(N-1)$. The same universal coefficient and arbitrary base-change
statements apply.
\end{corollary}

\begin{proof}
Use the weights $w(x_j^{(a)})=C-A_jB^{m-a}$. The balancing,
leading-monomial, and splitting arguments in the theorem use only
squarefreeness and the degree $n$ of each supported monomial.
For the regularizer, differentiate with respect to the unique
variable in $H_{n-1}\setminus E_{n-1}$. The last minimizing pair
forces its unique cofactor term, and all variables in that cofactor
have positive coefficient level in every selected jet monomial.
The rest of the proof is unchanged.
\end{proof}

\subsection{The Klein four construction}
\label{vfour:section}

Number rows and columns by $0,1,2,3$, and write permutations in
one-line notation. The regular Klein four subgroup
\[
                       V=\{0123,2301,1032,3210\}\subset A_4
\]
consists of four disjoint matchings which partition the sixteen
matrix entries. The finite criterion of Theorem~\ref{exp:criterion}
applies to these matchings.

\begin{theorem}\label{vfour:coefficient-family}
Let $k$ be any field and
\[
 f_0(Y)=\sum_{\tau\in A_4}c_\tau\prod_{i=0}^3y_{i,\tau(i)},
                    \qquad c_\tau\ne0\quad(\tau\in V).
\]
The other even-permutation coefficients are arbitrary, including
zero, and all odd-permutation coefficients are zero. For every
$h\in k[Y]$ of total degree less than four, every $m\ge0$, and
every $\eta(t)\in k[t]/(t^{m+1})$, the fibre
$J_m(f_0+h)^{-1}(\eta(t))$ is a geometrically integral normal
complete intersection of dimension $15(m+1)$. It is geometrically
strongly $F$-regular in positive characteristic and has geometric
rational, Gorenstein canonical singularities in characteristic zero.
Over an $F$-finite ground field of positive characteristic it is
strongly $F$-regular.
Every $J_m(f_0+h)$ is faithfully flat.

The universal coefficient-and-target family, with
$\prod_{\tau\in V}c_\tau$ inverted, is faithfully flat and a
relative complete intersection with these geometric fibres,
and these assertions persist under arbitrary base change.
The fibre conclusions also hold for lower-degree perturbations
with coefficients in $k[t]/(t^{m+1})$.
\end{theorem}

\begin{proof}
In Theorem~\ref{exp:criterion}, take $\mathcal S=A_4$, $B=10$, and
\begin{equation}\label{vfour:cost-matrix}
 A=
 \begin{pmatrix}
 140&55&97&41\\
 409&140&269&270\\
 97&98&140&55\\
 269&97&409&140
 \end{pmatrix}.
\end{equation}
The balancing condition holds because
\begin{equation}\label{vfour:balancing}
                    \max A_{ij}=409<410=10\min A_{ij}.
\end{equation}
For fixed $\tau$, the least residual cost
\begin{equation}\label{vfour:residual-cost}
 L_A(\tau,E)=10\sum_{i\notin E}A_{i,\tau(i)}
                           +\sum_{i\in E}A_{i,\tau(i)},
                         \qquad |E|=r,
\end{equation}
is obtained by marking the $r$ largest entries. The complete table
of these minima is
\[
\begin{array}{c|rrrr}
 \tau&r=0&r=1&r=2&r=3\\\hline
 0123&\mathbf{5600}&4340&3080&1820\\
 0231&5610&3189&1929&1056\\
 0312&9170&5489&3059&1799\\
 1032&9280&5599&\mathbf{1918}&1423\\
 1203&5610&3189&1929&1056\\
 1320&7340&4910&2489&1229\\
 2013&7440&3759&2499&1617\\
 2130&5610&3189&1929&1056\\
 2301&5610&\mathbf{3180}&2307&1434\\
 3021&6870&3189&1929&1056\\
 3102&6870&3189&1929&1056\\
 3210&6770&4349&1928&\mathbf{1046}
\end{array}
\]
The minimizing pairs are unique, including their marked sets:
\begin{equation}\label{vfour:leading-pattern}
\begin{array}{c|cccc}
 r&0&1&2&3\\\hline
 \tau_r&0123&2301&1032&3210\\
 \epsilon^{(r)}=\mathbf1_{E_r}&0000&0100&0101&0111.
\end{array}
\end{equation}
Their supports are the four disjoint matchings in $V$.
Theorem~\ref{exp:criterion} proves every assertion.

The leading terms can also be read directly from this certificate.
Write $F_k=[t^k](f_0+h)(Y(t))-\eta_k$. For $k=4q+r$, set
\begin{equation}\label{vfour:weights}
 w(y_{ij}^{(a)})=2000\cdot10^m-A_{ij}10^{m-a},
       \qquad
 M_k=\prod_{i=0}^3y_{i,\tau_r(i)}^{(q+\epsilon_i^{(r)})}.
\end{equation}
Then $\inw F_k=c_{\tau_r}M_k$. The last assignment gives the
regularizing cofactor
\[
 g=\frac{\partial(f_0+h)}{\partial y_{03}}(Y^{(0)}),
 \qquad \inw g=c_{3210}c,
 \qquad c=y_{12}^{(0)}y_{21}^{(0)}y_{30}^{(0)}.
\]
The cofactor variables start at level one in the last assignment,
so $c\prod_{k=0}^mM_k$ is squarefree.
Figure~\ref{vfour:assignment-figure} displays the first two periods.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[text=inkBlue] at (.93,3.65) {Assignments};
\node[text=mutedGray,font=\scriptsize] at (-.58,3.08) {$r\backslash i$};
\foreach \i in {0,1,2,3}{
 \node[text=mutedGray,font=\scriptsize] at ({.62*\i},3.08) {$\i$};
}
\foreach \r in {0,1,2,3}{
 \node[text=mutedGray,font=\scriptsize] at (-.58,{2.5-.62*\r}) {$\r$};
 \foreach \i in {0,1,2,3}{
  \draw[mutedGray!35,line width=.35pt]
    ({.62*\i-.31},{2.5-.62*\r-.31}) rectangle +(.62,.62);
 }
}
\foreach \r/\i/\j/\eps in {
 0/0/0/0,0/1/1/0,0/2/2/0,0/3/3/0,
 1/0/2/0,1/1/3/1,1/2/0/0,1/3/1/0,
 2/0/1/0,2/1/0/1,2/2/3/0,2/3/2/1,
 3/0/3/0,3/1/2/1,3/2/1/1,3/3/0/1}{
 \node at ({.62*\i},{2.5-.62*\r}) {$\j$};
 \ifnum\eps=1
  \draw[inkBlue,line width=.8pt]
    ({.62*\i},{2.5-.62*\r}) circle[radius=.19cm];
 \fi
}

\foreach \a/\shift in {0/3.55,1/6.95,2/10.35}{
 \node[text=inkBlue] at ({\shift+.93},3.65)
      {Level $a=\a$};
 \node[text=mutedGray,font=\scriptsize]
     at ({\shift-.57},3.08) {$i\backslash j$};
 \foreach \j in {0,1,2,3}{
  \node[text=mutedGray,font=\scriptsize]
     at ({\shift+.62*\j},3.08) {$\j$};
 }
 \foreach \i in {0,1,2,3}{
  \node[text=mutedGray,font=\scriptsize]
      at ({\shift-.57},{2.5-.62*\i}) {$\i$};
  \foreach \j in {0,1,2,3}{
   \filldraw[fill=black!4,draw=white,line width=.6pt]
     ({\shift+.62*\j-.31},{2.5-.62*\i-.31}) rectangle +(.62,.62);
  }
 }
}
\foreach \a/\i/\j/\k in {
 0/0/0/0,0/0/1/2,0/0/2/1,0/0/3/3,
 0/1/1/0,
 0/2/0/1,0/2/2/0,0/2/3/2,
 0/3/1/1,0/3/3/0,
 1/0/0/4,1/0/1/6,1/0/2/5,1/0/3/7,
 1/1/0/2,1/1/1/4,1/1/2/3,1/1/3/1,
 1/2/0/5,1/2/1/3,1/2/2/4,1/2/3/6,
 1/3/0/3,1/3/1/5,1/3/2/2,1/3/3/4,
 2/1/0/6,2/1/2/7,2/1/3/5,
 2/2/1/7,
 2/3/0/7,2/3/2/6}{
 \filldraw[fill=paleBlue,draw=white,line width=.6pt]
   ({3.55+3.4*\a+.62*\j-.31},{2.5-.62*\i-.31}) rectangle +(.62,.62);
 \node[text=inkBlue] at ({3.55+3.4*\a+.62*\j},{2.5-.62*\i}) {$M_{\k}$};
}
\foreach \i/\j in {1/2,2/1,3/0}{
 \filldraw[fill=warmRed!17,draw=white,line width=.6pt]
   ({3.55+.62*\j-.31},{2.5-.62*\i-.31}) rectangle +(.62,.62);
 \node[text=warmRed,font=\scriptsize]
   at ({3.55+.62*\j},{2.5-.62*\i}) {$y_{\i\j}^{(0)}$};
}
\draw[inkBlue,line width=.8pt] (-.18,-.18) circle[radius=.14cm];
\node[anchor=west,font=\scriptsize] at (.08,-.18) {circled: level $q+1$};
\node[fill=paleBlue,text=inkBlue,inner sep=3pt] at (3.63,-.18) {$M_k$};
\node[anchor=west,font=\scriptsize] at (4.02,-.18) {variable used by $M_k$};
\node[fill=warmRed!17,text=warmRed,inner sep=3pt,font=\scriptsize]
     at (8.1,-.18) {$y_{ij}^{(0)}$};
\node[anchor=west,font=\scriptsize] at (8.62,-.18) {variable in the cofactor $c$};
\end{tikzpicture}
\caption{The four residual assignments and their first two periods,
$M_0,\ldots,M_7$. In the left panel, row $r$ lists the columns
$\tau_r(i)$, and a circle marks $\epsilon_i^{(r)}=1$.
In the other panels, cell $(i,j)$ at level $a$ denotes the variable
$y_{ij}^{(a)}$; its label identifies the monomial using it.
The thirty-two selected variables are distinct. The red variables
form $c=y_{12}^{(0)}y_{21}^{(0)}y_{30}^{(0)}$ and occur in none of
the $M_k$. Increasing $q$ shifts each assignment up one coefficient
level, so the disjointness continues at every order.}
\label{vfour:assignment-figure}
\end{figure}

\begin{corollary}\label{vfour:immanant}
Over every field, every ordinary target-jet fibre of
$I_{(2,2)}+h$, with $\deg h<4$, has the conclusions of
Theorem~\ref{vfour:coefficient-family}. In particular it is
geometrically strongly $F$-regular in every positive characteristic.
\end{corollary}

\begin{proof}
Let $\rho=(012)$, fixing $3$, and relabel columns by
$y_{ij}=x_{i,\rho(j)}$. The coefficient of the matching $\tau$
becomes $\chi^{(2,2)}(\rho\tau)$. It is zero for odd $\tau$.
Every permutation in $\rho V$ is a three-cycle, so all four selected
coefficients are $-1$. They survive in every characteristic,
and Theorem~\ref{vfour:coefficient-family} applies.
\end{proof}

\begin{corollary}\label{vfour:all-size-four}
For every partition of four and every field, every ordinary
target-jet fibre of the corresponding immanant plus a polynomial
of degree less than four has the conclusions of
Theorem~\ref{vfour:coefficient-family}.
In characteristic zero, for every finite local $k$-algebra $A$
with residue field $k$ and embedding dimension at most two,
every $h\in A[Y]$ of degree less than four, and every $\eta\in A$,
the coefficient equations $I_\lambda(Y)+h(Y)=\eta$ in $A$
define a geometrically integral complete intersection of dimension
$15\ell(A)$.
\end{corollary}

\begin{proof}
The partitions $(4)$ and $(1^4)$ follow from
Theorem~\ref{cyc:criterion}; the standard hooks $(3,1)$ and
$(2,1,1)$ follow from Corollary~\ref{cyc:hooks}. The remaining
partition is Corollary~\ref{vfour:immanant}.
For finite local sources, apply the argument of
Corollary~\ref{cyc:two-sources} to these all-order rationality results.
\end{proof}

\section{Sums with rational singularities at every jet order}
\label{conv:section}

For equal product degrees, one can reuse each block at successive
coefficient levels. The weight below assigns order $k=na+b$ to
block $b$ and level $a$, producing disjoint monomials for every $k$.

\begin{theorem}\label{conv:all-orders}
Let $n\ge2$ and $R\ge n$. Suppose that a polynomial $f$ has a
positive-weight initial form
\[
 g=\sum_{b=1}^{R}c_b\prod_{i=1}^{n}x_{b,i},\qquad c_b\ne0,
\]
where all displayed variables are distinct. For every $m\ge0$ and every
target jet, the fibre of $J_m(f)$ is a geometrically integral complete
intersection which is geometrically strongly $F$-regular in positive
characteristic. In characteristic zero it has rational, Gorenstein
canonical singularities. Each $J_m(f)$ is faithfully flat.
\end{theorem}

\begin{proof}
Rescale one variable in each block to absorb its coefficient. We first
take $R=n$ and the zero target. Number the blocks and their factors by
$b,i\in\{0,\ldots,n-1\}$, and write
\[
 X_{b,i}(t)=\sum_{j=0}^{m}X_{b,i,j}t^j,
 \qquad
 \sum_{b=0}^{n-1}\prod_{i=0}^{n-1}X_{b,i}(t)
   \equiv\sum_{k=0}^{m}G_kt^k\pmod{t^{m+1}}.
\]
Let $S$ be the polynomial ring in these coefficient variables. Put
\[
 \delta_i(b)=
 \begin{cases}1,&i<b,\\0,&i\ge b,\end{cases}
 \qquad
 w(X_{b,i,j})=C-(nj-n\delta_i(b)+b)^2,
\]
where $C$ is large enough to make the finitely many weights positive.
The shift $C$ does not change comparisons within a coefficient equation,
because every monomial has degree $n$.

For a monomial from block $b$ in $G_k$, its factor indices satisfy
$\sum_i j_i=k$. Set $y_i=nj_i-n\delta_i(b)+b$. Since
$\sum_i\delta_i(b)=b$, one has
\[
 \sum_i y_i=nk,\qquad
 \sum_i y_i^2\ge nk^2.
\]
Equality holds exactly when every $y_i=k$. Writing $k=na+b$ with
$0\le b<n$, this forces $j_i=a+\delta_i(b)$. Thus the unique monomial
of greatest weight in $G_k$ is
\begin{equation}\label{conv:leading}
 M_k=\prod_{i=0}^{n-1}X_{b,i,a+\delta_i(b)}
       \qquad(k=na+b),
\end{equation}
and its coefficient is one. Every indicated index lies between zero
and $m$. For fixed $b,i$, different values of $a$ give different
variables; different blocks already have disjoint variables. The
monomials $M_0,\ldots,M_m$ are therefore squarefree and pairwise
relatively prime. Lemma~\ref{bin:filtered} gives
\[
 B=S/(G_0,\ldots,G_m),\qquad
 \gr B=S/(M_0,\ldots,M_m),
\]
both complete intersections. Figure~\ref{fig:residues} shows the
Cauchy comparison and the repetition across coefficient levels.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\node[text=inkBlue] at (6.5,4.3) {Selecting the coefficient of $t^5$ when $n=3$};
\node at (6.5,2.96) {$
\renewcommand{\arraystretch}{1.22}
\begin{array}{c|c|c|c}
 \text{block }b& (j_0,j_1,j_2)&(y_0,y_1,y_2)&\sum_i y_i^2\\\hline
 0&(1,2,2)&(3,6,6)&81\\
 1&(2,1,2)&(4,4,7)&81\\
 2&(2,2,1)&(5,5,5)&\mathbf{75}=3\cdot5^2
\end{array}$};
\node[text=mutedGray] at (6.5,1.62)
 {$y_i=3j_i-3\delta_i(b)+b,\qquad\sum_i y_i=15$};
\draw[mutedGray!35] (-.2,1.13)--(13.2,1.13);
\foreach \b in {0,1,2}{
 \begin{scope}[xshift={4.65*\b cm}]
  \node[text=inkBlue] at (1.32,.64) {block $b=\b$};
  \foreach \j in {0,1,2,3}{
   \node[text=mutedGray] at ({.72*\j+.36},.02) {$\j$};
  }
  \node[anchor=east,text=mutedGray] at (-.14,.02) {$j=$};
  \foreach \i in {0,1,2}{
   \node[anchor=east,text=mutedGray] at (-.14,{-.62*\i-.5}) {$i=\i$};
   \foreach \j in {0,1,2,3}{
    \filldraw[fill=black!4,draw=white]
     ({.72*\j},{-.62*\i-.8}) rectangle +(.7,.6);
   }
  }
  \foreach \a in {0,1,2}{
   \pgfmathtruncatemacro{\kk}{3*\a+\b}
   \foreach \i in {0,1,2}{
    \pgfmathtruncatemacro{\jj}{\a+(\i<\b?1:0)}
    \filldraw[fill=paleBlue,draw=white]
     ({.72*\jj},{-.62*\i-.8}) rectangle +(.7,.6);
    \node[text=inkBlue] at ({.72*\jj+.36},{-.62*\i-.5}) {$M_{\kk}$};
   }
  }
  \ifnum\b=2
   \foreach \i in {0,1}{
    \filldraw[fill=warmRed!15,draw=white]
      (0,{-.62*\i-.8}) rectangle +(.7,.6);
    \node[text=warmRed] at (.36,{-.62*\i-.5}) {$c$};
   }
  \fi
 \end{scope}
}
\node[align=center] at (6.5,-2.68)
 {$M_{3a+b}=\prod_{i=0}^2X_{b,i,a+\delta_i(b)},\qquad
 c=X_{2,0,0}X_{2,1,0}$\\[4pt]
  $a\mapsto a+1\text{ shifts a matching one column; no variable is reused.}$};
\end{tikzpicture}
\caption{The quadratic weight selects a residue block and then repeats
the choice at every coefficient level. Above, the entries for blocks
zero and one are examples of their least possible squared sums at
jet order five; only block two attains the Cauchy bound $75$.
Below are the selected variables for $M_0,\ldots,M_8$ when $m\ge8$.
Cell $(i,j)$ in block $b$ denotes $X_{b,i,j}$. Each monomial uses one
cell in each row of its block, and successive periods shift all three
cells to the right. The two red cells form the cofactor $c$ and are
unused at every order.}
\label{fig:residues}
\end{figure}

The last block also gives the smooth localization required by
Lemma~\ref{frob:squarefree-trace}. Set
\[
 c=\prod_{i=0}^{n-2}X_{n-1,i,0},\qquad
 M=\prod_{k=0}^{m}M_k,\qquad
 \Delta=\prod_{k=0}^{m}G_k.
\]
For block $b=n-1$, every factor $i<n-1$ in
\eqref{conv:leading} has positive coefficient index. Hence no $M_k$
uses a variable dividing $c$. Multiplication by $c$ is injective on the
monomial initial quotient and therefore on $B$. In the truncated
polynomial algebra over $B_c$, the first $n-1$ factors of block $n-1$
are units. The equation determines its final factor by
\[
 X_{n-1,n-1}(t)
 =-\left(\prod_{i=0}^{n-2}X_{n-1,i}(t)\right)^{-1}
       \sum_{b=0}^{n-2}\prod_{i=0}^{n-1}X_{b,i}(t).
\]
Consequently $B_c$ is a polynomial localization. Since $B$ injects into
$B_c$, it is a domain. This argument works after every field extension.

Now work over an algebraically closed field of characteristic $p>0$.
The monomial $cM$ is squarefree and is the unique leading monomial of
$c\Delta$, with coefficient one. It follows that
\begin{equation}\label{conv:fedder}
 (c\Delta)^{p-1}\notin
       (X_{b,i,j}^{\,p}:0\le b,i<n,\ 0\le j\le m).
\end{equation}
Lemma~\ref{frob:squarefree-trace} therefore makes $B$ geometrically
strongly $F$-regular.

When $R>n$, assign weight two to the variables in any $n$ blocks and
weight one to those in the other blocks. The initial coefficient
equations are the model above, with the remaining variables free.
The filtered transfer lemma, Lemma~\ref{frob:transfer}, proves strong
$F$-regularity for all $R\ge n$. Applying the same lemma to the original
positive-weight degeneration includes every smaller-weight term and
every target jet. This proves the geometric assertion in positive
characteristic.

In characteristic zero, spread out the coefficients and invert the
leading coefficients. The preceding proof works in every positive
characteristic of this model. Strong $F$-regular type implies rational
singularities \cite{Smith}; the complete-intersection Gorenstein
property then gives canonical singularities. Finally, all geometric
fibres are nonempty and have their expected dimension, so miracle
flatness proves faithful flatness.
\end{proof}

\begin{proposition}\label{conv:sharp}
For the polynomial $\Phi_{R,n}=\sum_{b=1}^R\prod_{i=1}^n x_{b,i}$,
where $n\ge2$, the condition $R\ge n$ is necessary and sufficient
for all ordinary jet fibres to be geometrically strongly $F$-regular in any fixed
positive characteristic. It is also necessary and sufficient for all
these fibres to have rational singularities in characteristic zero.
\end{proposition}

\begin{proof}
Sufficiency is Theorem~\ref{conv:all-orders}. For necessity, $R=1$
already fails at order zero. Suppose $2\le R<n$, and put $N=Rn$.
The zero-target jet schemes are normal complete intersections by
Theorem~\ref{bin:criterion}. Choose $L$ so that
\begin{equation}\label{eq:sharp-square}
                 nL(nL+1)>NL(L+1),
\end{equation}
which is possible since $N<n^2$, and set $M=nL$.

In positive characteristic, consider order $M-1$ and give a
coefficient variable of jet index $j$ the auxiliary weight
$\max(L-j,0)$. Every monomial of $G_k$ has weight at least $nL-k$.
Thus every monomial of $(\prod_{k=0}^{M-1}G_k)^{p-1}$ has weight
at least $(p-1)M(M+1)/2$. A monomial outside the ideal of $p$th
powers has weight at most $(p-1)NL(L+1)/2$. Inequality
\eqref{eq:sharp-square} and Fedder's criterion give failure of
$F$-purity. This is the degree-dimension obstruction of
Ishii--Sannai--Watanabe \cite[Theorem~3.5]{ISW}, written for the
product model.

In characteristic zero, if $J_{M-1}(V(\Phi_{R,n}))$ had rational
singularities, its $(M-1)$st jet would be integral of dimension
$M^2(N-1)$ by Musta\c{t}\u{a}'s criterion. This iterated jet
parametrizes maps from $A=k[t,s]/(t^M,s^M)$. Restrict every
coordinate to $(t,s)^L$. There are $N(M^2-h_L)$ free coefficients,
where $h_j=j(j+1)/2$ for $j\le M$. Homogeneity makes the coefficient
equations of total degree below $nL=M$ vanish, leaving at most
$M^2-h_M$ equations. This locus has dimension at least
\[
       M^2(N-1)+h_M-Nh_L>M^2(N-1),
\]
by \eqref{eq:sharp-square}, a contradiction.
\end{proof}

\begin{corollary}\label{conv:immanant-sums}
Let $\lambda_1,\ldots,\lambda_q\vdash n$, where
$q\ge\lceil n/2\rceil$, and let the matrices $X^{[1]},\ldots,X^{[q]}$
have independent entries. Every fibre of every ordinary jet map of
\[
 I_{\lambda_1}(X^{[1]})+\cdots+
 I_{\lambda_q}(X^{[q]})
\]
is geometrically strongly $F$-regular in every positive characteristic
and has rational, Gorenstein canonical singularities in characteristic
zero. These maps are faithfully flat. Nonzero scalar multiples of the
summands are allowed.
\end{corollary}

\begin{proof}
For $n=1$ the map is smooth, so assume $n\ge2$.
Theorem~\ref{char:degeneration} gives each summand a two-term initial
form of weight $2n$, with disjoint squarefree monomials and unit
coefficients. Combining these weights gives $2q\ge n$ independent
degree-$n$ products. Apply Theorem~\ref{conv:all-orders}.
\end{proof}

The number $\lceil n/2\rceil$ is a sufficient bound for arbitrary
partitions. The small-size cases with additional supported products are treated in
Corollary~\ref{ex:small}.

\section{Singularities of binomial jet schemes}\label{bin:classification-section}

The binomial model distinguishes normality from stronger singularity
properties at higher jet orders. Its first jets are strongly
$F$-regular, while the cubic second jet has a characteristic-dependent
Frobenius splitting. Put
\[
 X_n=V\left(\prod_{i=1}^n u_i-\prod_{i=1}^n v_i\right)
                 \subset\A^{2n},\qquad n\ge2.
\]

\begin{theorem}\label{bin:classification}
Every $J_m(X_n)$ is geometrically integral, normal and a complete
intersection. For positive jet orders, the following table gives the
rational, log-canonical and Frobenius ranges.
\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
$(n,m)$ & Characteristic zero & Characteristic $p>0$\\
\midrule
$n=2$, $m\ge1$ & Rational and canonical & Strongly $F$-regular\\
$n\ge3$, $m=1$ & Rational and canonical & Strongly $F$-regular\\
$(3,2)$ & Log canonical, not canonical & $F$-pure iff $p\ne3$\\
$n=3$, $m\ge3$ & Not log canonical & Not $F$-pure\\
$n\ge4$, $m\ge2$ & Not log canonical & Not $F$-pure\\
\bottomrule
\end{tabular}
\end{center}
The positive-characteristic assertions are geometric. In the cubic
second-jet case, the scheme is globally Frobenius split over every
field of characteristic different from three, and it fails strong
$F$-regularity at every point of the fibre over the origin of $X_3$,
in every positive characteristic.
\end{theorem}

Normality and integrality are Lemma~\ref{bin:normal}. The first two
rows follow from Theorem~\ref{conv:all-orders} with $R=n=2$ and
Theorem~\ref{frob:window} with $R=2$. We prove the remaining rows
in the following two subsections.

\subsection{Transverse equations and the negative range}

\begin{proof}[Proof of Theorem~\ref{bin:classification} in the negative range]
Work at the generic point of the origin-centred fibre where all first
coefficients are nonzero. The changes
\[
 u_i(t)=(t-r_i)U_i(t),\qquad v_i(t)=(t-s_i)V_i(t),
 \qquad \deg U_i,\deg V_i\le m-1
\]
are etale at $r_i=s_i=0$, since the constant coefficients of the units
$U_i,V_i$ are invertible. After dividing by $\prod U_i(t)$, the jet
equations are the coefficients $H_0,\ldots,H_m$ of
\[
 P(t)-W(t)Q(t),\qquad
 P=\prod_i(t-r_i),\quad Q=\prod_i(t-s_i),\quad
 W=\frac{\prod V_i}{\prod U_i}=\sum_jw_jt^j.
\]
For $m<n$, the transverse variables are the $2n$ roots. With
$\lambda=w_0\ne0$ in the residue field, the lowest ordinary-degree
forms of $H_k$ are
\begin{equation}\label{bin:transverse-initial}
 (-1)^{n-k}\bigl(e_{n-k}(r)-\lambda e_{n-k}(s)\bigr),
                  \qquad 0\le k\le m.
\end{equation}
Here $e_j$ is the elementary symmetric polynomial of degree $j$.
For $m\ge n$, the centre equations are
$w_0=1,w_1=\cdots=w_{m-n}=0$. These $w_j$ are independent local
coordinates, as varying the corresponding coefficients of one unit
factor has an invertible triangular Jacobian. The equations
$H_n,\ldots,H_m$ eliminate them. The remaining initial equations are
\eqref{bin:transverse-initial} with $\lambda=1$, and their linear
equation eliminates one root. Thus the transverse complete intersection
has $2n-1$ variables and equation orders $2,\ldots,n$.

These initial sequences are regular: the polynomial ring in the roots
is free over the ring in their elementary symmetric functions, where
the displayed equations are independent linear equations. In
characteristic zero they are generically smooth, as follows on the
open where both root sets are distinct. Consequently adjunction on
the ordinary blowup gives the log discrepancies
\begin{equation}\label{bin:ordinary-discrepancies}
 2n-\sum_{j=n-m}^{n}j
   =n(1-m)+\frac{m(m+1)}2 \quad(m<n),\qquad
 (2n-1)-\sum_{j=2}^nj=\frac{n(3-n)}2 \quad(m\ge n).
\end{equation}
Both are negative when $n\ge4$ and $m\ge2$. For $m<n$, the first
expression is $3-n$ at $m=2$ and decreases thereafter. These divisors
prove failure of log canonicity. In positive characteristic the same
inequalities give a local Fedder obstruction: if equations
$g_1,\ldots,g_h$ in $v$ transverse variables have orders summing to
more than $v$, every term of $(\prod g_i)^{p-1}$ lies in the ideal
of $p$th powers of the variables. This excludes $F$-purity
\cite{Fedder}.

\emph{Cubic orders at least three.}
After eliminating the linear equation, write
\[
 r=(a+x,a+y,a),\qquad
 s=(a+z,a+w,a+v),\qquad v=x+y-z-w
\]
to first order. The last root differs from this expression by terms
of order at least two. Put
\[
 Q_2=xy-zw-zv-wv,\qquad Q_3=-zwv.
\]
Subtracting $a$ times the quadratic equation from the cubic equation
gives transverse equations
\[
 g_2=Q_2+\text{terms of order at least }3,
 \qquad g_3=Q_3+\text{terms of order at least }4.
\]
The forms $Q_2,Q_3$ do not involve the common translation $a$.
Giving $a$ weight four and $x,y,z,w$ weight five therefore keeps
their weights at ten and fifteen, while lowering the ambient sum to
twenty-four. The error terms have weights at least twelve and
sixteen, respectively, so they do not change these initial forms.
The forms $Q_2,Q_3$
are regular; their zero set in the four difference variables consists
of six distinct two-dimensional permutation graphs. A generic point
of each component is smooth. On the weighted blowup, choose a generic
exceptional point with $a$ and a difference variable nonzero. The
weights occurring there have gcd one, so adjunction gives a divisorial
log discrepancy
\[
                         24-10-15=-1.
\]

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\node[text=inkBlue] at (3.1,4.4) {Separate the common translation};
\node[align=left,anchor=west] at (-.05,3.48)
 {$r=(a+x,a+y,a)$\\[4pt]
  $s=(a+z,a+w,a+v)$\\[4pt]
  $v=x+y-z-w$};
\node[align=left,anchor=west] at (-.05,2.3)
 {$Q_2=xy-zw-zv-wv$\\[4pt]
  $Q_3=-zwv$};
\node[align=center] at (3.05,.92) {$
\renewcommand{\arraystretch}{1.18}
\begin{array}{c|cc}
 &\text{initial weight}&\text{error weight}\\\hline
 g_2&10&\ge3\cdot4=12\\
 g_3&15&\ge4\cdot4=16
\end{array}$};
\draw[mutedGray!35] (6.6,.0)--(6.6,4.55);
\node[text=inkBlue] at (10.6,4.4) {Allowed exponents when $p=3$};
\foreach \i/\name/\ww/\hh in {0/a/4/0,1/x/5/4,2/y/5/2,3/z/5/2,4/w/5/2}{
 \foreach \j in {0,1}{
  \filldraw[fill=black!5,draw=mutedGray!35]
    ({8.0+.98*\i},{1.15+.55*\j}) rectangle +(.66,.55);
 }
 \ifnum\hh>0
  \foreach \j in {1,...,\hh}{
   \ifnum\j>2\def\cc{warmRed!22}\else\def\cc{paleBlue}\fi
   \filldraw[fill=\cc,draw=mutedGray!35]
    ({8.0+.98*\i},{1.15+.55*(\j-1)}) rectangle +(.66,.55);
  }
 \fi
 \node at ({8.33+.98*\i},.85) {$\name$};
 \node[text=mutedGray] at ({8.33+.98*\i},.4) {$\ww$};
}
\node[anchor=east,text=mutedGray] at (7.85,.4) {weight};
\draw[mutedGray,dashed] (7.75,2.25)--(12.95,2.25);
\node[anchor=west,text=mutedGray] at (13.0,2.25) {$p-1=2$};
\node[align=center] at (10.55,3.83)
 {$x^4y^2z^2w^2\text{ has weight }50$};
\node[align=center] at (6.5,-.6)
 {$\underbrace{2(4+5+5+5+5)}_{\text{maximum with every exponent }\le2}=48
   <50=\underbrace{2(10+15)}_{\text{minimum in }(g_2g_3)^2}$\\[6pt]
  $A_E=24-(10+15)=-1,\qquad
    24(p-1)<25(p-1)\quad\text{for every }p.$};
\end{tikzpicture}
\caption{The weight choice for cubic jet orders at least three.
The initial equations depend only on the four differences, so the
common translation $a$ can have weight four while the differences
have weight five. The error terms stay above weights ten and fifteen.
On the right, the monomial $x^4y^2z^2w^2$ occurs with coefficient one
in $(Q_2Q_3)^2$ and exceeds the exponent bound at $x$.
Every monomial of $(g_2g_3)^2$ has weight at least fifty, whereas
the entire exponent box $0\le\alpha_i\le2$ has maximum weight
forty-eight. The last line gives the same obstruction for every
prime and the corresponding negative log discrepancy.}
\label{fig:cubic-weight-obstruction}
\end{figure}

In characteristic $p$, every term of $(g_2g_3)^{p-1}$ has weight at
least $25(p-1)$, while a monomial outside
$(a^p,x^p,y^p,z^p,w^p)$ has weight at most $24(p-1)$.
Fedder's criterion proves failure of $F$-purity in every characteristic.
Figure~\ref{fig:cubic-weight-obstruction} exhibits the exponent
comparison at $p=3$. All these calculations take place in the transverse completion;
completion and the etale changes preserve the asserted local
properties. For Frobenius statements one may first pass to an
algebraic closure, so that the coefficient and residue fields here are
$F$-finite.
\end{proof}

\subsection{The cubic second jet}

\begin{proof}[Proof of Theorem~\ref{bin:classification} for $(n,m)=(3,2)$]
For $j=0,1,2$, let $U_j,V_j$ be the coefficients of the products of
the three truncated $u$-series and $v$-series. Put
$F_j=U_j-V_j$ and $\Delta=F_0F_1F_2$. We first compute
\begin{equation}\label{bin:cubic-coefficient}
 h_p=[(z_1z_2z_3)^{p-1}](e_1(z)e_2(z))^{p-1}
 =\begin{cases}
 1 & p=2,\\
 (-3)^{(p-1)/2} & p\text{ odd},
 \end{cases}
 \qquad\text{in }\F_p.
\end{equation}
For odd $p$, the plane cubic $C=V(e_1e_2)$ is a line and a smooth
conic meeting in $1+\chi_p(-3)$ rational points, where $\chi_p$ is
the quadratic character with $\chi_p(0)=0$. Thus
$\#C(\F_p)=2p+1-\chi_p(-3)$. Summing $(e_1e_2)^{p-1}$ over
$\F_p^3$ leaves only the monomial with three exponents $p-1$:
a zero exponent contributes a factor $p$, and each positive exponent
must be divisible by $p-1$. The affine zero count is $1+(p-1)\#C(\F_p)$, so
\[
 \begin{aligned}
 -h_p
 &=\sum_{z\in\F_p^3}(e_1(z)e_2(z))^{p-1}\\
 &=p^3-1-(p-1)\#C(\F_p)
  =\#C(\F_p)-1\qquad\text{in }\F_p.
 \end{aligned}
\]
Hence $h_p=\chi_p(-3)$, and Euler's criterion gives the stated value.
For $p=2$ the required integral coefficient is three.

In $\Delta^{p-1}$ the monomial
\[
              T_p=U_0^{p-1}\prod_{i=1}^3(v_{i0}v_{i1})^{p-1}
\]
has coefficient $h_p$. Indeed, absence of positive-order $u$ variables
forces selection of $U_0$ from $F_0$ and of the $v$ terms from $F_1,F_2$;
absence of second-order $v$ variables leaves $e_1(z)e_2(z)$ after
putting $z_i=v_{i1}/v_{i0}$. Every exponent in $T_p$ is below $p$.
For $p\ne3$, multiply by its complementary monomial and apply the
polynomial Cartier trace. All terms then have degree $18(p-1)$, so
the output is the nonzero constant $h_p$. The complete-intersection
colon formula gives a global splitting of the quotient. Over an
imperfect field choose a $k$-linear functional $F_*k\to k$ sending
$F_*1$ to $1$ in the trace construction. Thus the splitting works
over every field and after every extension.

For $p=3$, give the six zeroth-order variables weight one and the
others weight zero. Every term of $\Delta^2$ has weight at least
twelve. A term outside the ideal of cubes must use each zeroth-order
variable twice and only the part $U_2'-V_2'$ of $F_2$ containing two
first-order variables in each term. If $(a,b,c)\in\{0,1,2\}^3$
counts $u$-block choices from $F_0^2,F_1^2,(U_2'-V_2')^2$, then
$3a+2b+c=6$. Its only solutions are
$(2,0,0),(1,1,1),(0,2,2)$. In the extreme cases saturation of the
first-order exponents gives the coefficient $h_3=15=0$ modulo three.
In the middle case the expression is a scalar multiple of
$U_0V_0U_1V_1U_2'V_2'$. Saturation of the zeroth-order exponents in
$U_1U_2'$ forces the index in $U_1$ to complement the pair in $U_2'$;
its three choices yield the same monomial with coefficient three.
The $v$ block has the same property. Hence every possible coefficient
vanishes, and $\Delta^2$ belongs to the ideal of cubes. Fedder's
criterion excludes $F$-purity at the origin.

The normal Gorenstein integral model has $F$-pure reductions for every
$p\ne3$. The dense-$F$-pure-type implication of Hara--Watanabe
\cite{HW} therefore proves log canonicity in characteristic zero.
At the generic origin-centred stratum the transverse equation orders
are $(1,2,3)$ in six roots. Eliminating the linear equation gives
orders $(2,3)$ in five variables, with regular generically smooth
initial equations. The ordinary blowup has log discrepancy $5-2-3=0$,
so the scheme is not canonical. In characteristic $p$, choose any
nonzero linear transverse parameter $c$. For every $q=p^e$, the
product $c(g_2g_3)^{q-1}$ has order at least $1+5(q-1)$ and hence
belongs to the ideal of $q$th powers. The strong $F$-regularity
criterion fails for this $c$ at every exponent. The origin-centred
fibre is an affine space and therefore irreducible. Since strong
$F$-regularity localizes, failure at its generic point implies failure
at every point of the fibre.
\end{proof}

\begin{corollary}\label{bin:immanant-characteristic-two}
In characteristic two, the zero fibre of the second ordinary jet map
of $I_{(2,1)}$ is globally Frobenius split but is not strongly
$F$-regular. Its zero fibres at every order $m\ge3$ fail $F$-purity.
All these schemes remain geometrically integral normal complete
intersections.
\end{corollary}

\begin{proof}
The identity
\[
 I_{(2,1)}=2x_{11}x_{22}x_{33}
          -x_{12}x_{23}x_{31}-x_{13}x_{21}x_{32}
\]
reduces to a binomial of two disjoint cubic products in characteristic
two. The three diagonal entries are unused. Its $m$th zero jet fibre
is therefore $J_m(X_3)\times\A^{3(m+1)}$, and the assertions follow
from Theorem~\ref{bin:classification}.
\end{proof}

\addtocontents{toc}{\protect\newpage}
\clearpage
\part{Quantitative invariants and geometry}

\section{Frobenius, Hodge and congruence bounds}
\label{sec:quantitative}

The binomial degeneration gives quantitative bounds for every scalar
fibre. We compute its finite Frobenius splitting numbers and transfer
them by a matrix-rank comparison. Normality of the jet fibres then
gives congruence estimates. For permanents, the multiplicity loci
determine the optimal exponent in those estimates. The last
subsection gives the corresponding bounds for minimal exponents
and Hodge ideals.

\subsection{A single-sum formula for the binomial model}

For an $F$-finite local ring $R$ with perfect residue field, let
$a_q(R)$ be the number of free summands in $F_*^eR$, where
$q=p^e$. Its $F$-signature is
\[
                 s(R)=\lim_{e\to\infty}
                         \frac{a_{p^e}(R)}{p^{e\dim R}}.
\]
Write $B_{r,s}$ for the local ring at the origin of
$U-V=\prod_{i=1}^ru_i-\prod_{j=1}^sv_j$.

\begin{proposition}\label{quant:splitting}
For all $r,s\ge1$ and every $q=p^e$,
\begin{equation}\label{eq:single-splitting}
 a_q(B_{r,s})=
 \sum_{t=1}^q
 \bigl((q-t+1)^r-(q-t)^r\bigr)
 \bigl(t^s-(t-1)^s\bigr).
\end{equation}
Consequently, in every positive characteristic,
\begin{equation}\label{eq:binomial-signature}
                         s(B_{r,s})=\frac{r!s!}{(r+s-1)!}.
\end{equation}
\end{proposition}

\begin{proof}
The hypersurface colon formula identifies $a_q(B_{r,s})$ with
the rank of multiplication by $(U-V)^{q-1}$ on
\[
             T_q=k[u_1,\ldots,u_r,v_1,\ldots,v_s]/(u_i^q,v_j^q).
\]
Indeed, the image has the colength of
$(u_i^q,v_j^q):(U-V)^{q-1}$, which is the splitting number.

Multiplication by $U$ on $k[u]/(u_i^q)$ is nilpotent, with
$j$th-power rank $(q-j)^r$. Its number of Jordan blocks of
length at least $t$ is therefore
\[
                  A_r(t)=(q-t+1)^r-(q-t)^r.
\]
For a pair of blocks of lengths $a,b\le q$, the required rank is
\[
 \operatorname{rank}\bigl((z-w)^{q-1}:
                  k[z,w]/(z^a,w^b)\to k[z,w]/(z^a,w^b)\bigr)
                         =(a+b-q)_+.
\]
In characteristic $p$,
\[
 (z-w)^{q-1}
   =\frac{z^q-w^q}{z-w}
   =\sum_{i=0}^{q-1}z^iw^{q-1-i}.
\]
On the degree-$j$ part of the source, every surviving matrix entry
is therefore $1$. Since $a,b\le q$, the source and target are both
nonzero exactly for $0\le j\le a+b-q-1$, and each of those matrices
has rank one. Summing their ranks gives the formula.

Figure~\ref{fig:finite-splitting} shows the rank calculation for
$q=5$ and $a=b=4$. To sum it over all block pairs, use
\[
 (a+b-q)_+
   =\sum_{t=1}^q{\bf1}_{a\ge t}{\bf1}_{b\ge q-t+1}
\]
turns the sum over pairs of blocks into
$\sum_tA_r(t)A_s(q-t+1)$, proving
\eqref{eq:single-splitting}. After division by $q^{r+s-1}$,
the Riemann-sum limit is
\[
             rs\int_0^1(1-x)^{r-1}x^{s-1}\,dx
                         =\frac{r!s!}{(r+s-1)!}.
\]
This includes $r=1$ or $s=1$, when the ring is regular.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
 \node[anchor=north west,text=inkBlue] at (0,0)
   {\textbf{One pair of Jordan blocks}};
 \node[anchor=north west,align=left] at (0,-.55)
   {$q=5,\ a=b=4,\quad k[z,w]/(z^4,w^4)$\\[3pt]
    $(z-w)^4=z^4+z^3w+z^2w^2+zw^3+w^4$};
 \node[anchor=north west] at (0,-1.68)
   {The degree-$j$ matrices have only $1$'s:};
 \node[anchor=north,align=center] at (1.1,-2.25)
   {$j=0$\\[5pt]$\begin{pmatrix}1\\1\\1\end{pmatrix}$\\[7pt]
    $k\longrightarrow k^3$};
 \node[anchor=north,align=center] at (3.5,-2.25)
   {$j=1$\\[5pt]$\begin{pmatrix}1&1\\1&1\end{pmatrix}$\\[17pt]
    $k^2\longrightarrow k^2$};
 \node[anchor=north,align=center] at (6.1,-2.25)
   {$j=2$\\[5pt]$\begin{pmatrix}1&1&1\end{pmatrix}$\\[27pt]
    $k^3\longrightarrow k$};
 \node[draw=inkBlue,fill=paleBlue,rounded corners=2pt,
       text width=7.1cm,align=center,anchor=north west,inner sep=7pt] at (0,-5.15)
   {$\operatorname{rank}=1+1+1=3=(4+4-5)_+$.\\[4pt]
    In general, the surviving degrees are\\
    $0\le j\le a+b-q-1$.};
 \draw[mutedGray!40] (8.15,.05)--(8.15,-6.85);
 \node[anchor=north west,text=inkBlue] at (8.6,0)
   {\textbf{Summing all block pairs}};
 \node[anchor=north west,align=left] at (8.6,-.55)
   {$r=s=2,\quad q=5$\\[3pt]
    $A_2(t)=(6-t)^2-(5-t)^2$};
 \node[anchor=north west,inner sep=0pt] at (8.6,-1.76) {$
 \begin{array}{c|rr|r}
 t&A_2(t)&A_2(6-t)&\text{product}\\ \hline
 1&9&1&9\\
 2&7&3&21\\
 3&5&5&25\\
 4&3&7&21\\
 5&1&9&9
 \end{array}$};
 \node[anchor=north west,align=left] at (8.6,-4.63)
   {$a_5(B_{2,2})=9+21+25+21+9$\\[4pt]
    $\hphantom{a_5(B_{2,2})}=85$\\[7pt]
    $\displaystyle\frac{a_q(B_{2,2})}{q^3}
        =\frac23+\frac{1}{3q^2}$};
\end{tikzpicture}
\caption{The finite splitting count reduces to ranks on pairs of
nilpotent blocks. On the left, the binomial coefficients become $1$
in characteristic five; truncation leaves one rank-one matrix in each
of three degrees. On the right, $A_2(t)$ counts blocks of length at
least $t$. Pairing this count with $A_2(q-t+1)$ counts each surviving
degree once and gives the single sum in
\eqref{eq:single-splitting}.}
\label{fig:finite-splitting}
\end{figure}

Thus the finite count depends only on $q$ and the product lengths,
with no further dependence on the prime. For example,
\begin{equation}\label{eq:small-splittings}
 a_q(B_{2,2})=\frac{2q^3+q}{3},\qquad
 a_q(B_{3,3})=\frac{3q^5+5q^3+2q}{10}.
\end{equation}
Huang--Meng--Pande--Tarasova computed the equal-product signature
and applied it to determinants \cite{HMPT}.
The calculation above includes unequal lengths and retains the
finite counts needed for the following transfer.

\begin{theorem}\label{quant:transfer}
Suppose $f$ satisfies \eqref{eq:binomial-hypothesis}.
At every geometric closed point $P$ of every scalar fibre $V(f-c)$,
\begin{equation}\label{eq:finite-bound}
 a_q(\calO_{V(f-c),P})\ge q^{N-r-s}
 \sum_{t=1}^q
 \bigl((q-t+1)^r-(q-t)^r\bigr)
 \bigl(t^s-(t-1)^s\bigr).
\end{equation}
In particular,
\[
                  s(\calO_{V(f-c),P})
                            \ge\frac{r!s!}{(r+s-1)!}.
\]
\end{theorem}

\begin{proof}
Translate $P$ to the origin and denote the equation by $h$.
Positivity of the weights preserves its highest-weight form
$\inw h=g$, while $h(0)=0$. If $d$ is the highest weight, form
\[
       h_\tau(z)=\tau^dh(\tau^{-w_1}z_1,\ldots,\tau^{-w_N}z_N).
\]
Multiplication by $h_\tau^{q-1}$ on
$k[\tau,z]/(z_1^q,\ldots,z_N^q)$ is a matrix over $k[\tau]$.
At $\tau=0$ it is multiplication by $g^{q-1}$; for $\tau\ne0$,
diagonal rescaling identifies its rank with that for $h^{q-1}$.
Rank can only fall under specialization. The unused variables
contribute a factor $q^{N-r-s}$, so
Proposition~\ref{quant:splitting} gives \eqref{eq:finite-bound}.
Divide by $q^{N-1}$ and pass to the limit.
\end{proof}

For an immanant, take $r=s=n$ and $N=n^2$ to obtain
\eqref{eq:main-signature} and its finite version.
The positive signature bound also recovers strong $F$-regularity
of every scalar fibre. Section~\ref{sec:frobenius} proves the
additional splitting needed for first jets.

\subsection{Congruence counts and local densities}

Normality of all ordinary jet fibres also gives a uniform estimate
over discrete valuation rings. The estimate below applies to every
partition, using the original all-immanant theorem.

\begin{corollary}\label{arith:counts}
Fix $n\ge2$ and put $d=n^2-1$.
There are constants $C_n,p_n$ with the following property.
Let $K$ be a non-Archimedean local field whose residue characteristic
exceeds $p_n$, with ring of integers $\calO_K$, uniformizer $\pi$
and residue field of order $q$. Define
\[
 N_{\lambda,k}(a)
   =\#\{X\in\operatorname{Mat}_n(\calO_K/\pi^k):I_\lambda(X)=a\}.
\]
For every $\lambda\vdash n$, $k\ge1$ and
$a\in\calO_K/\pi^k$, with residue $\bar a$,
\begin{equation}\label{arith:estimate}
 \left|\frac{N_{\lambda,k}(a)}{q^{kd}}
       -\frac{N_{\lambda,1}(\bar a)}{q^d}\right|
                                     \le C_nq^{-2}.
\end{equation}
The exponent $2$ is optimal for each fixed $n$ when all partitions
are included. The estimate allows mixed and equal characteristic
and arbitrary ramification.

For $\calO_K=\Z_p$, the counts $p^{-kd}N_{\lambda,k}(a)$ are
bounded by a constant depending only on $n$, uniformly in every
prime, partition, level and target.
The pushforward of Haar measure on $\operatorname{Mat}_n(\Z_p)$
under $I_\lambda$ has a continuous density bounded uniformly
in $p$ and $\lambda$.
\end{corollary}

\begin{proof}
The integral morphism $I_\lambda:\A^{n^2}_{\Z}\to\A^1_{\Z}$
is dominant, with smooth geometrically irreducible generic source
and target. Theorem~\ref{main:jets} gives flatness and geometric
normality of every jet fibre. Equivalently, its characteristic-zero
scalar fibres are terminal, so the morphism is $2$-smooth
\cite[Definition~2.7 and Lemma~2.9]{CGH}.
Theorem~4.11 of that paper gives \eqref{arith:estimate}.
Taking maxima over the finitely many partitions of $n$ gives
uniform constants. Since terminal fibres have rational
singularities, \cite[Theorem~A]{CGH} also gives the all-prime
bound and continuous densities for this integral model.

For sharpness take the determinant and target zero.
Put $N=n^2$, let $D_k$ count its zeroes modulo $\pi^k$, and
let $S_n(q)$ count residue matrices of rank at most $n-2$.
A rank-$(n-1)$ residue matrix has $q^{N-1}$ zero lifts modulo
$\pi^2$, because its differential is nonzero.
Every lift of a matrix of rank at most $n-2$ has determinant
divisible by $\pi^2$: a unit rank block reduces the determinant
to that of a Schur-complement block of size at least two, all of
whose entries are divisible by $\pi$. Hence
\[
 \begin{aligned}
 D_2&=(D_1-S_n(q))q^{N-1}+S_n(q)q^N,\\
 \frac{D_2}{q^{2d}}-\frac{D_1}{q^d}
     &=\frac{(q-1)S_n(q)}{q^{N-1}}.
 \end{aligned}
\]
The rank count
\[
 \#\{X\in\operatorname{Mat}_n(\F_q):\operatorname{rank}X=r\}
   =\frac{\prod_{i=0}^{r-1}(q^n-q^i)^2}
           {\prod_{i=0}^{r-1}(q^r-q^i)}
\]
gives $S_n(q)=q^{N-4}(1+O_n(q^{-1}))$.
The difference is therefore $q^{-2}(1+O_n(q^{-1}))$; for
$n=2$ it is exactly $q^{-2}-q^{-3}$.
\end{proof}

\subsection{Multiplicity and minimal log discrepancies}

Bath--Musta\c{t}\u{a}--Walther's discrepancy bound becomes an
equality after comparison with the ambient blowup.
Here $\operatorname{mld}_{\eta_W}$ takes the infimum over
divisors whose centre is the generic point of $W$, and
$\operatorname{mult}_W(f)$ is the order of $f$ in the regular
local ring at that point.

\begin{proposition}[Multiaffine minimal log discrepancies]
\label{ex:multiaffine-mld}
In characteristic zero, let $f\in k[x_1,\ldots,x_N]$ be
multiaffine and geometrically irreducible, and put $X=V(f)$.
For every proper irreducible centre $W\subset X$,
\[
 \operatorname{mld}_{\eta_W}(X)
      =\operatorname{codim}_{\A^N}W-\operatorname{mult}_W(f).
\]
This applies to every scalar immanant fibre.
At the origin of every size-$n$ zero immanant hypersurface,
$n\ge2$, the minimal log discrepancy is exactly $n^2-n$.
\end{proposition}

\begin{proof}
Work geometrically. The hypersurface is normal by
\cite[Theorem~1.1]{BMW}, whose Claim~3.4 and equation~(3) give
\[
 \operatorname{mld}_{\eta_W}(\A^N,X)
    \ge\operatorname{codim}_{\A^N}W-\operatorname{mult}_W(f).
\]
Over a smooth dense open of $W$, the exceptional divisor of the
ambient blowup has log discrepancy equal to the right-hand side.
This gives the reverse inequality. Inversion of adjunction
\cite[Theorem~1.1]{EM} identifies the result with
$\operatorname{mld}_{\eta_W}(X)$.
These calculations are unchanged by extension of the
characteristic-zero ground field.
Scalar immanant fibres are geometrically irreducible by
Theorem~\ref{main:jets}. The zero immanant has multiplicity $n$
at the origin.
\end{proof}

\begin{proposition}[Permanental multiplicity loci]
\label{ex:permanent-multiplicity}
Let $2\le r\le n$. Over every field, the locus where
$\operatorname{per}_n$ has multiplicity at least $r$ has
ambient codimension
\[
 \begin{cases}
 nr,&\operatorname{char}k\ne2,\\
 r^2,&\operatorname{char}k=2.
 \end{cases}
\]
For $r=1$ the codimension is one.
In characteristic zero, if $W\subset P_n=V(\operatorname{per}_n)$
has generic multiplicity $r\ge2$, then
\[
 \operatorname{mld}_{\eta_W}(P_n)
    =\operatorname{codim}_{\A^{n^2}}W-r\ge r(n-1).
\]
The value at the origin is $n^2-n$.
\end{proposition}

\begin{proof}
In $\operatorname{per}_n(A+H)$, the coefficient of an
$H$-monomial supported on distinct rows and columns is the
permanent of the complementary submatrix.
All other coefficients vanish, and every complementary
subpermanent occurs. Consequently
\[
 \operatorname{mult}_A(\operatorname{per}_n)\ge r
 \quad\Longleftrightarrow\quad
 \text{all size-$(n-r+1)$ subpermanents of $A$ vanish}.
\]
Larger subpermanents then vanish by row expansion.

For characteristic different from two, Xie's dimension theorem
\cite[Theorem~1.1]{Xie}, with $h=n-r+1<n$, gives dimension
$n(h-1)=n(n-r)$.
In characteristic two the permanent equals the determinant,
and the rank formula gives dimension $n^2-r^2$.
For $r=1$ the locus is the permanent hypersurface.
Proposition~\ref{ex:multiaffine-mld} gives the discrepancy statements.
\end{proof}

\subsection{The sharp permanent estimate}

For permanents, the multiplicity loci give a larger discrepancy
along the singular locus. Figure~\ref{fig:permanent-sharpness}
shows how the two-zero-row subspace attains the geometric bound and
forces the counting exponent. Applying the counting theorem to a
single universal coefficient family makes the estimate
uniform in every smaller-degree perturbation.

\begin{theorem}\label{up:permanent-esmooth}
Let $n\ge2$, put $N=n^2$, and work in characteristic zero.
For $P_n=V(\operatorname{per}_n)$,
\[
                \operatorname{mld}_{\Sing P_n}(P_n)=2n-2.
\]
Every ordinary jet scheme of $P_n$ has singular locus of
codimension at least $2n-2$, with equality for the first jet scheme.

Let $c=(c_\alpha)_{|\alpha|<n}$ be independent coefficient variables,
and let $L$ be their number. Set
\[
 \begin{aligned}
 h_c(X)&=\sum_{|\alpha|<n}c_\alpha X^\alpha,\\
 \Phi_n:\A^{L+N}&\longrightarrow\A^{L+1},
       &(c,X)&\longmapsto(c,\operatorname{per}_n(X)+h_c(X)).
 \end{aligned}
\]
The morphism $\Phi_n$ is $(2n-2)$-smooth, and this is the largest
integer $E$ for which it is $E$-smooth.
Here $E$-smoothness means that every ordinary jet morphism is flat
and each of its geometric fibres has singular locus of codimension
at least $E$.
\end{theorem}

\begin{proof}
Let $W\subset\Sing P_n$ be irreducible, with generic multiplicity
$r\ge2$. The formulas of Propositions~\ref{ex:multiaffine-mld}
and~\ref{ex:permanent-multiplicity} give
\[
 \operatorname{mld}_{\eta_W}(P_n)
       =\operatorname{codim}_{\A^N}W-r
       \ge r(n-1)\ge2n-2.
\]
The invariant along $\Sing P_n$ is the infimum over these centres.
The subspace $B$ obtained by setting two rows to zero has
codimension $2n$ and generic multiplicity two: expansion along
those rows gives quadratic coefficients that include a nonzero
$(n-2)$-permanent. Thus $B$ attains the bound.

For a normal log canonical hypersurface $X$, the arc
characterization and inversion of adjunction give
\begin{equation}\label{up:jet-mld}
 \operatorname{mld}_{\Sing X}(X)
 =\inf_{m\ge0}\bigl\{(m+1)\dim X
                     -\dim\pi_m^{-1}(\Sing X)\bigr\};
\end{equation}
see \cite[Theorems~2.6 and 3.3, Remark~3.4]{EMY}.
When the jet equations have their expected codimension, their
triangular Jacobian also gives
$\Sing J_m(X)=\pi_m^{-1}(\Sing X)$:
a nonzero derivative at level zero gives a full-rank triangular
minor, while a zero differential makes the first Jacobian row zero.
The permanent jets are integral complete intersections by
Theorem~\ref{main:jets}, so \eqref{up:jet-mld} proves the required
codimension bound. Over $B$, all $N$ first-jet coordinates are
free, and
\[
              \dim\pi_1^{-1}(B)=2N-2n.
\]
Its codimension in $J_1(P_n)$ is $2n-2$, proving equality there.

Now fix a geometric fibre of $J_m(\Phi_n)$.
Its coefficient jet specifies
$h_t(X)\in k[t]/(t^{m+1})[X]$ with $\deg_Xh_t<n$, and its
last target coordinate specifies $\eta(t)$.
Its equations are
\[
 G_j=[t^j]\bigl(\operatorname{per}_n(X(t))+h_t(X(t))-\eta(t)\bigr),
                         \qquad0\le j\le m.
\]
Giving every matrix coefficient ordinary degree one makes the
homogeneous permanent jet equations $F_0,\ldots,F_m$ their
leading forms. These form a regular sequence, so
Lemma~\ref{bin:filtered} identifies the associated graded ring
with the zero permanent jet ring. Every fibre is therefore a
nonempty complete intersection of dimension $(m+1)(N-1)$.
The source and target of $J_m(\Phi_n)$ are smooth, and miracle
flatness gives flatness.

The same triangular Jacobian calculation describes the singular
locus of this fibre by
\[
 G_0=\cdots=G_m=0,\qquad
       \partial_{x_{ij}}(\operatorname{per}_n+h_0)(X^{(0)})=0
                          \quad\text{for every }i,j.
\]
The leading forms of the added derivatives are
$\partial_{x_{ij}}\operatorname{per}_n(X^{(0)})$.
Thus the initial ideal of this singular locus contains the ideal
of $\pi_m^{-1}(\Sing P_n)$. Preservation of dimension under
passage to the associated graded ring gives
\[
 \dim\Sing\bigl(J_m(\Phi_n)^{-1}(\text{target})\bigr)
       \le\dim\pi_m^{-1}(\Sing P_n).
\]
Every fibre consequently has singular codimension at least
$2n-2$. The zero coefficient and target jets at $m=1$ give the
equality already proved, so this value of $E$ is maximal.
\end{proof}

\begin{corollary}\label{up:permanent-counts}
For each $n\ge2$, there are constants $C_n,p_n$ as follows.
Let $K$ be a non-Archimedean local field of residue characteristic
greater than $p_n$, with ring of integers $\calO_K$, uniformizer
$\pi$ and residue field of order $q$. For
$h\in\calO_K[X]$ of total degree less than $n$, define
\[
 N_{h,k}(a)=\#\{X\in\operatorname{Mat}_n(\calO_K/\pi^k):
                         \operatorname{per}_n(X)+h(X)=a\}.
\]
With $d=n^2-1$, one has
\begin{equation}\label{up:permanent-count-bound}
 \left|q^{-kd}N_{h,k}(a)-q^{-d}N_{\bar h,1}(\bar a)\right|
                                  \le C_nq^{-(2n-2)}
\end{equation}
for every level $k\ge1$ and every target $a$.
Both constants depend only on $n$. The estimate is uniform in
all coefficients of $h$ and allows mixed and equal characteristic
and arbitrary ramification.
The exponent $2n-2$ is optimal, already for $h=0$, target zero
and level two over equal-characteristic local fields.
\end{corollary}

\begin{proof}
The integral model of $\Phi_n$ has smooth geometrically irreducible
generic source and target, with relative dimension $d$.
Apply \cite[Theorem~4.11]{CGH} to
Theorem~\ref{up:permanent-esmooth}. Since the coefficients of $h$
are target coordinates of this fixed morphism, the constants
are uniform in those coefficients.

For sharpness put $N=n^2$ and take $K=\F_q((t))$. Let $D_k$ count the zeroes of
the permanent modulo $t^k$, and let $S_n(q)$ count the singular
points of $P_n$ over $\F_q$.
A smooth zero has $q^{N-1}$ zero lifts modulo $t^2$.
At a singular zero, its constant lift has all $q^N$ possible
first-order lifts. Thus
\[
 \begin{aligned}
 D_2&=(D_1-S_n(q))q^{N-1}+S_n(q)q^N,\\
 q^{-2d}D_2-q^{-d}D_1&=\frac{(q-1)S_n(q)}{q^d}.
 \end{aligned}
\]
The two-zero-row subspace gives $S_n(q)\ge q^{N-2n}$, so
\[
       q^{-2d}D_2-q^{-d}D_1
                 \ge(1-q^{-1})q^{-(2n-2)}.
\]
No larger exponent can therefore have a constant independent of $q$.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small]
 \node[anchor=north west,text=inkBlue] at (0,0)
   {\textbf{Two zero rows}};
 \foreach \i in {1,2,3,4} {
  \foreach \j in {1,2,3,4} {
   \pgfmathsetmacro{\xx}{.95*(\j-1)}
   \pgfmathsetmacro{\yy}{-.95-.8*(\i-1)}
   \ifnum\i<3
    \fill[paleBlue] (\xx-.36,\yy-.3) rectangle (\xx+.36,\yy+.3);
    \node[text=inkBlue] at (\xx,\yy) {$0$};
   \else
    \node at (\xx,\yy) {$*$};
   \fi
  }
 }
 \draw[thick] (-.65,-.58)--(-.78,-.58)--(-.78,-3.77)--(-.65,-3.77);
 \draw[thick] (3.50,-.58)--(3.63,-.58)--(3.63,-3.77)--(3.50,-3.77);
 \node[anchor=north west,align=left] at (-.65,-4.2)
   {$B\subset\A^{n^2},\quad\operatorname{codim}B=2n$\\[5pt]
    $\operatorname{per}_n\in I_B^2\setminus I_B^3$ at $\eta_B$\\[5pt]
    $d\operatorname{per}_n|_B=0$};
 \draw[-{Latex},very thick,inkBlue] (4.5,-2.05)--(5.45,-2.05);
 \node[anchor=north west,text=inkBlue] at (5.9,0)
   {\textbf{One locus, two sharp exponents}};
 \node[anchor=north west,align=left] at (5.9,-.65)
   {Blowing up $B$ gives log discrepancy\\[4pt]
    $\hspace{1.1cm}2n-2$.};
 \node[anchor=north west,align=left] at (5.9,-1.85)
   {All first-order coordinates are free above $B$:\\[4pt]
    $\dim\pi_1^{-1}(B)=2n^2-2n$,\\[4pt]
    $\operatorname{codim}_{J_1(P_n)}\pi_1^{-1}(B)=2n-2$.};
 \node[anchor=north west,align=left] at (5.9,-3.6)
   {Over $\F_q$, each point of $B$ has $q^{n^2}$ lifts.\\[4pt]
    A smooth point has $q^{n^2-1}$ zero lifts.\\[4pt]
    The normalized excess is at least\\[5pt]
    $\displaystyle q^{-2d}D_2-q^{-d}D_1
      \ge(1-q^{-1})q^{-(2n-2)}$.};
\end{tikzpicture}
\caption{The same subspace proves sharpness in geometry and arithmetic.
The displayed matrix illustrates $n=4$; the calculation holds for every
$n\ge2$. Expansion in the two zero rows starts in degree two, so the
ambient blowup has log discrepancy $2n-2$. The vanishing differential
also leaves all first-order matrix coefficients free. Over an
equal-characteristic local field, those extra lifts force the exponent
$2n-2$ in the congruence estimate. Here $d=n^2-1$ and $D_k$ counts zeroes
modulo $t^k$.}
\label{fig:permanent-sharpness}
\end{figure}

\begin{corollary}\label{up:permanent-density}
For $n\ge2$ and $q$ of odd characteristic, put
\[
 \begin{aligned}
 V_n(q)&=\#\{A\in\operatorname{Mat}_{n-1,n}(\F_q):
                    \text{all maximal permanents of }A\text{ vanish}\},\\
 \rho_n(q)&=q^{-n(n-1)}V_n(q).
 \end{aligned}
\]
Then
\[
                   q^{-n}\le\rho_n(q)\le(n-1)^nq^{-n}.
\]
For the unperturbed permanent over any local field with residue
field $\F_q$, every unit target modulo $\pi^k$ satisfies
\[
                   q^{-k(n^2-1)}N_{0,k}(a)=1-\rho_n(q).
\]
At residue target zero,
\[
                   q^{-(n^2-1)}N_{0,1}(0)=1+(q-1)\rho_n(q).
\]
Consequently, in sufficiently large residue characteristic,
uniformly over every level and every target with $\bar a=0$,
\[
 q^{-k(n^2-1)}N_{0,k}(a)
       =1+(q-1)\rho_n(q)+O_n(q^{-(2n-2)}).
\]
The discrepancy from the uniform value one has sharp order
$q^{-n}$ on units and $q^{-(n-1)}$ on the zero residue class;
the latter sharpness already holds at level one.
\end{corollary}

\begin{proof}
Fix the first $n-1$ rows $A$ and expand in the last row.
The resulting linear form is nonzero unless every maximal
permanent of $A$ vanishes. A nonzero form has $q^{n-1}$
solutions at each target, while the zero form has $q^n$
solutions at zero and none elsewhere. This gives
\[
 \begin{aligned}
 N_{0,1}(a)&=(q^{n(n-1)}-V_n(q))q^{n-1}
                                      &&(a\ne0),\\
 N_{0,1}(0)&=(q^{n(n-1)}-V_n(q))q^{n-1}+V_n(q)q^n,
 \end{aligned}
\]
and hence the level-one formulas.

The cofactor locus is a complete intersection of codimension $n$
and degree $(n-1)^n$ \cite[Theorem~1.3]{Xie}.
The affine degree bound and the one-zero-row subspace give
\[
                 q^{n(n-2)}\le V_n(q)
                         \le(n-1)^nq^{n(n-2)}.
\]
Every nonzero scalar fibre of the permanent is smooth:
row expansion writes the permanent itself as a linear
combination of its partial derivatives.
Hensel lifting therefore preserves its normalized count at
all levels. The estimate on the zero residue class is
Corollary~\ref{up:permanent-counts}.
\end{proof}

\subsection{Minimal exponents and differential forms}

For a nonzero regular function $h$ on a smooth complex variety,
the minimal exponent $\widetilde\alpha(h)$ is the negative of
the largest root of $b_h(s)/(s+1)$, with value $\infty$ in the
smooth case. It is the minimum of the local minimal exponents.
For a reduced hypersurface $D=V(h)$ we also write
$\widetilde\alpha(D)$.
Its Hodge ideals describe the Hodge filtration by
\[
               F_j\calO(*D)=I_j(D)\otimes\calO((j+1)D),
\]
and \cite[Corollary~6.1]{MP} gives
\[
        I_j(D)=\calO
             \quad\Longleftrightarrow\quad
        \widetilde\alpha(D)\ge j+1.
\]

\begin{theorem}\label{quant:minimal}
If $f$ satisfies \eqref{eq:binomial-hypothesis} over $\C$ with
$r,s\ge2$, every scalar fibre has minimal exponent at least two,
trivial first Hodge ideal and $1$-Du~Bois singularities.
If one of $r,s$ is one, every fibre is smooth.
\end{theorem}

\begin{proof}
A product of at least two distinct variables has minimal exponent
one at the origin. Thom--Sebastiani, in the form that does not
require isolated singularities \cite[Example~6.7]{MP}, gives
\[
                       \widetilde\alpha_0(U-V)=1+1=2.
\]
Translate a point of $V(f-c)$ to the origin and take its
positive-weight homogenization. The origin is a section, the
special equation is $g$, and the nonzero germs along the section
are isomorphic to the translated original germ.
Semicontinuity \cite[Theorem~E(2)]{MP} gives the bound at that
point, and the Hodge-ideal criterion gives $I_1=\calO$.

For a reduced hypersurface, a minimal exponent at least $p+1$
also gives quasi-isomorphisms
\[
              \Omega_D^j\longrightarrow\underline\Omega_D^j,
                          \qquad0\le j\le p,
\]
by \cite[Theorem~1.1]{MOPW}. Here
$\underline\Omega_D^j=\gr_F^j\underline\Omega_D^\bullet[j]$
is the $j$th graded piece of the Du~Bois complex.
This is the property of being $p$-Du~Bois; take $p=1$.

If one product is linear, its variable has the full weight
of $g$ and cannot occur in a lower-weight term. The polynomial
$f$ is therefore linear in that variable with a constant nonzero
coefficient, proving smoothness.
\end{proof}

\begin{corollary}\label{quant:sums}
Let $f_1,\ldots,f_q$ use mutually disjoint variable sets.
Suppose each has a positive-weight initial form consisting of
two disjoint squarefree products of lengths at least two.
Every complex scalar fibre of $f_1+\cdots+f_q$ has minimal
exponent at least $2q$, trivial Hodge ideals $I_j$ for
$0\le j\le2q-1$, and $(2q-1)$-Du~Bois singularities.

Over every field, all ordinary jet fibres are geometrically
normal integral complete intersections.
Through order $2q-1$, they are geometrically strongly $F$-regular
in positive characteristic and have rational, Gorenstein canonical
singularities in characteristic zero.
\end{corollary}

\begin{proof}
At a point of a scalar fibre, subtract each summand's value
from that summand. Thom--Sebastiani adds the local minimal
exponents, so Theorem~\ref{quant:minimal} gives $2q$.
The Hodge and Du~Bois assertions follow from the preceding criteria.

Scale the separate integral weight vectors until their highest
weights agree. The combined initial form has $2q$ disjoint
products, so Theorem~\ref{frob:window} gives the finite jet range.
Giving two of these blocks greater product weight than the others
and refining the initial weight exposes a disjoint binomial.
Theorem~\ref{bin:criterion} then gives normality and integrality
at every order.
\end{proof}

This applies to independent immanants of different sizes.
An independent size-one summand makes the map smooth.
For equal size $n$, Corollary~\ref{conv:immanant-sums} gives
rational singularities and geometric strong $F$-regularity
at every order once $2q\ge n$.

\begin{proof}[Proof of Theorem~\ref{main:singularities}]
Apply Theorem~\ref{bin:criterion} to the integral character
degeneration for terminality.
The two-block case of Theorem~\ref{frob:window} gives the first-jet
Frobenius and rationality assertions, and
Proposition~\ref{frob:iterated} with its filtered transfer gives
the further-jet assertion.
Theorems~\ref{quant:transfer} and~\ref{quant:minimal} give the
quantitative bounds and Hodge consequences.
\end{proof}

\section{The cubic coefficient family and the Segre cubic}
\label{sec:cubic-quotient}

Rearrange the entries of a $3\times3$ matrix as
\[
 Z=(z_{ij})=
 \begin{pmatrix}
 x_{33}&x_{22}&x_{11}\\
 x_{12}&x_{31}&x_{23}\\
 x_{21}&x_{13}&x_{32}
 \end{pmatrix},
 \qquad P_i=\prod_jz_{ij},\qquad Q_j=\prod_iz_{ij}.
\]
The row products are the even permutation monomials, and the
column products are the odd ones. The full class-function family is
\begin{equation}\label{eq:cubic-family}
 f_{a,b,c}=aP_1+c(P_2+P_3)+b(Q_1+Q_2+Q_3),
 \qquad \Delta=ac^2+b^3.
\end{equation}
The coefficient triples $(1,-1,1)$, $(1,1,1)$ and $(2,0,-1)$
give the determinant, permanent and $(2,1)$-immanant.
Multiplying the rows or the columns uses each variable once:
\[
                 P_1P_2P_3=\prod_{i,j}z_{ij}=Q_1Q_2Q_3.
\]
This product map gives the quotient used below.

\subsection{The monomial quotient and its critical locus}

\begin{proposition}[The cubic circuit]\label{cubic:torus}
Let $k$ be any field, let $T=(\mathbb G_m)^9$, and suppose
$(a,b,c)\ne(0,0,0)$. The restriction $f_{a,b,c}|_T$ has a critical
point if and only if $abc\ne0$ and $\Delta=0$. In that case its
critical scheme is isomorphic over $k$ to $(\mathbb G_m)^5$,
and a diagonal rescaling of the matrix entries transforms
$f_{a,b,c}$ into $\det_3$. Every other nonzero member of
\eqref{eq:cubic-family} is Newton nondegenerate: no face polynomial
of its Newton polyhedron has a critical point on $T$.
\end{proposition}

\begin{proof}
The product map is
\[
 \begin{aligned}
 \Phi:(\mathbb G_m)^9&\longrightarrow
 Y^\circ=\{U_1U_2U_3=V_1V_2V_3\}\subset(\mathbb G_m)^6,\\
 Z&\longmapsto(P_1,P_2,P_3,Q_1,Q_2,Q_3).
 \end{aligned}
\]
It has the Laurent monomial section
\[
 (U,V)\longmapsto
 \begin{pmatrix}
 1&1&U_1\\
 1&1&U_2\\
 V_1&V_2&U_3/(V_1V_2)
 \end{pmatrix}.
\]
In its kernel, the upper-left four entries are free and determine
the other five, as shown in Figure~\ref{fig:cubic-products}.
Thus $\ker\Phi\simeq(\mathbb G_m)^4$ and $\Phi$ is a split
smooth quotient over every field. This also proves that the
displayed cubic is the complete toric relation. Moreover,
\[
 f_{a,b,c}=L_{a,b,c}\circ\Phi,\qquad
 L_{a,b,c}=aU_1+c(U_2+U_3)+b(V_1+V_2+V_3).
\]

Put $\alpha=(a,c,c)$. Each $z_{ij}$ occurs in exactly one row
product and one column product, so
\[
       z_{ij}\frac{\partial f_{a,b,c}}{\partial z_{ij}}
                    =\alpha_iP_i+bQ_j.
\]
All nine derivatives vanish precisely when
$\alpha_iP_i=t=-bQ_j$ for every $i,j$.
A zero coefficient would force $t=0$ and then every coefficient
to vanish. Hence a critical point requires $abc\ne0$, and its
image is
\begin{equation}\label{eq:cubic-critical-torus}
 (U_1,U_2,U_3,V_1,V_2,V_3)
 =\left(\frac{t}{a},\frac{t}{c},\frac{t}{c},
              -\frac{t}{b},-\frac{t}{b},-\frac{t}{b}\right),
 \qquad t\in\mathbb G_m.
\end{equation}
Substitution in the toric relation gives $t^3\Delta/(ab^3c^2)=0$.
When $\Delta=0$, these solutions form $\mathbb G_m$, whose
inverse image under the split quotient is $(\mathbb G_m)^5$.
The solution with $t=1$, lifted by the section, gives an
entrywise rescaling
\[
                  f_{a,b,c}\longmapsto
                       P_1+P_2+P_3-Q_1-Q_2-Q_3.
\]

The same derivative calculation applies to
$\sum_i\gamma_iP_i+\sum_j\delta_jQ_j$: its logarithmic derivatives
vanish only when every $\gamma_iP_i$ equals the same $t$ and
every $\delta_jQ_j$ equals $-t$.
If one coefficient is zero, all must be zero.
Every proper face uses fewer than six monomials, so it is
nondegenerate. The whole six-point face is controlled by
\eqref{eq:cubic-critical-torus}.
\end{proof}

The four kernel parameters also recover the divisor-class lattice
of the affine binomial variety. Write
$X^*(K)=\operatorname{Hom}(K,\mathbb G_m)$ for the character lattice
of a split torus. Restricting the nine coordinate characters to
$\ker\Phi$ imposes precisely the row and column relations, so
Proposition~\ref{geom:binomial-classes} gives
\[
 \begin{aligned}
 X^*(\ker\Phi)
   &\simeq\mathbb Z^{\{(i,j):1\le i,j\le3\}}/
       \left\langle\sum_j e_{ij},\ \sum_i e_{ij}\right\rangle\\
   &\simeq\Cl\bigl(V(U_1U_2U_3-V_1V_2V_3)\bigr)
    \simeq\mathbb Z^4.
 \end{aligned}
\]
The middle isomorphism sends the character of $z_{ij}$ to
$[V(U_i,V_j)]$. The parameters $r,s,u,v$ in
Figure~\ref{fig:cubic-products} give a basis of this common lattice.

\begin{figure}[tbp]
\centering
\begin{minipage}[t]{.49\linewidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=1.15cm,y=1.05cm,font=\small,>=Stealth]
 \node[anchor=west,font=\small\bfseries] at (-.15,3.65)
      {(a) Row and column products};
 \fill[paleBlue] (0,2) rectangle (3,3);
 \fill[warmRed!10] (1,0) rectangle (2,3);
 \draw[step=1,mutedGray] (0,0) grid (3,3);
 \draw[inkBlue,line width=1pt] (0,2) rectangle (3,3);
 \draw[warmRed,line width=1pt] (1,0) rectangle (2,3);
 \foreach \xx/\yy/\lab in
   {.5/2.5/x_{33},1.5/2.5/x_{22},2.5/2.5/x_{11},
    .5/1.5/x_{12},1.5/1.5/x_{31},2.5/1.5/x_{23},
    .5/.5/x_{21},1.5/.5/x_{13},2.5/.5/x_{32}}
   \node at (\xx,\yy) {$\lab$};
 \foreach \i/\yy in {1/2.5,2/1.5,3/.5} {
   \draw[->,inkBlue] (3.08,\yy)--(3.45,\yy);
   \node[anchor=west,inkBlue] at (3.5,\yy) {$U_{\i}=P_{\i}$};
 }
 \foreach \j/\xx in {1/.5,2/1.5,3/2.5} {
   \draw[->,warmRed] (\xx,-.08)--(\xx,-.5);
   \node[warmRed,anchor=north,align=center] at (\xx,-.57)
        {$V_{\j}$\\[-1pt]$=Q_{\j}$};
 }
 \node[anchor=north west,align=left,text width=6.7cm]
      at (-.15,-1.70)
      {$x_{22}\,\partial_{x_{22}}f
        =\textcolor{inkBlue}{aU_1}+\textcolor{warmRed}{bV_2}$.
       The highlighted row and column give the entire derivative.};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.48\linewidth}
\vspace{0pt}\centering
\begin{tikzpicture}[font=\small]
 \node[anchor=north west,font=\small\bfseries] at (0,0)
      {(b) Four free coordinates in the kernel};
 \node[anchor=north west,inner sep=0pt] at (0,-.75)
      {$\displaystyle
       \begin{pmatrix}
       \textcolor{inkBlue}{r}&\textcolor{inkBlue}{s}&(rs)^{-1}\\[4pt]
       \textcolor{inkBlue}{u}&\textcolor{inkBlue}{v}&(uv)^{-1}\\[4pt]
       (ru)^{-1}&(sv)^{-1}&rsuv
       \end{pmatrix}$};
 \node[anchor=north west,align=left,text width=6.7cm]
      at (0,-3.0)
      {Every row and every column has product $1$.
       Every kernel point has this form:
       \[
                 \ker\Phi\simeq(\mathbb G_m)^4.
       \]};
 \node[anchor=north west,align=left,text width=6.7cm]
      at (0,-4.80)
      {Multiplying rows or columns gives
       \[
       U_1U_2U_3=\prod_{i,j}z_{ij}=V_1V_2V_3.
       \]};
\end{tikzpicture}
\end{minipage}
\caption{The six cubic monomials become row and column products
after a permutation of the nine variables. Panel~(a) gives the
logarithmic derivative equations. Their common value determines
the critical locus in \eqref{eq:cubic-critical-torus}.
Panel~(b) solves the quotient fibre over $(1,\ldots,1)$;
multiplication by the Laurent section solves every other fibre.
Both calculations hold in every characteristic.}
\label{fig:cubic-products}
\end{figure}

\subsection{Nine-node sections and the determinant locus}

The projective toric image is the \emph{Perazzo cubic fourfold}
\[
 \mathcal P=\{U_1U_2U_3=V_1V_2V_3\}\subset\mathbb P^5.
\]
Its nine-nodal hyperplane sections are classical
\cite[\S2 and Proposition~3.2]{SB9Nodes},
\cite[\S9]{CTZCubics}. After permuting the nine source coordinates,
$\Phi$ is the row-and-column product parametrization of
\cite[Proposition~2.4]{SB9Nodes}. The associated section is
\begin{equation}\label{eq:cubic-projective-quotient}
 \mathcal X_{a,b,c}
 =\mathcal P\cap
 \{aU_1+c(U_2+U_3)+b(V_1+V_2+V_3)=0\}.
\end{equation}
The rational map $[X]\mapsto[P_1:P_2:P_3:Q_1:Q_2:Q_3]$
identifies this threefold with a compactification of the quotient
of the projective matrix-torus locus of $V(f_{a,b,c})$ by the
effective four-dimensional row-and-column scaling torus.

\begin{proposition}[Nine nodes and the Segre cubic]\label{cubic:segre}
Suppose $k$ has characteristic zero and $abc\ne0$.
If $\Delta\ne0$, the quotient model $\mathcal X_{a,b,c}$
is a cubic threefold with exactly nine ordinary double points.
If $\Delta=0$, it has exactly ten ordinary double points and is
$k$-isomorphic to the split Segre cubic
\[
 \left\{\sum_{i=1}^6z_i=\sum_{i=1}^6z_i^3=0\right\}
 \subset\mathbb P^5.
\]
The determinant's projectivized toric quotient is therefore the
classical equal-weight GIT quotient
$(\mathbb P^1)^6/\!/\mathrm{SL}_2$, which contains $M_{0,6}$
as a dense open subset. The permanent's quotient is a
nine-nodal cubic threefold.
\end{proposition}

\begin{proof}
Put $\alpha=(a,c,c)$. The singular locus of $\mathcal P$ consists
of the nine coordinate lines $\ell_{ij}$ supported on $U_i,V_j$.
The hyperplane meets each line at
\[
 N_{ij}=[\,b\,e_{U_i}-\alpha_i e_{V_j}\,],
 \qquad 1\le i,j\le3.
\]
These points are distinct because all coefficients are nonzero.
On the chart $U_i=1$, eliminate $V_j$ by the hyperplane equation.
The quadratic term at $N_{ij}$ is
\[
              U_{i'}U_{i''}
                 +\frac{\alpha_i}{b}V_{j'}V_{j''},
\]
which is nondegenerate. Thus all nine points are nodes.

At a further singular point, the gradient of the toric cubic
must be proportional to the hyperplane's coefficient vector.
Every entry of this gradient is then nonzero, so the point lies
in the projective torus. Proposition~\ref{cubic:torus} gives
no such point for $\Delta\ne0$, and one for $\Delta=0$.

In the latter case set
\[
 p=(aU_1,cU_2,cU_3),\qquad
 q=(-bV_1,-bV_2,-bV_3).
\]
The equations become $\prod p_i=\prod q_i$ and
$s:=\sum p_i=\sum q_i$. On this hyperplane the invertible
linear change
\[
 z_i=s-2p_i,\qquad z_{3+i}=2q_i-s\quad(1\le i\le3)
\]
has inverse $s=z_1+z_2+z_3$, $p_i=(s-z_i)/2$ and
$q_i=(s+z_{3+i})/2$. It satisfies
\[
 \sum_{i=1}^6z_i=0,\qquad
 \sum_{i=1}^6z_i^3=24\left(\prod q_i-\prod p_i\right).
\]
It gives the stated isomorphism over $k$. The additional singular
point is $p_i=q_i=1$. In the chart $q_3=1$, after eliminating
$p_3$, its quadratic term in the increments $A,B,C,D$ of
$p_1,p_2,q_1,q_2$ is
\[
 -A^2-AB-B^2+(A+B)(C+D)-CD.
\]
Its Hessian determinant is one, so the additional point is a node.
The GIT interpretation is classical \cite[\S1]{HMSVPoints}.
Finally, $\Delta=0$ for the determinant and $\Delta=2$ for the
permanent.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{minipage}[t]{.46\linewidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=1.2cm,y=1.02cm,font=\small,>=Stealth]
 \node[anchor=west,font=\small\bfseries,text width=6.1cm] at (-1.8,2.45)
      {(a) The coefficient discriminant, $a=1$};
 \draw[->,mutedGray] (-1.8,0)--(1.45,0) node[right] {$b$};
 \draw[->,mutedGray] (0,-2.0)--(0,2.0) node[above] {$c$};
 \draw[inkBlue,line width=1.2pt,domain=-1.22:1.22,samples=80]
      plot ({-\x*\x},{\x*\x*\x});
 \node[inkBlue,anchor=west] at (-1.7,-1.95) {$b^3+c^2=0$};
 \fill[inkBlue] (-1,1) circle (2.5pt);
 \node[anchor=east,fill=white,inner sep=1.5pt]
      at (-1.05,.94) {$\det_3$};
 \fill[inkBlue] (1,1) circle (2.5pt);
 \node[anchor=west] at (.98,1.23) {$\operatorname{per}_3$};
 \fill[warmRed] (0,0) circle (2.7pt);
 \node[anchor=north west,fill=white,inner sep=1.5pt]
      at (.05,-.18) {$P_1$};
 \node[anchor=north west,align=left,text width=6.1cm]
      at (-1.8,-2.50)
      {Off the curve, $\widetilde\alpha=3$.
       Its smooth points have $\widetilde\alpha=2$;
       the cusp has $\widetilde\alpha=1$.};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.51\linewidth}
\vspace{0pt}\small
\textbf{(b) A coordinate-line node, with its equation}
\[
 \begin{aligned}
 \ell_{11}&:\ [U_1:0:0:V_1:0:0],\\
 N_{11}&=[b:0:0:-a:0:0].
 \end{aligned}
\]
On $U_1=1$, the hyperplane eliminates $V_1$:
\[
 V_1=-\frac ab-\frac cb(U_2+U_3)-V_2-V_3.
\]
The local cubic is
\[
 \begin{aligned}
 U_2U_3-V_1V_2V_3
 &=\underbrace{U_2U_3+\frac abV_2V_3}_{q_2}\\
 &\quad+\left(\frac cb(U_2+U_3)+V_2+V_3\right)V_2V_3.
 \end{aligned}
\]
Thus $\det\operatorname{Hess}(q_2)=(a/b)^2\ne0$.
The same calculation applies to all nine $\ell_{ij}$.

\medskip
For the determinant, the additional torus node is
\[
 (U,V)=(1,1,1;1,1,1).
\]
Its Segre coordinates are
$[z_1:\cdots:z_6]=[1:1:1:-1:-1:-1]$.
\end{minipage}

\medskip
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}lXcc@{}}
\toprule
Coefficient stratum & Representative & $\widetilde\alpha$ over $\C$
 & Quotient nodes\\
\midrule
$\Delta\ne0$ & $\operatorname{per}_3$, $I_{(2,1)}$ & $3$
 & $9$ if $abc\ne0$\\
$\Delta=0,\ abc\ne0$ & $\det_3$ up to diagonal rescaling & $2$ & $10$\\
$[a:b:c]=[0:0:1]$ & $P_2+P_3$ & $2$ & \\
$[a:b:c]=[1:0:0]$ & $P_1$ & $1$ & \\
\bottomrule
\end{tabularx}
\caption{The coefficient strata and the local geometry of the
quotient. Panel~(a) is a real slice of the complex parameter chart.
Panel~(b) explains why full-support sections have nine persistent
nodes: their nondegenerate quadratic terms are already visible
after eliminating one coordinate. On the discriminant there is
one additional torus node, which maps to the displayed node of
the Segre cubic. The node assertions assume characteristic zero.
The two boundary strata in the table separate the reduced-support
members of $\Delta=0$.}
\label{fig:cubic-strata}
\end{figure}

\begin{remark}
Over an algebraically closed field of characteristic zero, choose
$\tau$ with $\tau^3=ac^2/b^3$. Scaling the first coordinate triple
by $(a/\tau,c/\tau,c/\tau)$ and the second by $b$ gives
\[
 W_1W_2W_3=W_4W_5W_6,\qquad
 \tau(W_1+W_2+W_3)+W_4+W_5+W_6=0.
\]
Thus $\Delta\ne0$ is the classical nine-node range
$\tau^3\ne0,-1$, and the determinant occurs at $\tau^3=-1$
\cite[\S9]{CTZCubics}. These models include every geometric
isomorphism class of nine-nodal cubic threefolds. The preceding
coordinate change identifies the discriminant member over the
original field without choosing a cube root.
\end{remark}

\subsection{The minimal exponent in the cubic class family}

For a homogeneous complex polynomial, scalar dilation identifies
the germs along each nonzero scalar orbit. Lower semicontinuity
at the origin therefore makes its local minimal exponent there
the global minimum. We use this observation throughout the
following calculation.

\begin{lemma}\label{quant:balanced-newton}
Let $f\in\C[x_1,\ldots,x_N]$ be homogeneous of degree $d\ge2$
and Newton nondegenerate. If the convex hull of its exponent
vectors contains $(d/N,\ldots,d/N)$, then
\[
                    \widetilde\alpha(f)=\widetilde\alpha_0(f)=N/d.
\]
In particular, a Newton-nondegenerate size-$n$ matching polynomial,
$n\ge2$, has minimal exponent $n$ whenever the convex hull of
its supported permutation matrices contains $J/n$.
\end{lemma}

\begin{proof}
For $D>d$, set $f_D=f+\sum_i\gamma_i x_i^D$ with general nonzero
coefficients $\gamma_i$. A compact face containing no added power
retains a nondegenerate face polynomial of $f$. On a face
containing an added power, the varying monomial never vanishes
on the coordinate torus. The resulting linear system is
base-point-free there, so Bertini and the weighted Euler identity
give nondegeneracy for general coefficients. There are finitely
many faces, and the conditions can be imposed simultaneously.
The resulting Newton polyhedron is convenient, so the germ
of $f_D$ has an isolated singularity.

Its first diagonal intersection is $(d/N,\ldots,d/N)$:
this point remains in the original convex hull, whereas every
exponent in the enlarged support has coordinate sum at least $d$.
The isolated Newton formula \cite[Remark~1.4(iv)]{KLS} and
the continuity estimate \cite[Proposition~6.6(2)]{MP} give
\[
 \widetilde\alpha_0(f_D)=N/d,\qquad
 \bigl|\widetilde\alpha_0(f)-\widetilde\alpha_0(f_D)\bigr|
       \le N/D.
\]
Letting $D$ tend to infinity proves the assertion.
\end{proof}

\begin{proposition}\label{quant:cubic-class}
Let $(a,b,c)\in\C^3\setminus\{0\}$. The local minimal exponent
at the origin equals the global minimal exponent, and
\[
 \widetilde\alpha(f_{a,b,c})=
 \begin{cases}
 3,&\Delta\ne0,\\
 2,&\Delta=0\text{ and }(b,c)\ne(0,0),\\
 1,&b=c=0.
 \end{cases}
\]
In particular,
$\widetilde\alpha(\operatorname{per}_3)=3$ and
$\widetilde\alpha(\det_3)=2$.
If $(b,c)\ne(0,0)$, the hypersurface is irreducible.
Every scalar fibre of $f_{a,b,c}+h$, with $\deg h<3$, has
minimal exponent at least the value displayed above.
When $\Delta\ne0$, each such fibre has trivial Hodge ideals
$I_0,I_1,I_2$ and $2$-Du~Bois singularities.
\end{proposition}

\begin{proof}
When $\Delta\ne0$, Proposition~\ref{cubic:torus} gives Newton
nondegeneracy. Either $b\ne0$ or $ac\ne0$, so the support contains
all three $Q_j$ or all three $P_i$. The corresponding products
have disjoint supports covering the nine variables, and their
exponent vectors average to $(1/3,\ldots,1/3)$.
Lemma~\ref{quant:balanced-newton} gives minimal exponent three.

Suppose $\Delta=0$ and $abc\ne0$.
Proposition~\ref{cubic:torus} identifies the polynomial with a
diagonal rescaling of $\det_3$, whose minimal exponent is at
least two by Theorem~\ref{quant:minimal}. Near a rank-one matrix,
the Schur-complement equation is a $2\times2$ determinant
times a unit, with five additional smooth coordinates.
This transverse quadratic singularity has minimal exponent two,
which gives the reverse bound. If $\Delta=0$ and $b=0$, the
remaining cases are
\[
 a=0,\ c\ne0:\quad c(P_2+P_3),\qquad
 c=0,\ a\ne0:\quad aP_1.
\]
A product of distinct variables has minimal exponent one;
Thom--Sebastiani therefore gives two in the first case and one
in the second.

For irreducibility, choose two nonzero odd products when $b\ne0$,
or $P_2,P_3$ when $c\ne0$. Each pair forms a spanning alternating
cycle, so the binomial criterion applies.

Finally, write $h=h_0+h_1+h_2$ in homogeneous parts. At a point
$z$ of the fibre with value $v$, consider
\[
 F_t(X)=f_{a,b,c}(X)+t h_2(X)+t^2h_1(X)+t^3(h_0-v),
 \qquad X=tz.
\]
For $t\ne0$, the germ along this section is isomorphic to that
of $f_{a,b,c}+h-v$ at $z$; at $t=0$ it is the homogeneous
germ at the origin. Semicontinuity \cite[Theorem~E(2)]{MP}
proves the lower bound. The Hodge and Du~Bois criteria are
those used in Theorem~\ref{quant:minimal}.
\end{proof}

\begin{remark}\label{quant:immanant-barycentre}
Every characteristic-zero immanant satisfies the convex-hull
hypothesis in Lemma~\ref{quant:balanced-newton}.
Its principal-hook conjugacy class is supported by
\eqref{char:principal} and has zero or one fixed point,
because the principal hook lengths are distinct.
With one fixed point, the average permutation matrix is $J/n$.
With no fixed points, the average is $(J-I)/(n-1)$; the identity
is also supported, and
\[
       \frac{n-1}{n}\frac{J-I}{n-1}+\frac1n I=\frac Jn.
\]
Thus Newton nondegeneracy would give minimal exponent $n$
for every such immanant with $n\ge2$. For determinants of size
at least three, this additional hypothesis fails at the
all-ones matrix.
\end{remark}

\section{Permanent cofactors and the Hessian K3 surface}
\label{sec:permanent-four}

\subsection{The fourth permanent and its cofactor ideal}

Write the rows of a $4\times4$ matrix as $a,b,c,d$, regarded as
row vectors. Let $C_i$ be the maximal permanent obtained by
deleting column $i$ from the matrix with rows $a,b,c$, and put
$I=(C_1,C_2,C_3,C_4)$. Expansion in the last row gives
\[
 \begin{aligned}
 C:\A^{12}&\longrightarrow\A^4,
       &(a,b,c)&\longmapsto(C_1,C_2,C_3,C_4),\\
 \operatorname{per}_4(a,b,c,d)&=\sum_{i=1}^4d_iC_i.
 \end{aligned}
\]
Over $\C$, Musta\c{t}\u{a}'s ideal-to-function identity
\cite[Theorem~1.1 and Corollary~1.2]{MustataIdeals} therefore gives
\begin{equation}\label{eq:per4-cayley}
 \widetilde b_{\operatorname{per}_4}(s)=b_I(s),
 \qquad
 \widetilde\alpha(\operatorname{per}_4)=\operatorname{lct}(I),
\end{equation}
where $b_I$ is the Bernstein--Sato polynomial of the ideal.
The Frobenius splitting coefficient of $I$ will reduce to one
coefficient of a quartic in four variables.

The expansion in the last two rows is governed by the symmetric
matrix
\[
 B(a,b)_{ii}=0,\qquad
 B(a,b)_{ij}=a_kb_\ell+a_\ell b_k
 \quad(\{i,j,k,\ell\}=\{1,2,3,4\}).
\]
It gives
\begin{equation}\label{eq:per4-cofactor-matrix}
       (C_1,C_2,C_3,C_4)^{\mathsf t}=B(a,b)c^{\mathsf t},
       \qquad
       \operatorname{per}_4=cB(a,b)d^{\mathsf t}.
\end{equation}
Let $e_j$ be the elementary symmetric polynomial in four variables,
and set $Q=e_1e_3-4e_4$. Normalizing the first row identifies the
matrix with the Hessian of Cayley's cubic:
\begin{equation}\label{eq:per4-hessian}
 \begin{gathered}
 B(\mathbf1,z)=\operatorname{Hess}(e_3),\qquad
 \operatorname{Hess}(e_3)_{ii}=0,\qquad
 \operatorname{Hess}(e_3)_{ij}=\sum_{k\notin\{i,j\}}z_k,\\
                    \det B(\mathbf1,z)=-4Q(z).
 \end{gathered}
\end{equation}
The mixed-row matrix and determinant identity also appear in
\cite[Lemma~2.2]{SheshadriPermanent4}. The quartic
$Y=V(Q)\subset\mathbb P^3$ is the Hessian surface of Cayley's
cubic $V(e_3)$. Proposition~\ref{per4:k3} identifies its minimal resolution and
its arithmetic.

For a monomial $M$, write $[M]F$ for its coefficient in $F$.
For an odd prime $p$, put
\begin{equation}\label{eq:per4-hasse}
                  h_p=[(z_1z_2z_3z_4)^{p-1}]Q^{p-1}
                         \quad\text{in }\mathbb F_p.
\end{equation}

\begin{lemma}\label{per4:fedder}
For every odd prime $p$, with $r=p-1$, one has
\[
 \left[\prod_{i=1}^4(a_ib_ic_i)^r\right]
                   (C_1C_2C_3C_4)^r=h_p.
\]
Consequently the maximal-permanental complete intersection
$\mathbb F_p[a,b,c]/I$ is $F$-pure if and only if $h_p\ne0$.
\end{lemma}

\begin{proof}
For an $s\times s$ matrix $M$ over an $\mathbb F_p$-algebra,
\begin{equation}\label{eq:top-substitution}
       [x_1^r\cdots x_s^r]\prod_{i=1}^s(Mx)_i^r=(\det M)^r.
\end{equation}
The substitution acts on the one-dimensional top degree of
$\mathbb F_p[x_1,\ldots,x_s]/(x_1^p,\ldots,x_s^p)$.
Diagonal matrices, permutations and elementary shears act there
by $(\det M)^{p-1}$. Apply this to the universal matrix over its fraction field.
The resulting polynomial identity then holds for every matrix.

First extract the coefficient in $c$ using
\eqref{eq:per4-cofactor-matrix} and \eqref{eq:top-substitution}.
On the Laurent chart $a_1a_2a_3a_4\ne0$, put
$U=\prod_i a_i$, $D_a=\operatorname{diag}(a_i)$ and $z_i=b_i/a_i$.
Factoring the columns gives
\[
 B(a,b)=UD_a^{-1}B(\mathbf1,z)D_a^{-1},
 \qquad
 \det B(a,b)=-4U^2Q(z).
\]
A term of $U^{2r}Q(b/a)^r$ with $b$-exponent vector $\nu$
has $a$-exponent vector $2r\mathbf1-\nu$. Thus
\[
 \begin{aligned}
 \left[\prod_i(a_ib_ic_i)^r\right](C_1C_2C_3C_4)^r
   &=\left[\prod_i(a_ib_i)^r\right](\det B)^r\\
   &=(-4)^r[(z_1z_2z_3z_4)^r]Q^r
    =h_p,
 \end{aligned}
\]
since $(-4)^{p-1}=1$ in $\mathbb F_p$.

The cofactors form a regular sequence in odd characteristic
\cite[Theorem~1.3]{Xie}. Their product has degree twelve in
twelve variables, so its $(p-1)$st power has only one possible
surviving monomial modulo $(a_i^p,b_i^p,c_i^p)$:
$\prod_i(a_ib_ic_i)^{p-1}$.
A nonzero coefficient gives a global trace splitting; if it
vanishes, Fedder's criterion \cite{Fedder} fails at the origin.
\end{proof}

\begin{figure}[tbp]
\centering
\begin{minipage}[t]{.46\linewidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=.82cm,y=.76cm,font=\small]
 \node[anchor=west,font=\small\bfseries] at (-.55,4.65)
      {(a) The coefficient of $c_1d_2$};
 \fill[paleBlue] (2,2) rectangle (4,4);
 \draw[step=1,mutedGray!60] (0,0) grid (4,4);
 \draw[inkBlue,line width=.9pt] (2,2) rectangle (4,4);
 \draw[inkBlue,line width=1pt] (2.5,3.5)--(3.5,2.5);
 \draw[warmRed,line width=1pt] (3.5,3.5)--(2.5,2.5);
 \foreach \j in {1,2,3,4} {
   \node[fill=white,inner sep=1pt] at ({\j-.5},3.5) {$a_{\j}$};
   \node[fill=white,inner sep=1pt] at ({\j-.5},2.5) {$b_{\j}$};
   \node[mutedGray] at ({\j-.5},1.5) {$c_{\j}$};
   \node[mutedGray] at ({\j-.5},.5) {$d_{\j}$};
 }
 \node[draw=inkBlue,fill=paleBlue,circle,inner sep=2pt]
        at (.5,1.5) {$c_1$};
 \node[draw=warmRed,fill=white,circle,inner sep=2pt]
        at (1.5,.5) {$d_2$};
 \node[anchor=north west,align=left,text width=6.4cm]
      at (-.55,-.45)
      {$[c_1d_2]\operatorname{per}_4=B_{12}$
       \[
       =\textcolor{inkBlue}{a_3b_4}
          +\textcolor{warmRed}{a_4b_3}.
       \]
       The two remaining rows use the two complementary columns.};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.51\linewidth}
\vspace{0pt}\small
\textbf{(b) Normalizing those columns gives a Hessian}
\[
 H_4=
 \begin{pmatrix}
 0&z_3+z_4&z_2+z_4&z_2+z_3\\
 z_3+z_4&0&z_1+z_4&z_1+z_3\\
 z_2+z_4&z_1+z_4&0&z_1+z_2\\
 z_2+z_3&z_1+z_3&z_1+z_2&0
 \end{pmatrix}.
\]
For $z_i=b_i/a_i$, $U=\prod_i a_i$ and
$D_a=\operatorname{diag}(a_i)$,
\[
 \begin{aligned}
 B&=UD_a^{-1}H_4D_a^{-1},\\
 \det B&=\frac{U^4}{(\prod_i a_i)^2}\det H_4
          =-4U^2Q.
 \end{aligned}
\]
Here $H_4=\operatorname{Hess}(e_3)$ and
$Q=e_1e_3-4e_4$.
For example, $B_{12}=a_3a_4(z_3+z_4)$.
\end{minipage}

\medskip
\begin{minipage}[t]{.38\linewidth}
\vspace{0pt}\centering
\begin{tikzpicture}[x=1.15cm,y=1.05cm,font=\small,>=Stealth]
 \node[anchor=west,font=\small\bfseries,text width=5.2cm] at (-.3,3.35)
      {(c) The exponent forced in each column};
 \draw[->,mutedGray] (0,0)--(2.45,0)
      node[right] {$\nu_i$};
 \draw[->,mutedGray] (0,0)--(0,2.4);
 \node[anchor=south west] at (0,2.45) {$2r-\nu_i$};
 \draw[inkBlue,line width=1.1pt] (0,2)--(2,0);
 \draw[warmRed,dashed] (0,1)--(1,1)--(1,0);
 \fill[warmRed] (1,1) circle (2.4pt);
 \node[anchor=south west] at (1.06,1.05) {$(r,r)$};
 \node[anchor=east] at (-.05,1) {$r$};
 \node[anchor=east] at (-.05,2) {$2r$};
 \node[anchor=north] at (1,-.05) {$r$};
 \node[anchor=north] at (2,-.05) {$2r$};
 \node[anchor=north west,align=left,text width=5.2cm]
      at (-.3,-.55)
      {$U^{2r}z^\nu$ becomes
       $a^{\,2r\mathbf1-\nu}b^\nu$.
       The target $a_i^rb_i^r$ forces $\nu_i=r$.};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{.59\linewidth}
\vspace{0pt}\small
\textbf{(d) The same exponent survives in Cech cohomology}

Put $Z=z_1z_2z_3z_4$ and
$\eta=[Z^{-1}]\in H^3(\mathbb P^3,\mathcal O(-4))$.
Then
\[
 F(\eta)=\left[\frac{Q^{p-1}}{Z^p}\right].
\]
A numerator monomial $z^\nu$ survives only if
\[
      \nu_i-p<0\ \text{for every }i,\qquad
      \sum_i\nu_i=4(p-1).
\]
Thus every $\nu_i=p-1$, giving
\[
 \boxed{\ F(\eta)=h_p\eta,\qquad
 h_p=[Z^{p-1}]Q^{p-1}\ }.
\]
The cofactor trace and the quartic Frobenius select the same
balanced monomial.
\end{minipage}
\caption{A worked reduction from the permanent to the quartic
coefficient. The complementary $2\times2$ permanent in panel~(a)
becomes one entry of the Hessian matrix in panel~(b).
The substitution identity \eqref{eq:top-substitution} first
extracts the four $c$-variables; panel~(c) then extracts the
$a,b$-variables. Panel~(d) identifies the resulting coefficient
with Frobenius on $H^2(Y,\mathcal O_Y)$ through the quartic exact
sequence. Here $r=p-1$ and $p$ is odd.}
\label{fig:permanent-four-hessian}
\end{figure}

\subsection{The arithmetic criterion}

\begin{remark}[Domb numbers and the Frobenius coefficient]
\label{per4:domb}
The same coefficient has an independent arithmetic evaluation.
The $k$th Domb number is
\[
 \mathcal D_k
 =\sum_{j=0}^k\binom{k}{j}^2\binom{2j}{j}\binom{2k-2j}{k-j}
 =\sum_{m_1+\cdots+m_4=k}
                  \binom{k}{m_1,m_2,m_3,m_4}^{\!2}.
\]
Grouping $m_1+m_2=j$ and applying Vandermonde's identity to each
pair proves the second expression. On the coordinate torus,
\[
 \frac{Q}{z_1z_2z_3z_4}
   =\left(\sum_i z_i\right)\left(\sum_i z_i^{-1}\right)-4
   =\sum_{i\ne j}z_i/z_j.
\]
The constant term of
$((\sum z_i)(\sum z_i^{-1}))^k$ is $\mathcal D_k$, hence
\[
 [(z_1z_2z_3z_4)^r]Q^r
       =\sum_{k=0}^r\binom rk(-4)^{r-k}\mathcal D_k
       \qquad(r\ge0).
\]
Setting $r=p-1$ and reducing modulo an odd prime gives
\[
                         h_p=\sum_{k=0}^{p-1}\mathcal D_k/4^k.
\]
Sun's congruence \cite[Theorem~5.1]{SunDomb} evaluates this sum:
\[
 h_p=
 \begin{cases}
 4u^2\pmod p,&p=u^2+3v^2\equiv1\pmod3,\\
 0\pmod p,&p\equiv2\pmod3,
 \end{cases}
 \qquad(p>3).
\]
The first value is nonzero. Sun proves the congruence modulo $p^2$,
and Mao--Liu
sharpen it modulo $p^3$ \cite[Theorem~1.1]{MaoLiuDomb};
only the reduction modulo $p$ is needed here.
\end{remark}

The following criterion is the statement of Chau's
Conjecture~4.5 \cite{Chau}. The introduction records the unresolved
overlap with the two further Xie preprints cited by \cite{Xie}.

\begin{proposition}\label{per4:arithmetic}
Let $k$ be any field of odd characteristic $p$, and let $I$ be
the ideal of maximal permanents of a generic $3\times4$ matrix.
Then
\[
             k[a,b,c]/I\text{ is }F\text{-pure}
                   \quad\Longleftrightarrow\quad p\equiv1\pmod3.
\]
\end{proposition}

\begin{proof}
For $p>3$, Remark~\ref{per4:domb} gives $h_p\ne0$
exactly when $p\equiv1\pmod3$.
For $p=3$, write $Z=z_1z_2z_3z_4$ and
\[
       Q=\sum_{i\ne j}m_{ij},\qquad
       m_{ij}=z_i^2\prod_{\ell\notin\{i,j\}}z_\ell.
\]
The only pairs with product $Z^2$ are $m_{ij},m_{ji}$.
There are twelve ordered pairs, so $[Z^2]Q^2=12$ and $h_3=0$.
Lemma~\ref{per4:fedder} proves the criterion over $\mathbb F_p$.
The same nonzero trace coefficient gives a splitting after
every field extension; conversely $F$-purity descends through
a faithfully flat field extension. This proves the assertion
over every field of odd characteristic.
\end{proof}

\subsection{The minimal exponent and a repeated Bernstein--Sato root}

\begin{theorem}\label{per4:exponent}
Over $\C$, the fourth permanent has global and origin minimal
exponent four:
\[
       \widetilde\alpha(\operatorname{per}_4)
            =\widetilde\alpha_0(\operatorname{per}_4)=4.
\]
For every polynomial $h$ of degree less than four, every scalar
fibre of $\operatorname{per}_4+h$ has minimal exponent at least
four. Its Hodge ideals $I_0,I_1,I_2,I_3$ are trivial, and it has
$3$-Du~Bois singularities.
\end{theorem}

\begin{proof}
By \eqref{eq:per4-cayley}, it suffices to show
$\operatorname{lct}(I)=4$. Homogeneity and semicontinuity put
the global minimum of this threshold at the origin.
The origin blowup in $\A^{12}$ gives
$\operatorname{lct}_0(I)\le12/3=4$.

For every prime $p\equiv1\pmod3$,
Lemma~\ref{per4:fedder} and Proposition~\ref{per4:arithmetic} give
\[
 I_p^{4(p-1)}\not\subset\mathfrak m^{[p]},
 \qquad \operatorname{fpt}_0(I_p)\ge4(1-1/p).
\]
The threshold bound is \cite[Lemma~1.1]{MTW}.
The comparison theorem \cite[Theorem~3.3]{MTW} gives
$\operatorname{fpt}_0(I_p)\le\operatorname{lct}_0(I)$ for all
sufficiently large $p$. There are infinitely many primes
$p\equiv1\pmod3$, so these inequalities force
$\operatorname{lct}_0(I)\ge4$.

The scaling family and semicontinuity used in
Proposition~\ref{quant:cubic-class} give the same lower bound
for every scalar fibre after a smaller-degree perturbation.
The Hodge and Du~Bois conclusions follow from the criteria
in Theorem~\ref{quant:minimal}.
\end{proof}

\begin{corollary}\label{per4:repeated-root}
The reduced Bernstein--Sato polynomials satisfy
\[
       (s+3)^2\mid\widetilde b_{\operatorname{per}_3}(s),
       \qquad
       (s+4)^2\mid\widetilde b_{\operatorname{per}_4}(s),
\]
both globally and locally at the origin.
More generally, for $n\ge3$, the equality
$\widetilde\alpha(\operatorname{per}_n)=n$ implies
$(s+n)^2\mid\widetilde b_{\operatorname{per}_n}(s)$.
\end{corollary}

\begin{proof}
Let $W_n$ be the scheme of maximal permanents of an
$(n-1)\times n$ matrix. It is a reduced complete intersection
of codimension $n$ by \cite[Theorem~1.3]{Xie}, so
$\dim W_n=n(n-2)$. Setting any one row to zero gives a linear
subspace of this same dimension, hence an irreducible component.
For $n\ge3$, distinct such components meet at the origin.
Thus $W_n$ is not normal there and cannot have rational
singularities.

For a reduced complete intersection of codimension $n$,
Musta\c{t}\u{a}'s criterion \cite[Corollary~1.3]{MustataIdeals}
characterizes rational singularities by minimal exponent $n$
of its Cayley function and simplicity of the root $-n$.
The Cayley function here is $\operatorname{per}_n$.
If its minimal exponent is $n$, the failure of rationality
therefore forces this root to have multiplicity at least two.
The values for $n=3,4$ were proved in
Proposition~\ref{quant:cubic-class} and
Theorem~\ref{per4:exponent}.

For a homogeneous polynomial the global Bernstein--Sato polynomial
equals the local polynomial at the origin: scalar dilation carries
a local functional equation near the origin to a neighbourhood
of any point. This also proves the local divisibilities.
\end{proof}

\subsection{The Hessian quartic and its K3 resolution}

The same coefficient measures Frobenius on the quartic $Y$.
Resolving its nodes identifies that calculation with the
ordinarity of a K3 surface. The following statement records
the geometric properties used here.

\begin{proposition}\label{per4:k3}
Over $\mathbb Z[1/6]$, the quartic $Y=V(e_1e_3-4e_4)$
has fourteen disjoint nodal sections. Blowing up these sections
gives a smooth proper family of K3 surfaces $\pi:S\to Y$.
For every fibre,
\[
 \pi_*\mathcal O_S=\mathcal O_Y,\qquad
 R^1\pi_*\mathcal O_S=0,\qquad
 H^2(Y,\mathcal O_Y)\simeq H^2(S,\mathcal O_S).
\]
Over $\C$, the transcendental lattice is
$\langle2\rangle\oplus\langle6\rangle$, with CM field
$\mathbb Q(\sqrt{-3})$.
For every prime $p>3$, the K3 reduction is ordinary if and
only if $p\equiv1\pmod3$. For the basis $\eta$ induced by the Cech class
$1/(z_1z_2z_3z_4)$, Frobenius on its one-dimensional
$H^2(\mathcal O)$ is $F(\lambda\eta)=\lambda^ph_p\eta$.
\end{proposition}

\begin{proof}
The singular points in characteristic different from two and
three are
\[
 e_i\quad(4),\qquad e_i-e_j\quad(6),\qquad
 \text{permutations of }(-1,1,1,1)\quad(4).
\]
On the coordinate torus,
\[
 z_i\partial_iQ=z_ie_3-e_1e_4/z_i+Q.
\]
At a singular point, $z_i^2e_3=e_1e_4$ for every $i$.
Here $e_3\ne0$, since otherwise $e_1=0$ and
$Q=-4e_4\ne0$. After common rescaling the coordinates are
therefore signs. Four equal signs give $Q=12$, and two of
each sign give $Q=-4$; the other four projective sign patterns
give the listed torus points.
With exactly one zero coordinate, $Q=0$ forces $e_1=0$,
and a derivative in a nonzero coordinate is nonzero.
Two zero coordinates give $e_i-e_j$, while three give $e_i$.

The quadratic parts at the three representatives are recorded in
Figure~\ref{fig:per4-resolution}. Their Hessian determinants are
$2$, $8$ and $32$, respectively.
Thus every singularity is an ordinary double point.
The sections are disjoint over $\mathbb Z[1/6]$.
In a local blowup chart, writing the quartic as
$q_2+q_3+q_4$ gives the strict transform
\[
 q_2(1,v,w)+u\,q_3(1,v,w)+u^2q_4(1,v,w)=0.
\]
Its exceptional curve is the smooth conic $q_2=0$.
The strict transform is smooth along that conic and is unchanged
away from the listed sections, so it gives a smooth proper
simultaneous resolution.

Adjunction shows directly that this resolution is crepant:
the ambient point blowup contributes $2E$, while the
strict transform of the double-point hypersurface subtracts $2E$.
The quartic has trivial dualizing bundle, hence $K_S\simeq\mathcal O_S$.
Each exceptional conic has normal bundle
$\mathcal O_{\mathbb P^2}(-1)|_E\simeq\mathcal O_{\mathbb P^1}(-2)$.
Its successive conormal powers have vanishing first cohomology.
Formal functions therefore gives $R^1\pi_*\mathcal O_S=0$;
normality gives $\pi_*\mathcal O_S=\mathcal O_Y$.
The quartic exact sequence now yields
$H^1(S,\mathcal O_S)=0$ and the stated Frobenius-equivariant
comparison on $H^2$.

Dardanelli--van Geemen compute the transcendental lattice
$\langle2\rangle\oplus\langle6\rangle$
\cite[\S3.1 and Proposition~3.2]{DvG}, which gives complex
multiplication by $\mathbb Q(\sqrt{-3})$.
After a number-field extension containing the CM field,
Ito's good-reduction theorem \cite[Theorem~1.1]{ItoCM}
says that $S$ is ordinary at $p>3$ precisely when
$p\equiv1\pmod3$. Ordinarity is geometric, so the extension
does not change the conclusion.
By \cite[Theorem~5.1 and Corollary~5.2]{vdGK}, it is equivalent
to nonzero Frobenius on $H^2(S,\mathcal O_S)$.

Finally,
\[
 0\longrightarrow\mathcal O_{\mathbb P^3}(-4)
   \xrightarrow{Q}\mathcal O_{\mathbb P^3}
   \longrightarrow\mathcal O_Y\longrightarrow0
\]
identifies $H^2(Y,\mathcal O_Y)$ with
$H^3(\mathbb P^3,\mathcal O(-4))$.
For its Cech generator $\eta=[1/(z_1z_2z_3z_4)]$,
\[
       F(\eta)=\left[\frac{Q^{p-1}}{(z_1z_2z_3z_4)^p}\right]
                         =h_p\eta.
\]
Indeed, a monomial class survives only if every exponent in
the denominator remains positive. Thus a numerator exponent
$\nu_i$ must satisfy $\nu_i\le p-1$ for all $i$; its total
degree $4(p-1)$ then forces $\nu_i=p-1$ for every $i$.
This is exactly the coefficient in \eqref{eq:per4-hasse}.
\end{proof}

\begin{figure}[tbp]
\centering
\small
\textbf{The fourteen nodes and the local resolution}

\medskip
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}lcXc@{}}
\toprule
Representative & Number & Quadratic part in the chart $z_1=1$
 & \shortstack{Hessian\\determinant}\\
\midrule
$(1,0,0,0)$ & $4$ & $uv+uw+vw$ & $2$\\
$(1,-1,0,0)$ & $6$ & $-u(v+w)-(v-w)^2$ & $8$\\
$(1,1,1,-1)$ & $4$ & $-(u-v)^2+2w(u+v)+3w^2$ & $32$\\
\bottomrule
\end{tabularx}

\smallskip
Here $u,v,w$ are increments in $z_2,z_3,z_4$ at the listed point.
For the first quadratic form, put
$x=u+w$, $y=v+w$, $z=w$; then $q_2=xy-z^2$.

\medskip
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
 \node[anchor=west,font=\small\bfseries] at (0,4.25)
      {(a) The quadratic tangent cone};
 \begin{scope}[shift={(2.2,2.1)}]
  \foreach \h in {-1,-.65,.65,1} {
   \draw[inkBlue!65,line width=.45pt,domain=0:360,samples=65]
      plot ({\h*(cos(\x)+.36*sin(\x))},
            {\h*(1.25+.30*sin(\x))});
  }
  \foreach \ang in {0,45,90,135,180,225,270,315} {
   \draw[inkBlue!80,line width=.5pt]
    ({-cos(\ang)-.36*sin(\ang)},{-1.25-.30*sin(\ang)})
     --({cos(\ang)+.36*sin(\ang)},{1.25+.30*sin(\ang)});
  }
  \fill[warmRed] (0,0) circle (2.4pt);
  \node[anchor=north east,warmRed] at (-.07,-.02) {$0$};
 \end{scope}
 \node[anchor=north,align=center,text width=4.6cm] at (2.2,.30)
      {$xy=z^2$\\
       $\xi^2=\eta^2+\zeta^2$, where\\
       $x=\xi+\eta,\ y=\xi-\eta,\ z=\zeta$};
 \node[anchor=west,font=\small\bfseries] at (6.05,4.25)
      {(b) A blowup chart separates the directions};
 \node[anchor=west] at (6.05,3.65)
      {$\pi(s,t)=(x,y,z)=(s,st^2,st)$};
 \draw[->,mutedGray] (6.5,1.15)--(10.9,1.15) node[right] {$t$};
 \draw[->,mutedGray] (8.45,.65)--(8.45,3.15) node[above] {$s$};
 \draw[warmRed,line width=1.3pt] (6.6,1.15)--(10.7,1.15);
 \foreach \xx/\lab in {7.15/-1,8.45/0,9.75/1} {
  \draw[inkBlue,line width=.85pt] (\xx,1.15)--(\xx,2.8);
  \fill[inkBlue] (\xx,2.25) circle (2pt);
  \fill[warmRed] (\xx,1.15) circle (2.4pt);
  \node[anchor=north,warmRed] at (\xx,1.04) {$\lab$};
 }
 \node[warmRed,anchor=west] at (11.35,1.15) {$E:\ s=0$};
 \draw[->,line width=.8pt] (6.2,2.15)--(3.65,2.15)
       node[midway,above] {$\pi$};
 \node[align=left,text width=8.1cm,anchor=north west] at (6.05,.25)
      {The second chart has
       $t'=t^{-1}$ and $s'=st^2$.
       Thus $E\simeq\mathbb P^1$ and
       $N_{E/S}\simeq\mathcal O_{\mathbb P^1}(-2)$.};
\end{tikzpicture}
\caption{The quadratic forms explain why the fourteen sections
are ordinary double points in characteristic different from two
and three. The lower panels show the quadratic model: different
points of the exceptional curve record different directions
through the vertex, and every point with $s=0$ maps to the vertex.
For the quartic itself, the strict transform has the same
exceptional conic. Its degree two makes the normal bundle have
degree $-2$, giving the cohomology vanishing used in
Proposition~\ref{per4:k3}.}
\label{fig:per4-resolution}
\end{figure}

\subsection{A uniform determinant reduction for the maximal cofactors}

The coefficient reduction extends to every size.
Fix $n\ge3$, let $A$ be a generic $(n-2)\times n$ matrix, and
let $c,d$ be two further rows. The maximal permanent $C_i$ is
obtained by deleting column $i$ from the matrix with rows $A,c$.
Define
\[
 (B_A)_{ii}=0,\qquad
 (B_A)_{ij}=\operatorname{per}(A_{\widehat i,\widehat j})
 \quad(i\ne j),
\]
where the subscript deletes columns $i,j$. Then
\[
 (C_1,\ldots,C_n)^{\mathsf t}=B_Ac^{\mathsf t},
 \qquad
 \operatorname{per}_n(A,c,d)=cB_Ad^{\mathsf t}.
\]

Write the first row of $A$ as $a$. On the chart $\prod_i a_i\ne0$,
set $y_{si}=A_{s+1,i}/a_i$ for $1\le s\le n-3$.
Let $H_n(y)$ have zero diagonal and off-diagonal entries
\[
 (H_n)_{ij}
   =\operatorname{per}
       \begin{pmatrix}\mathbf1\\y_1\\\vdots\\y_{n-3}\end{pmatrix}
          _{\widehat i,\widehat j},
 \qquad D_n(y)=\det H_n(y).
\]
These entries are the unnormalized complete polarizations of
the entries of $\operatorname{Hess}(e_{n-1})$:
\begin{equation}\label{eq:per-polarization}
 (H_n)_{ij}
  =[t_1\cdots t_{n-3}]\,
      e_{n-3}\left(\sum_{s=1}^{n-3}t_sy_{s\ell}:
                                \ell\notin\{i,j\}\right).
\end{equation}
The formula is integral, with no factorial denominators.
For $n=3$ we use $e_0=1$; the first two determinants are
\[
                         D_3=2,\qquad D_4=-4(e_1e_3-4e_4).
\]

\begin{proposition}\label{per:polarized-hessian}
For an odd prime $p$ and $r=p-1$,
\[
 \left[\prod_{s=1}^{n-2}\prod_{i=1}^nA_{si}^r
                         \prod_{i=1}^nc_i^r\right]
                  (C_1\cdots C_n)^r
 =
 \left[\prod_{s=1}^{n-3}\prod_{i=1}^ny_{si}^r\right]D_n(y)^r
 \quad\text{in }\mathbb F_p.
\]
The maximal-permanental ring of an $(n-1)\times n$ matrix is
$F$-pure in characteristic $p$ if and only if this coefficient
is nonzero. Nonvanishing for infinitely many primes implies
\[
                     \widetilde\alpha(\operatorname{per}_n)=n
                     \quad\text{over }\C.
\]
\end{proposition}

\begin{proof}
The substitution identity \eqref{eq:top-substitution} first gives
\[
           [\prod_i c_i^r](C_1\cdots C_n)^r=(\det B_A)^r.
\]
Put $U=\prod_i a_i$ and $D_a=\operatorname{diag}(a_i)$.
Column normalization gives
\[
          B_A=UD_a^{-1}H_n(y)D_a^{-1},
          \qquad \det B_A=U^{n-2}D_n(y).
\]
In $U^{(n-2)r}D_n(A_{s+1,i}/a_i)^r$, a term having exponent
$r$ in every $A_{s+1,i}$ has exponent
$(n-2)r-(n-3)r=r$ in every $a_i$. This is exactly the
coefficient extraction in the statement.

The cofactors form a regular sequence in odd characteristic
\cite[Theorem~1.3]{Xie}. Their product has degree $n(n-1)$
in $n(n-1)$ variables. The same top-degree argument as in
Lemma~\ref{per4:fedder} therefore gives the $F$-purity criterion.

In characteristic zero put $I_n=(C_1,\ldots,C_n)$.
Musta\c{t}\u{a}'s identity and the origin blowup give
\[
 \widetilde\alpha(\operatorname{per}_n)
       =\operatorname{lct}(I_n)\le\frac{n(n-1)}{n-1}=n.
\]
At a prime with a nonzero coefficient,
$I_{n,p}^{n(p-1)}\not\subset\mathfrak m^{[p]}$, and hence
$\operatorname{fpt}_0(I_{n,p})\ge n(1-1/p)$.
The comparison theorem \cite[Theorem~3.3]{MTW} gives the
reverse bound along any unbounded sequence of such primes,
as in Theorem~\ref{per4:exponent}.
\end{proof}

\begin{proposition}\label{per:anticanonical-model}
For $n\ge4$, the polynomial $D_n$ has multidegree $(n,\ldots,n)$
in its $n-3$ rows. Whenever $D_n$ is nonzero over a field $k$,
it defines an anticanonical hypersurface
\[
 Y_n\subset\mathcal P_n=(\mathbb P^{n-1}_k)^{n-3},
 \qquad d:=\dim Y_n=(n-3)(n-1)-1.
\]
The sequence
\[
 0\longrightarrow K_{\mathcal P_n}
   \xrightarrow{D_n}\mathcal O_{\mathcal P_n}
   \longrightarrow\mathcal O_{Y_n}\longrightarrow0
\]
canonically identifies $H^d(Y_n,\mathcal O_{Y_n})$ with the
one-dimensional space $H^{d+1}(\mathcal P_n,K_{\mathcal P_n})$.
In characteristic $p$, the $p$-semilinear Frobenius on this
line has coefficient
\[
 h_{n,p}
    =\left[\prod_{s=1}^{n-3}\prod_{i=1}^ny_{si}^{p-1}\right]
                                      D_n(y)^{p-1}.
\]
\end{proposition}

\begin{proof}
Each entry of $H_n$ is linear in every row. Every determinant
term uses $n$ entries, giving multidegree $(n,\ldots,n)$,
which is the anticanonical multidegree of $\mathcal P_n$.
The displayed exact sequence and the cohomology of products
of projective spaces give the claimed isomorphism.

The product of the Cech generators
$1/(y_{s1}\cdots y_{sn})$ generates
$H^{d+1}(\mathcal P_n,K_{\mathcal P_n})$.
Frobenius takes $p$th powers and multiplies by $D_n^{p-1}$.
In each row, a surviving numerator monomial must satisfy
$\nu_{si}\le p-1$ and $\sum_i\nu_{si}=n(p-1)$.
Thus every exponent equals $p-1$, exactly as in
Figure~\ref{fig:permanent-four-hessian}(d).
For the corresponding basis $\eta$ of $H^d(Y_n,\mathcal O_{Y_n})$,
this is
\[
                            F(c\eta)=c^p h_{n,p}\eta.
\]
The calculation uses the hypersurface exact sequence and
therefore applies to $Y_n$ without a smoothness assumption.
\end{proof}

\begin{remark}
Specializing every $y_{si}$ to one gives
\[
 H_n=(n-2)!(J-I),\qquad
 D_n=(-1)^{n-1}(n-1)((n-2)!)^n.
\]
Thus $D_n$ is nonzero in characteristic zero and in every
characteristic $p>n-1$.
Its ordinary degree is $n(n-3)$ in $n(n-3)$ variables, so its
ordinary projective zero scheme is also anticanonical.
For the next case,
\[
 (H_5(y,z))_{ii}=0,\qquad
 (H_5(y,z))_{ij}
   =\sum_{\substack{k<\ell\\k,\ell\notin\{i,j\}}}
                         (y_kz_\ell+y_\ell z_k).
\]
The natural model $Y_5$ has bidegree $(5,5)$ in
$\mathbb P^4\times\mathbb P^4$ and dimension seven; its
ordinary projective model has degree ten in $\mathbb P^9$
and dimension eight.

For $n\ge5$, a passage from this model to
$\widetilde\alpha(\operatorname{per}_n)=n$ requires further
geometric and arithmetic input.
Suppose a smooth projective resolution $\pi:T_n\to Y_n$
satisfies
\[
                       \mathcal O_{Y_n}\simeq R\pi_*\mathcal O_{T_n}.
\]
If this comparison spreads to reductions with nonzero Frobenius
on $H^d(T_n,\mathcal O_{T_n})$ in infinitely many residue
characteristics, Propositions~\ref{per:anticanonical-model} and
\ref{per:polarized-hessian} give the desired equality.
The weak ordinarity conjecture of Musta\c{t}\u{a}--Srinivas
\cite[Conjecture~1.1]{MustataSrinivas} would provide this arithmetic
input: after spreading out the resolution and the comparison,
it predicts bijective Frobenius on top cohomology at a dense
set of closed points, whose residue characteristics form an
infinite set. The resolution with this structure-sheaf
comparison and the conjectural arithmetic input remain
additional hypotheses for $n\ge5$.
\end{remark}

\section{Projective geometry, factoriality and finite sources}\label{sec:projective}

The scalar and jet-fibre theorems have two further geometric
consequences. Projectivization gives rational Fano varieties, while
a bound on the critical locus gives factoriality after every
smaller-degree perturbation. We then compute two small immanants
and describe a dimension obstruction for finite local sources with
three generators.

\subsection{Projective immanant hypersurfaces}

\begin{corollary}\label{ex:fano}
For every $\lambda\vdash n$ with $n\ge2$, the projective immanant
hypersurface
\[
                 H_\lambda=V(I_\lambda)\subset\mathbb P^{n^2-1}_k
\]
is a geometrically normal, $k$-rational Gorenstein Fano variety,
with
\[
                   -K_{H_\lambda}=(n^2-n)\calO_{H_\lambda}(1).
\]
It is terminal in characteristic zero and geometrically globally
$F$-regular in positive characteristic.
\end{corollary}

\begin{proof}
The affine cone is geometrically normal.
Writing $I_\lambda=A(y)z+B(y)$ as in
Proposition~\ref{geom:rational}, projection away from $z$
has the birational inverse
\[
        [y]\longmapsto[-B(y):A(y)y],
        \qquad [y]\in\{A\ne0\}\subset\mathbb P^{n^2-2}.
\]
Its coordinates are homogeneous of degree $n$.
Adjunction gives the anticanonical formula and ampleness.

The punctured cone is a $\mathbb G_m$-bundle over $H_\lambda$,
so its terminality in characteristic zero descends to the base.
In positive characteristic the homogeneous coordinate ring is
geometrically strongly $F$-regular by
Theorem~\ref{frob:window} at order zero. It is the section ring
of $\calO_{H_\lambda}(1)$, and Smith's criterion
\cite[Definition~3.2 and Theorem~3.10]{SmithGlob} gives
geometric global $F$-regularity.
\end{proof}

\subsection{Factorial fibres and independent sums}

\begin{lemma}[Factorial affine fibres]
\label{geom:factorial-leading}
Let $f_0$ be homogeneous of degree $d$.
Suppose $X_0=V(f_0)\subset\A^N$ is geometrically integral,
has dimension at least four, and is geometrically regular
in codimension three.
For every polynomial $h$ of degree less than $d$ and every
scalar $c$, the fibre $X_c=V(f_0+h-c)$ is geometrically
factorial, with
\[
       \Cl(X_c)=\Pic(X_c)=0,\qquad
       \Gamma(X_c,\calO_{X_c})^\times=k^\times.
\]
\end{lemma}

\begin{proof}
The leading equation gives geometric integrality.
The leading partial derivatives give
$\dim\Sing X_c\le\dim\Sing X_0\le N-5$.
Writing $h=\sum_{j<d}h_j$ in homogeneous parts, the projective
closure is
\[
 \overline X_c=
 V\left(f_0(x)+\sum_{j<d}z^{d-j}h_j(x)-cz^d\right)
 \subset\mathbb P^N.
\]
Its boundary
$S=\operatorname{Proj}k[x]/(f_0)$ is an integral hyperplane
section. A singular point of $\overline X_c$ on $z=0$ is
singular on $S$, so
\[
 \dim(\Sing\overline X_c\cap\{z\ne0\})\le N-5,\qquad
 \dim(\Sing\overline X_c\cap S)\le N-6.
\]
Thus $\overline X_c$ is regular in codimension three.

The complete-intersection factoriality criterion and projective
Picard theorem give
\[
 \Cl(\overline X_c)=\Pic(\overline X_c)
                         =\Z[\calO_{\overline X_c}(1)];
\]
see \cite[Expos\'e~XI, Corollary~3.14;
Expos\'e~XII, Corollary~3.7]{SGA2}.
In the divisor-class localization sequence, removing $S$
kills this generator, so $\Cl(X_c)=0$ and hence $\Pic(X_c)=0$.

The divisor of a unit on $X_c$ is supported on the single
prime divisor $S$. Its class in $\Cl(\overline X_c)$ forces
that divisor to be zero. Normality extends the function across
$S$, and proper geometric integrality makes it a scalar.
The same argument works after every field extension.
\end{proof}

\begin{theorem}[Factorial fibres of sums of immanants]
\label{ex:factorial-sums}
Let $q\ge2$, $n\ge2$, and
\[
 F_0=\sum_{j=1}^q b_jI_{\lambda_j}(X^{(j)}),
 \qquad b_j\in k^\times,\quad \lambda_j\vdash n,
\]
where the matrices have independent entries.
For every $h$ of total degree less than $n$, every ordinary
jet order and every target jet, the fibre of $J_m(F_0+h)$ is
a geometrically factorial integral complete intersection of
dimension $(m+1)(qn^2-1)$. Its class and Picard groups vanish,
and its only units are scalars.
In characteristic zero, every singular scalar fibre has no
projective crepant resolution.
For $n=1$, the map is linear and all fibres are affine spaces.
\end{theorem}

\begin{proof}
Apply the character weights in each matrix.
The initial form of $F_0$ consists of $2q$ disjoint degree-$n$
products. A point is critical for this initial form exactly
when at least two coordinates vanish in each product.
The critical locus therefore has ambient codimension $4q$.
Each nonzero initial partial derivative is the initial form
of the corresponding derivative of $F_0$, giving
\[
 \operatorname{codim}_{\A^{qn^2}}\operatorname{Crit}(F_0)\ge4q,
 \qquad
 \operatorname{codim}_{V(F_0)}\Sing V(F_0)\ge4q-1.
\]
The calculation uses individual partial derivatives and requires
no division by $n$.

For normality and integrality of the target-jet fibres, keep
the character weights only in the first matrix and give every
other entry weight one. Its two selected products have weight
$2n$, whereas every term of $h$ has weight at most $2n-2$.
The binomial criterion applies.
The homogeneous cone $V(F_0)$ is thus geometrically integral,
has dimension at least seven, and is regular in codimension
three. Lemma~\ref{geom:factorial-leading} makes every scalar
fibre factorial.
Corollary~\ref{geom:divisor-groups} then gives
$\Cl=\Pic=0$ for every target-jet fibre.

Over the smooth locus of the residual scalar fibre, the centre
map is a tower of affine-space torsors, whose units pull back
from the base. Both complements have codimension at least two,
so normality extends the units and shows that they are scalars.

In characteristic zero the scalar fibres are terminal by
Theorem~\ref{bin:criterion}. A crepant resolution would therefore
be small. Push a relatively ample Cartier divisor down to the
factorial target, then pull it back. It agrees with the original
divisor away from the exceptional locus, and hence everywhere,
since there are no exceptional prime divisors.
Its degree on a contracted curve is zero, contradicting relative
ampleness. A projective resolution of a singular normal fibre
has such a curve.
\end{proof}

\begin{corollary}[Factorial permanent fibres]
\label{ex:factorial-permanent}
Assume $\operatorname{char}k\ne2$ and $n\ge3$.
For every polynomial $h$ of total degree less than $n$,
every ordinary jet order and every target jet, the fibre of
$J_m(\operatorname{per}_n+h)$ is a geometrically factorial
integral complete intersection, with $\Cl=\Pic=0$ and only
scalar units.
In characteristic zero, every singular scalar fibre has no
projective crepant resolution.
\end{corollary}

\begin{proof}
The permanent's singular locus has ambient codimension $2n$
in characteristic different from two
\cite[Corollary~1.2]{Xie}; this is also
Proposition~\ref{ex:permanent-multiplicity} with $r=2$.
Its cone has dimension $n^2-1\ge4$ and is regular in
codimension three, so Lemma~\ref{geom:factorial-leading} applies.
The character weights place every term of $h$ below the selected
binomial. The binomial theorem gives normality at every jet order,
and Corollary~\ref{geom:divisor-groups} transfers the vanishing
class group. The unit and relatively ample divisor arguments
in the preceding proof give the remaining assertions.
\end{proof}

\subsection{Two small immanants}

\begin{corollary}\label{ex:small}
For $\lambda=(2,1)$, every fibre of every ordinary jet map is
geometrically strongly $F$-regular in positive characteristic
different from two, and has rational, Gorenstein canonical
singularities in characteristic zero.
Its complex zero hypersurface has minimal exponent exactly three.

For $\lambda=(2,2)$, every fibre of every ordinary jet map is
geometrically strongly $F$-regular in every positive characteristic,
and has rational, Gorenstein canonical singularities in
characteristic zero. Every complex scalar fibre has minimal
exponent at least three.
Both complex zero hypersurfaces have trivial Hodge ideals
through $I_2$ and $2$-Du~Bois singularities.

In characteristic different from two, both polynomials have
geometrically factorial fibres at every ordinary jet order
and target, including every perturbation of smaller total degree.
\end{corollary}

\begin{proof}
The size-three polynomial is
\[
 I_{(2,1)}
 =2x_{11}x_{22}x_{33}
   -x_{12}x_{23}x_{31}-x_{13}x_{21}x_{32}.
\]
When two is invertible, these are three disjoint cubic products,
so Theorem~\ref{conv:all-orders} gives the all-order assertion.
Over $\C$, Thom--Sebastiani gives minimal exponent three at
the origin. At any other point, each nonsmooth product
contributes one, while a smooth product makes the sum smooth.
Thus three is the global minimum, as also proved in
Proposition~\ref{quant:cubic-class}.

For $I_{(2,2)}$, give off-diagonal entries weight two and
diagonal entries weight one. Its initial form is
\[
 2\bigl(x_{12}x_{21}x_{34}x_{43}
       +x_{13}x_{31}x_{24}x_{42}
       +x_{14}x_{41}x_{23}x_{32}\bigr).
\]
The double transpositions have character value two, four-cycles
have value zero, and each remaining nonzero term uses a diagonal
entry. The three displayed products have disjoint supports.
Thom--Sebastiani and semicontinuity give the bound three
for every complex scalar fibre.
The all-order Frobenius and rationality assertions are
Corollary~\ref{vfour:immanant}, including characteristic two.
The Hodge and Du~Bois statements follow from
Section~\ref{sec:quantitative}.

For either polynomial in characteristic different from two,
the three disjoint initial products give ambient critical
codimension at least six, by their initial partial derivatives.
Lemma~\ref{geom:factorial-leading} gives factorial scalar fibres
after every smaller-degree perturbation, and
Corollary~\ref{geom:divisor-groups} transfers this to every
target-jet fibre.
\end{proof}

In characteristic two, the diagonal term of $I_{(2,1)}$ vanishes,
leaving two disjoint cubic products and three unused entries.
Theorems~\ref{main:jets} and~\ref{main:singularities} still apply.
Corollaries~\ref{bin:immanant-characteristic-two} and
\ref{ex:characteristic-two-classes} give its precise higher-order
Frobenius behaviour and all-target divisor groups.

\subsection{Finite sources with three generators}

For a finite local $k$-algebra $A$ with residue field $k$,
$J_A(X)$ represents maps $\Spec A\to X$. The dimension expected from
the smooth locus is $\dim_k(A)\dim(X)$. A nilpotent ideal can force
all defining equations to vanish on a larger linear subspace.

\begin{lemma}\label{im:nilpotent-ideal}
Let $X=V(f)\subset\A_k^N$ be a geometrically integral hypersurface,
and let $P\in X(k)$ have multiplicity at least $d\ge1$. Let $A$ be a
finite local $k$-algebra with residue field $k$ and length $L$.
If $J\subset A$ is an ideal with $J^d=0$, then $J_A(X)$ contains a
closed affine subspace of dimension $N\dim_kJ$. In particular,
\[
             N\dim_kJ>(N-1)L
       \quad\Longrightarrow\quad J_A(X)\text{ is not pure-dimensional}.
\]
The assertion persists after every field extension.
\end{lemma}

\begin{proof}
Translate $P$ to the origin. Every monomial of $f$ then has degree
at least $d$, so $f$ vanishes on $J^{\oplus N}$, also after tensoring
with any $k$-algebra. Hence
\[
                  \A_k^{N\dim_kJ}\simeq J^{\oplus N}\subset J_A(X)
\]
is a closed subscheme. If $U=X_{\mathrm{sm}}$, successive quotients
of $A$ by one-dimensional socle ideals express $J_A(U)\to U$ as a
tower of affine-space bundles. Thus $J_A(U)$ is an irreducible open
subset of dimension $(N-1)L$, and its closure is an irreducible
component. A closed subspace of larger dimension forces another
component of larger dimension. All the constructions commute with
field extension.
\end{proof}

\begin{proposition}[An obstruction in three source directions]
\label{im:three-source-obstruction}
Let $k$ be any field, $n\ge2$ and $\lambda\vdash n$.
For $X=V(I_\lambda)\subset\A_k^{n^2}$, there is a finite local
$k$-algebra $A$ with residue field $k$ and embedding dimension
three for which $J_A(X)$ is not pure-dimensional.
One may take
\[
 A=
 \begin{cases}
 k[s,t,u]/(s,t,u)^n,&n\ge3,\\
 k[s,t,u]/(s,t,u)^4,&n=2.
 \end{cases}
\]
This failure persists after every field extension.
\end{proposition}

\begin{proof}
The zero immanant hypersurface is geometrically integral by
Theorem~\ref{main:jets} and has multiplicity $n$ at the origin.
Apply Lemma~\ref{im:nilpotent-ideal} with $N=n^2$ and the following
ideals, where $\mathfrak m=(s,t,u)A$:
\[
\begin{array}{c|c|c|c|c}
 &L=\dim_k A&J&\dim_kJ&N\dim_kJ-(N-1)L\\ \hline
 n\ge3&\binom{n+2}{3}&\mathfrak m&L-1&
       \dfrac{n(n-1)(n-2)}6\\[6pt]
 n=2&20&\mathfrak m^2&16&4
\end{array}
\]
In the first row, $J^n=0$. In the second, the Hilbert function
$(1,3,6,10)$ gives $\dim_k\mathfrak m^2=16$ and
$(\mathfrak m^2)^2=0$. Both excess dimensions are positive.
\end{proof}

The same sources give the same obstruction for every geometrically
integral hypersurface in $\A^{n^2}$ with multiplicity at least $n$
at a rational point. Thus this failure is determined by multiplicity
and the source algebra. The character calculation is needed for the
positive results with one or two source generators.

\begin{remark}
For iterated ordinary jets in characteristic zero,
Musta\c{t}\u{a}'s dimension obstruction
\cite[Proposition~5.8]{M14} gives the corresponding necessary
threshold: for a homogeneous degree-$d$ hypersurface in
$N$ variables, pure-dimensionality of every $r$-fold iterated
ordinary jet at every tuple of orders requires $N\ge d^r$,
for $r\ge2$.
For an immanant, $(N,d)=(n^2,n)$, so three iterations would
require $n^2\ge n^3$.
The proposition above specifies a three-generator source
that fails in every characteristic.
\end{remark}

\subsection*{Scope of the statements}

Theorem~\ref{bin:criterion} treats every ordinary jet order
and every target jet. Section~\ref{sec:frobenius} gives the
uniform finite range for strong $F$-regularity and rational singularities.
The supported coefficient constructions in
Sections~\ref{cyc:section}, \ref{sec:assignment} and
\ref{conv:section} give the stated all-order conclusions.
The sharpness calculation for independent products concerns
that family; a specified immanant may have additional supported
products that improve its range.
All matrix entries are independent throughout. Identifying
entries or restricting to a linear subspace requires checking
the initial form after that specialization.

Coefficients away from the selected character face may vary.
For the two-cycle face, the two mixed coefficients remain zero
and the endpoint coefficients remain invertible.
These are the coefficient hypotheses under which the geometric
and quantitative conclusions persist.

\clearpage
\phantomsection

\end{document}